\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs,longtable,array,enumitem,microtype}
\usepackage{tikz,pgfplots}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pbb}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\cBM}{c_{\mathrm{BM}}}
\newcommand{\GammaR}{\Gamma_{\mathbb R}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\dist}{\mathrm{dist}}
\newcommand{\mult}{\mathrm{mult}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\calL}{\mathcal L}

\definecolor{BMblue}{RGB}{0,114,178}
\definecolor{BMorange}{RGB}{213,94,0}
\definecolor{BMgreen}{RGB}{0,158,115}
\definecolor{BMgray}{RGB}{90,90,90}
\title[Real zeros of L-function derivatives]{Real zeros of L-function derivatives:\\density-one asymptotics in arithmetic families}
\author{Han Yuhyun}
\date{October 14, 2026}
\begin{document}
\begin{abstract}
We study real zeros of the derivative of an uncompleted $L$-function on $[1/2,1]$.
The limiting stationary process has covariance $\sech^2((t-s)/2)$ after the change of variables $\sigma=1/2+e^{-t}$.
Its nonzero-level Rice intensity gives the constant $e^{-1/2}/(\pi\sqrt2)$ for quadratic Dirichlet characters, a specified family of quadratic Hecke characters over $\Q(i)$, and the unweighted level-one holomorphic family; the resulting density-one asymptotics are unconditional.
For a fixed holomorphic modular form and its quadratic twists, and for non-Galois cubic Artin $L$-functions, we obtain the same constant under the respective family GRH.
The real cyclic cubic augmentation instead has constant $1/(\pi\sqrt2)$.
In these three GRH families a uniform quantile estimate controls all three counts: distinct real zeros, zeros with multiplicity, and strict sign changes.
For an individual complex cubic character, the derivative has $o(\log\log q)$ real zeros in density under cubic-character GRH.
We also prove a uniform mean asymptotic and exponential concentration for the random Euler model.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and statements}
For a real entire $L$-function $L$, write $R_L^{\dist}$ and $R_L^{\mult}$ for the number of zeros of $L'$ on the \emph{closed} real interval $[1/2,1]$, without and with complex-analytic multiplicity. Write $S_L$ for the number of strict sign changes of $L'$ on $(1/2,1)$. All derivatives in this paper are derivatives of the uncompleted function. These conventions matter at the central point and for families with root number $-1$.

The phrase ``in density'' always refers to the original family measure. Thus $R_L/H_L\to c$ in density means that, for every fixed $\eta>0$, the proportion with $|R_L/H_L-c|>\eta$ tends to zero. This does not assert an asymptotic for every member, or an asymptotic for the family mean of the unbounded count.

Our constants are
\begin{equation}\label{intro:constants}
 \cBM=\frac{e^{-1/2}}{\pi\sqrt2},\qquad
 c(m,v)=\frac{e^{-m^2/(2v)}}{\pi\sqrt2}\quad(v>0).
\end{equation}
The parameters $m$ and $v$ are, respectively, the weighted mean of the prime-square logarithmic coefficient and the weighted variance of the prime coefficient. They are defined precisely in the Euler-model section. The variance of the derivative of a stationary Gaussian process with covariance $\sech^2(t/2)$ is $1/2$. Its crossings of the level $-m/\sqrt v$ have intensity $c(m,v)$. This is why changing the drift from $1/2$ to $-1/2$ preserves the constant, whereas removing the drift changes it.

\subsection{Unconditional arithmetic asymptotics}
Let $\mathcal F(X)$ be the set of fundamental discriminants $D$ with $1<|D|\le X$, of both signs, and let $\chi_D$ be the primitive quadratic character of conductor $|D|$.
\begin{theorem}[Quadratic Dirichlet family, unconditional]\label{intro:quadratic}
For each fixed $\eta>0$, all but $o_\eta(X)$ elements of $\mathcal F(X)$ satisfy, simultaneously,
\[
 \max_{C\in\{R^{\dist},R^{\mult},S\}}
 \left|\frac{C_{L(s,\chi_D)}}{\log\log|D|}-\cBM\right|\le\eta.
\]
No hypothesis on zeros or central values is imposed.
\end{theorem}

The full signed family in this theorem requires an arithmetic argument at the prime $2$. A theorem for the subfamily $D=8d$ cannot simply be relabelled as a theorem for all fundamental discriminants. We give the complete extension of the mollified estimate, including the other residue classes and the cancellation of the paired primary terms, in the unconditional-family section.

For the Gaussian-integer family put $\pi=1+i$. Let $d\in\Z[i]$ range over elements that are prime to $2$ and squarefree as ideals, with $X/2<N(d)\le X$. Use the primitive quadratic Hecke character $\chi_{\pi^5d}$. The finite conductor has norm $32N(d)$, and the normalization used for the completion has conductor parameter $Q_d=128N(d)$. Each character occurs with exactly the two labels $d,-d$.
\begin{theorem}[Quadratic Hecke family over $\Q(i)$, unconditional]\label{intro:gaussian}
For the preceding family, the three counts $R^{\dist},R^{\mult},S$ of $L'(s,\chi_{\pi^5d})$ each equal
\[
 (\cBM+o(1))\log\log Q_d
\]
in density. More explicitly, at each fixed relative tolerance $\eta>0$, the exceptional number of labels is $o_\eta(X)$. The same statement holds when each character is counted once and for cumulative norm cutoffs.
\end{theorem}
This is a specified quadratic Hecke family, rather than all Hecke characters over $\Q(i)$.

Let $\mathcal H_k$ be the set of normalized level-one holomorphic Hecke eigenforms of even weight $k$, each counted once. The $L$-function is normalized to have central point $1/2$.
\begin{theorem}[All even weights at level one, unconditional]\label{intro:weight}
As even $k\to\infty$, for each fixed $\eta>0$, all but $o_\eta(|\mathcal H_k|)$ forms satisfy
\[
 \max_{C\in\{R^{\dist},R^{\mult},S\}}
 \left|\frac{C_{L(s,f)}}{\log\log(k^2)}-\cBM\right|\le\eta.
\]
The measure is unweighted. Both residue classes of even $k$ modulo $4$ are included, and no bound on the central multiplicity is assumed.
\end{theorem}

\subsection{The three further arithmetic families under GRH}
The following families are considered separately; GRH for one is not used to prove a statement about another.
\begin{enumerate}[label=(\roman*)]
\item Fix a primitive holomorphic cuspidal eigenform $f$ of even weight at least $2$, fixed level, and trivial nebentypus. Let $D$ range over all signed fundamental discriminants. The target is the primitive automorphic twist $L(s,f\otimes\chi_D)$, whose conductor $Q_D\asymp_f D^2$. The form $f$ may have complex multiplication.
\item Let $K$ range over non-Galois cubic fields of either fixed discriminant sign, without weights, and put $L_K(s)=\zeta_K(s)/\zeta(s)$. This is the entire degree-two standard Artin $L$-function of the $S_3$-closure, with conductor $Q_K=|D_K|$.
\item Let $K$ range over cyclic cubic fields, each once. If $\chi,\bar\chi$ are its two primitive cubic Dirichlet characters of conductor $q$, put $Z_K(s)=L(s,\chi)L(s,\bar\chi)=\zeta_K(s)/\zeta(s)$. The conductor and field discriminant are $Q_K=D_K=q^2$.
\end{enumerate}
In (i), the parameter is $|D|$; in (ii) and (iii), it is $|D_K|$. A dyadic family means $X/2<$ parameter $\le X$. Write $L_X=\log X$, $H=\log\log X$ and $H_Q=\log\log Q$. Constants below may depend on the fixed form in (i).

\begin{theorem}[Uniform full-count estimate under family GRH]\label{intro:quantile}
Assume GRH for the primitive $L$-functions of the selected family (i), (ii), or (iii). In (iii) this means GRH for the primitive cubic characters. Set $c=\cBM$ in (i) and (ii), and $c=1/(\pi\sqrt2)$ in (iii). For every fixed $0<\eps<1/16$ there are constants $A_\eps,C_\eps,X_\eps>0$ such that, for $X\ge X_\eps$ and every deterministic real $z$ with
\[
 H^{-1/2+\eps}\le z\le1,
\]
the original unweighted dyadic measure satisfies
\begin{equation}\label{intro:qbound}
 \Pbb_X\!\left\{\max_{C\in\{R^{\dist},R^{\mult},S\}}|C-cH_Q|>A_\eps zH_Q\right\}
 \le C_\eps\frac{\log H}{Hz^2}.
\end{equation}
The constants are independent of $z$. Central nonvanishing and simple zeros are not assumed.
\end{theorem}
The quantifier in \eqref{intro:qbound} allows a choice $z=z(X)$ in the indicated interval. It does not assert a single sample event for all $z$. It concerns the full count in probability, not its variance.

For fixed $\eta>0$, this gives an exceptional proportion $O_\eta(\log H/H)$ outside relative tolerance $\eta$. Two useful shrinking tolerances are
\begin{align}
 |C-cH_Q|&\le A H_Q^{2/3}(\log H_Q)^{1/3},
 &\text{exception }&O((\log H/H)^{1/3}),\label{intro:twothirds}\\
 |C-cH_Q|&\le A_\eps H_Q^{1/2+\eps},
 &\text{exception }&O_\eps((\log H)H^{-2\eps}).\label{intro:half}
\end{align}
These corollaries also hold for cumulative cutoffs: the exceptional counts are the displayed proportions times $X$ in (i),(ii) and times $\sqrt X$ in (iii). We do not assert an arbitrary-$z(X)$ cumulative estimate without specifying its dyadic envelope.

The coefficientwise twist $\sum_{n\ge1}\lambda_f(n)\chi_D(n)n^{-s}$ also satisfies the conclusions for (i). Its difference from the primitive twist is a fixed finite set of Euler factors. We retain the primitive conductor and the primitive GRH in this version; we do not assign the modified function a new primitive functional equation.

\subsection{Individual complex cubic derivatives}
The augmentation in (iii) is real. An individual cubic character instead gives a complex function on the real axis. A real zero of its derivative means a simultaneous zero of its real and imaginary parts; there is no associated sign-change statistic.
\begin{theorem}[Complex cubic characters under cubic-family GRH]\label{intro:complex}
Let $\mathcal C(X)$ contain all primitive exact-order-three Dirichlet characters with $X/2<q_\chi\le X$, including both conjugates. Assume GRH for this family. Let $R_\chi^{\mult}$ count the real zeros of $L'(s,\chi)$ on $[1/2,1]$ with complex-analytic multiplicity. For every fixed $0<\eps<1/16$,
\[
 \Pbb_{\mathcal C(X)}\{R_\chi^{\mult}>A_\eps(\log\log q_\chi)^{1/2+\eps}\}
 \ll_\eps \frac{\log H}{H^{1/2+\eps}}+H^{-2}\log H.
\]
In particular $R_\chi^{\dist}\le R_\chi^{\mult}=o(\log\log q_\chi)$ in density. The same proportion holds if each conjugate pair is counted once. The cumulative conductor and field-discriminant versions have the corresponding family cardinalities $\asymp X$ and $\asymp\sqrt X$.
\end{theorem}
This conclusion is an upper bound, not an asymptotic of the form ``$R\sim0$''. In the bulk used in the proof there is no real zero with probability $1-O(H^{-3})$; the entire closed interval need not be zero-free.

\subsection{The random theorem}
Fix a class of independent variables $X(p)\in\{0,1,-1\}$ with $\Pbb(X(p)=\pm1)=\theta_p/2$, where $0<\theta_*\le\theta\le1$ and $|\theta_p-\theta|\le A_*p^{-\eps_*}$. Define the nonvanishing random Euler product in $\Re s>1/2$ and
\[
 G_E(t)=-e^{-t}\frac{L_E'}{L_E}(1/2+e^{-t}).
\]
Let $N_E^\bullet(u,T)$ count its real zeros on $[u,u+T]$.
\begin{theorem}[Uniform random mean and exponential concentration]\label{intro:random}
Uniformly in the fixed class, deterministic $u\ge\log2$ and $T\ge1$,
\[
 \E N_E^{\bullet}(u,T)
 =\frac{e^{-\theta/2}}{\pi\sqrt2}T+O(e^{-5u/56}),\qquad \bullet\in\{\dist,\mult\}.
\]
For every fixed $\eta>0$ there are positive $c_\eta,C_\eta$, depending only on $\eta$ and the class, such that
\[
 \Pbb\left\{\left|N_E^\bullet(u,T)-\frac{e^{-\theta/2}}{\pi\sqrt2}T\right|>\eta T\right\}
 \le C_\eta e^{-c_\eta T},\qquad \bullet\in\{\dist,\mult\}.
\]
\end{theorem}

\subsection{What is averaged and where the proof changes scale}
The prime variables are independent in the model. Members of an arithmetic family are not independent random samples of an Euler product. The connection is a finite-polynomial orthogonality estimate with a power saving in the family parameter. We apply it to a finite Taylor polynomial of a characteristic function; its degree and its Euler cutoff are chosen so that their product is $o(\log X)$. This produces the required two-point and four-point comparisons without comparing exponentially many sign rectangles.

The variable $t=-\log(\sigma-1/2)$ turns a multiplicative interval of distances from the central point into an interval of fixed length. In the bulk, a fine mesh counts crossings, and Rolle's theorem controls the roots it misses. Near the central point a direct Gaussian comparison alone does not control poles of $L'/L$. There we combine the positive paired zero kernel, a meromorphic Jensen formula, and finitely many possible anchors. A single anchor whose value is not small suffices. Eight fixed anchors turn the bad event into an eight-dimensional small-ball event; independence of those anchors is neither true nor required.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
\draw[->,thick] (0,0)--(12.1,0) node[right] {$t$};
\draw[BMblue,very thick] (.4,.08)--(2.6,.08);
\draw[BMgreen,very thick] (2.6,.08)--(7.6,.08);
\draw[BMorange,very thick,dashed] (7.6,.08)--(10.5,.08);
\draw[BMgray,very thick,dotted] (10.5,.08)--(11.8,.08);
\foreach \x in {.4,2.6,7.6,10.5} \draw (\x,-.09)--(\x,.18);
\node[below] at (.4,-.12) {$\log2$};
\node[below] at (2.6,-.12) {$50\log H$};
\node[below,align=center] at (7.6,-.12) {$H-121\log H$};
\node[below,align=center] at (10.5,-.12) {$\log(L_X/\nu)$};
\node[above,align=center] at (1.5,.35) {initial part\\local moments};
\node[above,align=center] at (5.1,.35) {bulk\\crossing mesh};
\node[above,align=center] at (9.05,.35) {bridge\\eight anchors};
\node[above,align=center] at (11.25,.35) {central\\Jensen};
\end{tikzpicture}
\caption{The proof regions for the quantitative GRH theorem, with $L_X=\log X$ and $\nu=H^{1/2+\eps/4}$. This is a scale diagram, not a plot of numerical data or of region lengths. The central endpoint $\sigma=1/2$ corresponds to $t=+\infty$ and is treated in the $s$-plane.}
\label{intro:scales}
\end{figure}

For the unconditional families, the role of GRH is replaced by specifically proved density and mollified moment estimates. Their uniform ranges are kept separate. In particular, a power loss $X^\eps$ cannot be substituted for a logarithmic loss in a detector whose saving is only a power of $\log X$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,node distance=8mm and 8mm,
 box/.style={draw,rounded corners,align=center,text width=3.3cm,minimum height=10mm,font=\small}]
\node[box,draw=BMblue] (orth) {Arithmetic word averages\\and conductor normalization};
\node[box,draw=BMblue,right=of orth] (cf) {Finite Taylor\\expansion of\\characteristic functions};
\node[box,draw=BMgreen,right=of cf] (gauss) {Gaussian crossings\\and mesh excess};
\node[box,draw=BMorange,below=of orth] (zeros) {GRH, or verified\\density and\\moment inputs};
\node[box,draw=BMorange,below=of cf] (jensen) {Selberg\\approximation\\and central Jensen};
\node[box,draw=BMgray,below=of gauss] (full) {Full interval:\\distinct roots,\\multiplicity, strict signs};
\draw[->] (orth)--(cf);\draw[->] (cf)--(gauss);
\draw[->] (zeros)--(jensen);\draw[->] (jensen)--(full);
\draw[->] (gauss)--(full);\draw[->] (cf)--(jensen);
\end{tikzpicture}
\caption{The logical inputs to the full-count results. This schematic
separates the arithmetic transfer from the analytic control of central
zeros. The unconditional families supply their own density and mollified
moment estimates; finite-word averages alone do not replace those inputs.}
\label{intro:proof-map}
\end{figure}

\subsection{Relation to earlier results and limitations}
Baker and Montgomery formulated the expected $\log\log$ order of the oscillation of quadratic $L$-function derivatives \cite{BakerMontgomery1990}. Their formulation includes a broader character convention; our main statement uses primitive characters indexed by fundamental discriminants. The Fekete-polynomial problem of Conrey, Granville, Poonen and Soundararajan \cite{CGPS2000} is related through character sums, but its unit-circle zero constant is not the Rice constant in \eqref{intro:constants}.

Related frameworks for using local splitting statistics in Artin-family
moment problems appear in Cho and Kim \cite{ChoKim2018}, and for
conductor-ordered cyclic extensions in Cho and Oh \cite{ChoOh2025}.
These works provided background for the extensions considered here.
The quantitative field and oriented-character inputs used in our proofs
are established separately in Section~\ref{families:section}.

\begin{table}[ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.19\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}}
\toprule
Work & Family and interval & Conclusion & Method or qualification\\
\midrule
Baker--Montgomery & quadratic characters; $(1/2,1)$ & conjectured $\log\log$ order of strict oscillation & character sums and logarithmic derivatives\\
Conrey--Granville--Poonen--Soundararajan & Fekete polynomials; unit circle and real intervals & zero-distribution results in a different normalization & finite character sums; no derivative Rice constant\\
Klurman--Lamzouri--Munsch & fundamental quadratic family; $(0,1)$ & almost-all lower bound of order $\log_2|D|/\log_4|D|$ & joint discrepancy; exception $O_A(Xe^{-(\log_3X)^A})$, fixed $A\ge1$\\
Lamzouri--Nath & $D=8m$; $[1/2,1]$ & almost-all upper bound $O(\log_2X\log_3X)$ & Jensen and zero density; exception $O(X\log_3X/\sqrt{\log_2X})$\\
This paper & the families of the theorems above; $[1/2,1]$ & exact density-one intensities; simultaneous three counts & finite-dimensional transfer, mesh excess, and central anchors; exception $o(\#\mathcal F)$ unconditionally, $O_\eta(\log H/H)$ under stated GRH\\
\bottomrule
\end{tabular}
\caption{Comparison of the strength and setting of the statements. The intervals and counting conventions are not identified across different works. The quadratic lower bound uses \cite[Theorem 1.8]{KLM2024}, version 2; the upper bound uses \cite[Theorem 1.2]{LamzouriNath2025}, version 2.}
\end{table}

None of the arithmetic statements here asserts a central nonvanishing theorem, a central simplicity theorem, a full-count central limit theorem, or a family mean asymptotic. The quantitative conductor thresholds are not made effective. The constants arising from fixed-anchor covariance matrices can be very large. Actual low-conductor computations therefore test local identities and sign brackets, not the asymptotic Rice constant. Removing GRH for the three further families requires new estimates in the central mesoscopic range; currently available estimates with conductor-power losses do not supply those inputs by direct substitution.

\section{Random Euler products and arithmetic transfer}\label{random:section}

All random variables indexed by distinct primes are independent unless a
different dependence is explicitly specified. Constants are uniform in the
parameters appearing in a statement; dependence on a fixed number field is
allowed. We use closed intervals when counting real zeros, and count a zero at
an endpoint once.

\subsection{Analytic construction and Gaussian comparison}

We first give a construction which also applies to the prime ideals of a fixed
number field. Write \(q_{\mathfrak p}=N\mathfrak p\), and assume
\begin{equation}\label{random:prime-theorem}
 \Theta_K(y):=\sum_{q_{\mathfrak p}\le y}\log q_{\mathfrak p}
 =y+O_K\bigl(y e^{-c_K\sqrt{\log y}}\bigr).
\end{equation}
Repeated norms are counted with their multiplicities. For \(K=\mathbb Q\)
this follows, for example, from \cite[Theorem 1.1]{JohnstonYang2022}:
the contribution of proper prime powers to \(\psi(y)\) is
\(O(\sqrt y\log^2 y)\), and any fixed power of \(\log y\) is absorbed by
decreasing the positive constant in the exponential.

Fix \(0<\theta_*\le1\), \(\eps_*>0\), and \(A_*<\infty\). Our symmetric
Euler class consists of
\begin{equation}\label{random:ternary-law}
 \Pbb(X_{\mathfrak p}=1)=\Pbb(X_{\mathfrak p}=-1)=\theta_{\mathfrak p}/2,
 \quad \Pbb(X_{\mathfrak p}=0)=1-\theta_{\mathfrak p},\quad
 |\theta_{\mathfrak p}-\theta|\le A_*q_{\mathfrak p}^{-\eps_*},
 \quad \theta_*\le\theta\le1.
\end{equation}
Put
\[
 H_X(s)=\sum_{\mathfrak p}\sum_{k\ge1}
       \frac{X_{\mathfrak p}^k}{kq_{\mathfrak p}^{ks}},\qquad
 L_X(s)=e^{H_X(s)},\qquad
 G_X(w)=-e^{-w}\frac{L_X'}{L_X}(1/2+e^{-w}).
 \tag{R.1}\label{random:definitions}
\]

\begin{lemma}[Analytic versions]\label{random:analytic-construction}
There is a single event of probability one on which these functions are
holomorphic in \(\Re s>1/2\), respectively \(|\Im w|<\pi/2\), and
\[
 -\frac{L_X'}{L_X}(s)=
 \sum_{\mathfrak p,k\ge1}(\log q_{\mathfrak p})
               X_{\mathfrak p}^kq_{\mathfrak p}^{-ks}.
\]
The function \(L_X\) never vanishes, and \(L_X'\) and \(G_X\) are not
identically zero. Their real zeros correspond under \(s=1/2+e^{-w}\),
with multiplicities preserved.
\end{lemma}
\begin{proof}
Let \(\Gamma\) be a circle with closed interior in \(\Re s>1/2\), and
\(\sigma_0=\min_\Gamma\Re s>1/2\). In the deterministic Hilbert space
\(L^2(\Gamma,|ds|)\), independence and zero means give
\[
 \E\left\|\sum_{M<q_{\mathfrak p}\le N}
       X_{\mathfrak p}q_{\mathfrak p}^{-s}\right\|_2^2
 \le |\Gamma|\sum_{q_{\mathfrak p}>M}q_{\mathfrak p}^{-2\sigma_0}
 \longrightarrow0.
\]
The last series converges by \eqref{random:prime-theorem}. For Hilbert-valued
independent centered sums \(S_j\), conditional Jensen and the first crossing
of a level \(\lambda\) imply
\(\lambda\Pbb(\max_{j\le n}\|S_j\|>\lambda)
 \le\E[\|S_n\|\mathbf1_{\{\max\|S_j\|>\lambda\}}]\).
Integrating against \(2\,d\lambda\) and using Cauchy--Schwarz proves
\(\E\max_{j\le n}\|S_j\|^2\le4\E\|S_n\|^2\).
Choose successive tails whose variances are at most \(2^{-4j}\).
The probability that such a tail has supremum exceeding \(2^{-j}\)
is \(O(2^{-2j})\). Borel--Cantelli therefore gives almost sure convergence
in the boundary Hilbert space. Cauchy's formula bounds the supremum on
each smaller disc by its boundary \(L^2\) norm. A countable covering gives
local uniform convergence throughout the half-plane.

On each smaller half-plane, all terms with \(k\ge2\), together with
any fixed number of their derivatives, converge absolutely: their
majorants are \(C_j(\log q_{\mathfrak p})^j q_{\mathfrak p}^{-2\sigma_1}\)
with \(\sigma_1>1/2\). This proves the analytic assertions and permits
differentiation. Exponentiation proves nonvanishing.

There is almost surely an active prime ideal, since eventually
\(\theta_{\mathfrak p}\ge\theta_*/2\). If an active prime lies above the
rational prime \(p\), let \(f_1,\ldots,f_r\) be the residue degrees of
all primes above \(p\), and set \(M=2\operatorname{lcm}(f_1,\ldots,f_r)\).
The coefficient of \((p^M)^{-s}\) in the absolutely convergent logarithmic
derivative on \(\Re s>1\) is
\[
 (\log p)\sum_{i:X_{\mathfrak p_i}\ne0}f_i>0.
\]
Thus cancellation between equal norms cannot make that derivative
identically zero. Uniqueness here follows directly by multiplying a
Dirichlet series by its least nonzero index to the power \(s\) and letting
real \(s\) tend to infinity. Finally \(ds/dw=-e^{-w}\), \(L_X(s)\), and
\(e^{-w}\) are nonzero, which proves the assertion about multiplicity.
The same coefficient argument is deterministic: it also proves
\(L_f'\not\equiv0\) whenever the ideal Euler coefficients take values
in \(\{0,\pm1\}\) and at least one prime ideal is active.
\end{proof}
The following more general model will be needed for real coefficients
which need not have the symmetric three-point law.
Let \(a_{p,k}=a_{p,k}(Z_p)\) be real, \(|a_{p,k}|\le D\), and put
\begin{align}
 b_p&=\E a_{p,1}=O(p^{-1}),&
 v_p&=\operatorname{Var}(a_{p,1}),&
 c_p&=\E a_{p,2},\notag\\
 \sum_{p\le x}v_p\log p&=vx+O(xe^{-c\sqrt{\log x}}),&
 \sum_{p\le x}c_p\log p&=mx+O(xe^{-c\sqrt{\log x}}),
 \quad v>0. \label{random:WP}
\end{align}
Here \(m\) may have either sign. Define
\[
 F(a)=\sum_p(\log p)\sum_{k\ge1}a_{p,k}p^{-k(1/2+a)},\qquad
 G(w)=e^{-w}F(e^{-w}).
\]

\begin{lemma}[General real model]\label{random:general-model}
These series have holomorphic versions on \(\Re a>0\) and
\(|\Im w|<\pi/2\). In every fixed closed right sector, for bounded \(a,b\),
\begin{equation}\label{random:mean-covariance}
 \E[aF(a)]=m/2+O(|a|),\qquad
 \operatorname{Cov}(aF(a),bF(b))
       =\frac{vab}{(a+b)^2}+O(|ab|).
\end{equation}
The covariance displayed is bilinear; for the conjugated covariance
replace \(b\) by \(\bar b\). For \(R<\pi/2\), \(t\ge\log2\), and \(q\ge2\),
\begin{equation}\label{random:analytic-moments}
 \left\|\sup_{|w-t|\le R}|G(w)|\right\|_q\le C_R\sqrt q .
\end{equation}
The same conclusion holds for each fixed derivative on a smaller disc.
For the symmetric model, these statements hold with primes replaced by
prime ideals and \(m=v=\theta\).
\end{lemma}
\begin{proof}
Apply the boundary Hilbert-space argument above to the centered prime
terms. The prime means and the terms with \(k\ge2\) are absolutely
convergent on compact subsets. To calculate their singular parts, write
\(\Theta(t)=\alpha t+E(t)\), where \(E(t)\ll t e^{-c\sqrt{\log t}}\).
Partial integration gives
\[
 \int_{1^-}^{\infty}t^{-1-z}\,d\Theta(t)
 =\frac{\alpha}{z}+\alpha+
 (1+z)\int_1^\infty E(t)t^{-2-z}\,dt.
\]
The error and every fixed derivative are bounded for \(\Re z\ge0\)
and bounded \(z\), since
\(\int_0^\infty (1+u)^j e^{-c\sqrt u}\,du<\infty\).
Differentiation gives the corresponding \(z^{-2}\) formula with
\((\log p)^2\). In the mean only \(k=2\) contributes a pole.
In the covariance only \(k=l=1\) contributes a pole; all other terms
are bounded by \(C\sum_p(\log p)^2p^{-3/2}\).
This proves \eqref{random:mean-covariance}. The perturbation
\(\theta_{\mathfrak p}-\theta\) is absolutely summable after multiplication
by \(q_{\mathfrak p}^{-1}(\log q_{\mathfrak p})^j\), proving the ideal version.

For clarity, the elementary bounded-variable inequality used for moments
is as follows. If a centered real variable \(U\) lies in an interval of
length \(d\), then the second derivative of
\(\log\E e^{tU}\) is a tilted variance, at most \(d^2/4\).
Integrating twice gives \(\E e^{tU}\le e^{t^2d^2/8}\).
For any real or imaginary projection of a centered prime block of \(aF(a)\),
the interval length is at most
\(C|a|(\log p)p^{-1/2-\Re a}\). The sum of its squares is bounded in
a fixed right sector, by partial integration of the prime theorem.
Independence, the preceding exponential bound, and tail integration
therefore give \(L^q\) norm \(O(\sqrt q)\).
The means are bounded by the formula already proved.
Choose \(R<R_+<\pi/2\). Cauchy's formula bounds the supremum on the
disc of radius \(R\) by a constant times the angular average on the circle
of radius \(R_+\). Minkowski gives \eqref{random:analytic-moments}.
The derivative assertion follows from Cauchy's formula once more.
\end{proof}

Let \(W\) be the isonormal Gaussian process on \(L^2(0,\infty)\):
if \((e_j)\) is an orthonormal basis and \(Z_j\) are independent standard
Gaussians, set \(W(f)=\lim_n\sum_{j\le n}\langle f,e_j\rangle Z_j\) in
\(L^2\). Parseval proves convergence and
\(\E W(f)W(h)=\langle f,h\rangle\); applying the characteristic function
formula to every finite linear combination proves joint Gaussianity.
For \(f_\delta(x)=2\delta\sqrt{x}\,e^{-\delta x}\), put \(g(t)=W(f_{e^{-t}})\).
Thus
\begin{equation}\label{random:gaussian-kernel}
 \E g(t)g(s)=r(t-s),\qquad r(h)=\operatorname{sech}^2(h/2),\qquad
 \mathcal G(t)=m/2+(\sqrt v/2)g(t).
\end{equation}

The next lemma proves directly the special case of the Gaussian Rice formula
used here; see also \cite[Theorem~3.2]{AzaisWschebor2009} for the general formula.

\begin{lemma}[Gaussian paths and exact level intensity]\label{random:gaussian-regularity}
The process $g$ has a $C^2$ version. For every fixed real level $u$ and
compact interval $I$ of length $T$, its level-$u$ zeros are almost surely
finite and simple, no fixed endpoint is a zero, and
\[
 \E N_u(I)=\frac{e^{-u^2/2}}{\pi\sqrt2}\,T.
\]
\end{lemma}
\begin{proof}
Write $\phi_t=f_{e^{-t}}$. For each compact interval $J$ and $0\le k\le3$,
$\partial_t^k\phi_t(x)$ is $2e^{-t}\sqrt{x}e^{-e^{-t}x}$ times a polynomial
in $e^{-t}x$, so $\int_J\|\partial_t^k\phi_t\|_2^2\,dt<\infty$.
Parseval and dominated convergence show that the Gaussian partial sums
are Cauchy in $L^2(\Omega;H^3(J))$, where
$\|h\|_{H^3(J)}^2=\sum_{k=0}^3\int_J|h^{(k)}|^2$.
The elementary inequality
\[
 \|h\|_\infty\le |J|^{-1/2}\|h\|_2+|J|^{1/2}\|h'\|_2
 \qquad(h\in H^1(J))
\]
follows by integrating from a point with
$|h(t_0)|\le |J|^{-1/2}\|h\|_2$.
Applying it to the first three derivatives, starting at order zero,
gives a $C^2$ representative. Versions on nested integer intervals agree
on their overlaps, first at rational points and then by continuity.

On the event $\sup_J|g''|\le K$, a level-$u$ zero with zero derivative
forces $|g(t_j)-u|\le Kh^2/2$ at a point of a mesh of spacing $h$.
The marginal density is bounded by $(2\pi)^{-1/2}$, so the probability
is $O_J(Kh)$ by the union bound. Let $h\downarrow0$, then $K\to\infty$.
An infinite level set in a compact interval would have an accumulation
point with zero derivative; thus all zeros are finite and simple.
Every fixed endpoint, and simultaneously every dyadic mesh point, avoids
the level almost surely.

Let $C_n$ count strict crossings on the $2^n$ equal subintervals of $I$.
Subdivision adds zero or two crossings. Finitely many simple zeros imply
$C_n\uparrow N_u(I)$, and stationarity and monotone convergence give
$\E N_u(I)=\lim_n2^n p_u(T2^{-n})$.
For completeness, set $U_h=(g(0)+g(h))/2$ and
$V_h=(g(h)-g(0))/h$. These are independent Gaussians with variances
$(1+r(h))/2\to1$ and $2(1-r(h))/h^2\to1/2$.
A crossing occurs exactly when $|U_h-u|<h|V_h|/2$.
Integrating the density of $U_h$ over this interval and using domination
by $C|Z|$ for one standard Gaussian $Z$ gives
\[
 \lim_{h\downarrow0}\frac{p_u(h)}h
 =\E|N(0,1/2)|\,\frac{e^{-u^2/2}}{\sqrt{2\pi}}
 =\frac{e^{-u^2/2}}{\pi\sqrt2}.
\]
\end{proof}

\begin{lemma}[Smooth comparison]\label{random:gaussian-comparison}
If \(t_1,\ldots,t_d\ge\log2\), \(b=\max_j e^{-t_j}\), and \(\Phi\) is
bounded and \(C^3\), let \(M_k\) be the largest supremum norm of a
specified \(k\)-th partial derivative. Then
\[
 |\E\Phi((G(t_j)))-\E\Phi((\mathcal G(t_j)))|
 \le C(dbM_1+d^2b^2M_2+d^3b^3M_3).
 \tag{R.2}\label{random:GC}
\]
No separation or nonsingularity condition is imposed on the times.
\end{lemma}
\begin{proof}
Center the vectors of whole prime blocks, calling them \(U_p\).
Their coordinates have absolute value at most
\(Cb(\log p)p^{-1/2}\), so
\(\sum_p\E\|U_p\|_1^3\le Cd^3b^3\).
Independent Gaussian blocks with the same covariances satisfy the same
bound, by Minkowski and the one-dimensional Gaussian third moment.
Replace finite blocks successively. In Taylor's formula the terms of
orders zero, one, and two cancel; the remainder is at most
\(M_3\|U_p\|_1^3/6\). Passing to infinite sums uses \(L^2\) convergence
and bounded continuity. The means differ by \(O(b)\) in each coordinate,
giving the first error. For Gaussian vectors of covariance
\(\Sigma_u=(1-u)\Sigma_0+u\Sigma_1\), integration by parts gives
\[
 \frac{d}{du}\E\Phi(Z_u)
  =\frac12\sum_{j,k}(\Sigma_1-\Sigma_0)_{jk}
                    \E\partial_{jk}\Phi(Z_u).
\]
One first adds \(\epsilon I\) to both matrices, differentiates their
densities, and then lets \(\epsilon\downarrow0\).
Equation \eqref{random:mean-covariance} gives the second error.
The prime-ideal proof is identical, with its sums evaluated by
\eqref{random:prime-theorem}.
\end{proof}

\subsection{Uniform density from discrete prime variables}

\begin{lemma}[A two-atom density criterion]\label{random:uniform-density}
Suppose \(G_\delta=\sum_p V_{p,\delta}(Z_p)\), \(0<\delta\le1/2\), converges
in probability, with deterministic centering permitted. Assume that for
every sufficiently large \(p\) two distinct atoms \(x_p,y_p\) have
probabilities at least \(\eta>0\), and, for bounded real numbers \(d_p\),
\[
 c\delta |d_p|(\log p)p^{-1/2-\delta}
 \le |V_{p,\delta}(x_p)-V_{p,\delta}(y_p)|
 \le C\delta(\log p)p^{-1/2-\delta}.
\]
Assume also \(\sum_{u<p\le2u}d_p^2\log p\ge cu\) for every sufficiently
large \(u\). Then \(G_\delta\) has a continuous density whose supremum norm
is bounded independently of \(\delta\). Every fixed derivative of this
density is uniformly bounded. In particular
\[
 \sup_{\delta,z}\Pbb(|G_\delta-z|\le a)\le Ca,\qquad
 \sup_{\delta,z}\E(\log^+|G_\delta-z|^{-1})^q\le C\Gamma(q+1)
 \quad(q>0).
\]
\end{lemma}
\begin{proof}
If \(\phi_p(\tau)=\E e^{i\tau V_{p,\delta}}\) and \(D_{p,\delta}\)
is the difference of the two displayed values, an independent copy gives
\[
 1-|\phi_p(\tau)|^2
 =\sum_{x,y}\Pbb(Z_p=x)\Pbb(Z_p=y)
       [1-\cos(\tau(V_{p,\delta}(x)-V_{p,\delta}(y)))].
\]
Retaining the two ordered atom pairs proves, when \(|\tau D_{p,\delta}|\le1\),
\[
 |\phi_p(\tau)|\le
 \exp\{-c\tau^2\delta^2 d_p^2(\log p)^2p^{-1-2\delta}\}.
\]
Put \(s=1/2+\delta\), \(T=2+|\tau|\), \(B=C_1T(\log T)^2\), and
\(P=\max(P_0,B^{1/s})\). For large \(T\), \(\log P\ll\log T\), and
\((\log u)u^{-s}\) decreases for \(u\ge P\). Taking \(C_1\) large
ensures the local restriction for every \(p>P\).
The dyadic lower bound yields
\[
 \sum_{p>P}d_p^2(\log p)^2p^{-1-2\delta}
 \ge cP^{-2\delta}\sum_{j\ge0}(\log P+j\log2)\,2^{-2\delta j}.
\]
For \(q_\delta=2^{-2\delta}\in[1/2,1)\),
\(\delta^2\sum j q_\delta^j
 =\delta^2q_\delta/(1-q_\delta)^2\ge c\).
Consequently the full characteristic function satisfies
\[
 |\phi(\tau)|\le e^{-c\tau^2P^{-2\delta}}
 \le \exp\{-c|\tau|/\log^2(2+|\tau|)\}.
\]
Here \(2\delta/s\le1\); finite products pass to the limit by convergence
in probability. Bounded frequencies cause no problem.
The last majorant, multiplied by any fixed power of \(|\tau|\), is
integrable uniformly in \(\delta\). Fourier inversion and differentiation
under the integral prove the density assertions. Integrating the density
over an interval proves the small-ball bound, and layer-cake integration
of \(q u^{q-1}\Pbb(|G_\delta-z|<e^{-u})\) proves the last assertion.
\end{proof}

\subsection{Joint large and small values in the symmetric model}

We return to \eqref{random:ternary-law}. All statements in this subsection
hold for fixed \(K\) under \eqref{random:prime-theorem}. Define
\(A(t)=\max_{|w-t|\le4/5}|G_X(w)|\).

\begin{lemma}[Joint large-value moments]\label{random:joint-large}
For \(1/2\)-separated \(t_1,\ldots,t_d\ge\log2\) and every fixed
\(\lambda>0\),
\[
 \E\exp\{\lambda\sum_j A(t_j)\}\le C_\lambda^d.
\]
\end{lemma}
\begin{proof}
Write
\(Z(w)=e^{-w}\sum_{\mathfrak p}X_{\mathfrak p}(\log q_{\mathfrak p})
q_{\mathfrak p}^{-1/2-e^{-w}}\).
On the larger discs \(|w-t_j|\le9/10\), the sum of the absolute values
of all higher-power terms is at most
\[
 C\delta_j\sum_{\mathfrak p}
   \frac{\log q_{\mathfrak p}}
   {q_{\mathfrak p}^{1+2c\delta_j}(1-q_{\mathfrak p}^{-1/2-c\delta_j})}
 \le C,\qquad \delta_j=e^{-t_j}.
\]
If \(b_{\mathfrak p}(w)\) is the coefficient of \(X_{\mathfrak p}\) in
\(Z(w)\), partial integration gives, for points in those discs,
\[
 \sum_{\mathfrak p}|b_{\mathfrak p}(w_j)b_{\mathfrak p}(w_k)|
 \le C\frac{\delta_j\delta_k}{(\delta_j+\delta_k)^2}
 \le Ce^{-|t_j-t_k|}.
\]
The row sums are bounded. Since
\(\E e^{aX_{\mathfrak p}}\le e^{a^2/2}\), every real signed combination
of real and imaginary parts of \(Z(w_j)\) has exponential moment
at most \(e^{C\lambda^2d}\).
Summing over the \(4^d\) choices of signs gives
\(\E e^{\lambda\sum|Z(w_j)|}\le4^de^{C\lambda^2d}\).
Cauchy's formula bounds each supremum on the smaller disc by nine times
the angular average on the larger circle. Jensen on the product of these
angular probability spaces, followed by the bound just obtained, proves
the result. Finite sums pass to the limit by Fatou.
\end{proof}

\begin{lemma}[Joint small values over a fixed number field]\label{random:joint-small}
Let \(K\) be fixed and assume \eqref{random:prime-theorem} and the
prime-ideal law \eqref{random:ternary-law}. Distinct prime ideals,
including those of equal norm, have independent variables.
There are \(h_0\ge1\), \(a_0>0\), and \(C_0\) such that for
\(h_0\)-separated \(t_1,\ldots,t_d\ge\log2\),
\begin{equation}\label{random:negative-moment}
 \E\exp\left\{a_0\sum_j\log^+|G_X(t_j)|^{-1}\right\}\le C_0^d.
\end{equation}
The following two quantitative estimates hold.
If \(\eps_0\le\delta_j=e^{-t_j}\le1/2\) and the logarithms are
\(1\)-separated, the joint density is bounded by
\begin{equation}\label{random:away-density}
 \exp\{Cd^5\log^2(2d/\eps_0)\}.
\end{equation}
If the times are \(h_0\)-separated, \(Q\ge Q_0\), \(\delta_j\le1/Q\), and \(n_j\ge1\) are integers
with \(\sum n_j\le N\), then, conditionally on all \(X_{\mathfrak p}\)
with \(q_{\mathfrak p}\le e^Q\),
\begin{equation}\label{random:conditional-small}
 \Pbb(|G_X(t_j)|\le e^{-n_j}\ (1\le j\le d)\mid
                    (X_{\mathfrak p})_{q_{\mathfrak p}\le e^Q})
 \le C_1^d e^{-\sum n_j}+C_2d^3(Q+1)^2e^{-Q/2+3N}.
\end{equation}
\end{lemma}
\begin{proof}
Write \(X_{\mathfrak p}=B_{\mathfrak p}R_{\mathfrak p}\), where \(B\)
is Bernoulli of mean \(\theta_{\mathfrak p}\) and \(R\) is an independent
symmetric sign. The entire block is
\[
 Y_{\mathfrak p}(\delta)
 =B_{\mathfrak p}(c_q(\delta)+R_{\mathfrak p}a_q(\delta)),\quad
 c_q(\delta)=\frac{\delta\log q}{q^{1+2\delta}-1},\quad
 a_q(\delta)=\frac{\delta(\log q)q^{1/2+\delta}}{q^{1+2\delta}-1}.
\]
First consider the Gram matrix
\(K_{jk}=\int_0^1e^{-(\delta_j+\delta_k)v}\,dv\).
Its least eigenvalue is at least
\(\lambda_0=\exp\{-Cd^2\log(2d/\eps_0)\}\).
Here are details of this potentially small eigenvalue. Order
\(x_j=1/2-\delta_j\) increasingly. Their gaps are at least
\((1-e^{-1})\eps_0\). The power-series expansion and Cauchy--Binet give
\[
 \det(e^{v_i x_j})\ge
 \frac{\prod_{i<j}(v_j-v_i)\prod_{i<j}(x_j-x_i)}
      {\prod_{k=0}^{d-1}k!}\quad(0\le v_1<\cdots<v_d).
\]
Every generalized Vandermonde in this expansion is nonnegative:
a linear combination of \(d\) distinct monomials has at most \(d-1\)
positive zeros, as follows inductively by dividing by the smallest power
and applying Rolle's theorem. Thus its determinant never changes sign
on ordered positive arguments; coalescing the arguments determines the
positive sign. Zero arguments follow by continuity.
The Gram determinant identity, restricted to
\(v_i\in[(i-1)/d,(i-1)/d+1/(3d)]\), now gives
\[
 \det K\ge
 \frac{e^{-d}(3d)^{-d}}{d!}\,
 \frac{(2/(3d))^{d(d-1)}
       ((1-e^{-1})\eps_0)^{d(d-1)}}
      {(\prod_{k=0}^{d-1}k!)^2}.
\]
The factor \(e^{-d}\) accounts for the row factors \(e^{-v_i/2}\)
after squaring. Since \(\operatorname{tr}K\le d\), the asserted
least-eigenvalue bound follows.

For the joint characteristic function, the phase difference between
the atoms \(X_{\mathfrak p}=1,-1\) is
\[
 D_{\mathfrak p}
 =2(\log q_{\mathfrak p})\sum_j
  \frac{\xi_j\delta_j q_{\mathfrak p}^{-1/2-\delta_j}}
       {1-q_{\mathfrak p}^{-1-2\delta_j}}.
\]
Their probabilities are eventually at least \(\theta_*/4\); hence
the local characteristic modulus is at most \(e^{-cD_{\mathfrak p}^2}\)
when \(|D_{\mathfrak p}|\le1\).
Put \(L_0=\log(2d/\eps_0)\), \(q_0=C_3d^4L_0^2\).
For \(\|\xi\|_\infty>e^{q_0}/\eps_0\), choose \(q>q_0\) by
\[
 d(q+1)\max_j(|\xi_j|\delta_j e^{-(1/2+\delta_j)q})=c_0.
\]
The left side is strictly decreasing for \(q\ge3\), starts above \(c_0\),
and tends to zero. Set \(b_j=\xi_j\delta_j e^{-\delta_jq}\),
\(B=\max|b_j|=c_0e^{q/2}/(d(q+1))\), and
\(g(v)=\sum b_je^{-\delta_jv}\).
In \(q<\log q_{\mathfrak p}\le q+1\) all local phase differences
have size at most one. Partial integration of
\eqref{random:prime-theorem}, using \(|g|+|g'|\le CdB\), gives
\[
 \sum_{e^q<q_{\mathfrak p}\le e^{q+1}}
 \frac{(\log q_{\mathfrak p})^2}{q_{\mathfrak p}}
       g(\log q_{\mathfrak p}-q)^2
 =\int_0^1(q+v)g(v)^2\,dv
   +O(qd^2B^2e^{-c_K\sqrt q}).
\]
The integral is at least \(q\lambda_0B^2\).
For the denominators in \(D_{\mathfrak p}\), write the perturbed sum
as \(g+e\), with \(|e|\ll dBe^{-q}\), and use
\((g+e)^2\ge g^2/2-e^2\). The lower bound therefore loses at most
\(O(qd^2e^{-2q}B^2)\), apart from a fixed factor in its main term.
The choice of \(q_0\) absorbs both errors, so
\(\sum D_{\mathfrak p}^2\ge c\lambda_0e^q/(d^2(q+1))\).
The coordinate of largest \(|\xi_j|\) also gives
\(e^q\ge c_0^{-1}d(q+1)\eps_0\|\xi\|_\infty\).
The full characteristic function is therefore bounded, outside the
cube just specified, by
\(\exp(-c\lambda_0\eps_0\|\xi\|_\infty/d)\).
Its integral is at most
\[
 (2e^{q_0}/\eps_0)^d+
 2^dd!\left(\frac{d}{c\lambda_0\eps_0}\right)^d
 \le \exp(Cd^5L_0^2).
\]
Fourier inversion proves \eqref{random:away-density}.

Next condition on \(q_{\mathfrak p}\le e^Q\) and center the remaining
blocks. Their covariance matrix has diagonal bounded below, because
\[
 \delta_j^2\int_{e^Q}^\infty
      (\log u)u^{-1-2\delta_j}\,du
 =\tfrac14(1+2\delta_jQ)e^{-2\delta_jQ}\ge e^{-2}/4,
\]
up to \(O(e^{-c_K\sqrt Q})\), when \(\delta_jQ\le1\).
The exact covariance is
\(\theta_{\mathfrak p}a_q(\delta_j)a_q(\delta_k)
 +\theta_{\mathfrak p}(1-\theta_{\mathfrak p})
c_q(\delta_j)c_q(\delta_k)\).
It is nonnegative, and its sum over any subset of primes is
\(O(e^{-|t_j-t_k|})\). Choose \(h_0\) so that the sum of all
off-diagonal bounds in each row is less than half the diagonal lower
bound. The covariance is then at least \(cI\), as is seen by expanding
its quadratic form and using \(2|z_jz_k|\le z_j^2+z_k^2\).
The sum of third \(\ell^1\)-moments of the tail blocks and their matching
Gaussians is
\[
 \le Cd^3\sum_{q_{\mathfrak p}>e^Q}
             (\log q_{\mathfrak p})^3q_{\mathfrak p}^{-3/2}
 \le Cd^3(Q+1)^2e^{-Q/2}.
\]
Apply the Taylor replacement argument to
\(\prod_j\psi(e^{n_j}z_j)\), where \(\psi=1\) on \([-1,1]\),
vanishes outside \([-2,2]\), and is a fixed smooth function between
zero and one. Its specified third derivatives are \(O(e^{3N})\).
The Gaussian density is at most \(C^d\), uniformly in the conditioned
translation, and the support has volume \(4^de^{-\sum n_j}\).
This proves \eqref{random:conditional-small}.

Finally put \(V=\sum_j\log^+|G_X(t_j)|^{-1}\), \(R=d+v\), \(v\ge0\),
\(N=\lceil BR\rceil\), and \(Q=DR\). Split the coordinates according
as \(\delta_j>1/Q\) or \(\delta_j\le1/Q\).
There are \(k=O(\log R)\) coordinates in the first group.
If their total loss exceeds \(N+k\), their integer parts admit an
allocation of total mass \(N\). Omitting zero entries, the union bound
and \eqref{random:away-density}, with \(\eps_0=1/Q\), give
\[
 \Pbb(\hbox{first loss}>N+k)
 \le \exp\{-BR+C_{B,D}(1+\log R)^7\}.
\]
Indeed there are at most \((N+k)^k\) allocations, each box has volume
at most \(2^ke^{-N}\), and the density exponent is
\(O(k^5\log^2(2kQ))\).
For the second group of size \(d_2\), a loss exceeding \(N+d_2\)
likewise admits total integer mass \(N\). The number of allocations
is at most \(\binom{N+d}{d}\le e^{E_BR}\),
\(E_B=1+\log(B+3)\).
Conditioning and \eqref{random:conditional-small} bound its probability by
\[
 e^{E_BR}\{C_1^de^{-N}+Cd^3(Q+1)^2e^{-Q/2+3N}\}.
\]
Choose first \(B>E_B+\log C_1+4\), and then
\(D/2>E_B+3(B+1)+5\), also \(D\ge Q_0\).
If \(V>2N+d\), one of the two group thresholds is exceeded.
Thus \(\Pbb(V>C_4(d+v))\le C_5e^{-c_4(d+v)}\), after increasing
constants for bounded \(R\). The density estimate in dimension one
excludes atoms at zero. Integrating the last tail with
\(0<a_0<c_4/(2C_4)\) proves \eqref{random:negative-moment}.
\end{proof}

\begin{corollary}[One-point negative moment with fixed omissions]
\label{random:ideal-onepoint-negative}
Let \(K\) be a fixed number field satisfying \eqref{random:prime-theorem},
and let \(\mathcal S\) be a fixed finite set of prime ideals.
For each prime ideal take an independent variable
\[
 \Pbb(X_{\mathfrak p}=\pm1)=\theta_{\mathfrak p}/2,\qquad
 \Pbb(X_{\mathfrak p}=0)=1-\theta_{\mathfrak p}.
\]
Suppose \(0\le\theta_{\mathfrak p}\le1\) for all \(\mathfrak p\), and
\(|\theta_{\mathfrak p}-\theta|\le A_*(N\mathfrak p)^{-\eps_*}\)
outside \(\mathcal S\), with \(0<\theta_*\le\theta\le1\).
Define the analytic normalized logarithmic derivative \(G_X\) by
\eqref{random:definitions}, with the sum over prime ideals.
There are \(a_0>0\) and \(C<\infty\), depending only on these fixed
data, such that
\begin{equation}\label{random:ideal-negative-bound}
 \sup_{t\ge\log2}\E|G_X(t)|^{-a_0}\le C.
\end{equation}
In particular one may set \(\theta_{\mathfrak p}=0\) at every prime
in \(\mathcal S\), so the corollary permits fixed ramified omissions,
including the ramified prime of \(\mathbb Q(i)\).
No independence is imposed on rational norms: the independent
coordinates are the distinct prime ideals.
\end{corollary}
\begin{proof}
Enlarge the class constant to
\[
 A_*'=\max\left(A_*,\,\max_{\mathfrak p\in\mathcal S}
                                  (N\mathfrak p)^{\eps_*}\right),
\]
with the second maximum omitted when \(\mathcal S\) is empty.
Since \(|\theta_{\mathfrak p}-\theta|\le1\), the full prime-ideal law
now satisfies \eqref{random:ternary-law} with \(A_*'\).
Apply Lemma \ref{random:joint-small} with \(d=1\); its separation
condition is then empty. The point has no atom at zero, and
\[
 |G_X(t)|^{-a_0}
 \le \exp\{a_0\log^+|G_X(t)|^{-1}\},
\]
which proves \eqref{random:ideal-negative-bound}.
To make explicit why finite omissions cause no hidden rational-prime
reduction, the proof of that lemma uses the prime-ideal counting measure
\(\sum_{\mathfrak p}(\log N\mathfrak p)\delta_{N\mathfrak p}\).
Equal norms contribute separate independent characteristic factors.
Its large-prime Fourier windows may start beyond all of
\(\mathcal S\), and its conditional tail estimate is uniform in every
value of the finitely many conditioned blocks.
Thus zero probabilities at the omitted primes do not enter any tail
covariance lower bound. This argument uses the fixed-field
prime-ideal theorem; it does not infer the corollary from the
rational-prime density criterion in Lemma \ref{random:uniform-density}.
\end{proof}

\begin{lemma}[Jensen bounds and exponential zero moments]\label{random:zero-exponential}
Let \(N_X^{\rm mult}(u,T)\) count the real zeros of \(G_X\) in
\([u,u+T]\), with multiplicity. There are \(a,b>0\) such that
\[
 \E e^{aN_X^{\rm mult}(u,T)}\le e^{b(T+1)}
       \quad(u\ge\log2,\ T\ge1).
\]
The constants are uniform over \eqref{random:ternary-law}.
\end{lemma}
\begin{proof}
For a holomorphic \(f\not\equiv0\), let \(m\) and \(M\) be its maxima
on the concentric discs of radii \(1/8\) and \(3/4\) about \(t\).
Choose \(z\) in the smaller disc attaining \(m>0\).
The interval \([t-1/4,t+1/4]\) is contained in \(|w-z|<1/2\),
and \(|w-z|\le5/8\) lies in the larger disc.
Jensen on radii approaching \(5/8\), avoiding boundary zeros, gives
\[
 N_f([t-1/4,t+1/4])\le
 \frac{\log(M/m)}{\log(5/4)}.
 \tag{R.3}\label{random:shifted-jensen}
\]
This includes endpoints and all multiplicities.
For \(f=G_X\), the numerator is at most
\(A(t)+\log^+|G_X(t)|^{-1}\).
Take \(t_j=u+j/2\), \(0\le j\le\lceil2T\rceil\), which cover the
desired interval. Partition these indices into a fixed number \(L\)
of residue classes with \(L/2\ge h_0\).
Hölder across classes and \eqref{random:negative-moment} give
\[
 \E\exp\left\{\frac{a_0}{L}
                   \sum_j\log^+|G_X(t_j)|^{-1}\right\}\le C^{2T+2}.
\]
Lemma \ref{random:joint-large} controls the sum of the \(A(t_j)\).
Cauchy--Schwarz and a sufficiently small \(a\) now prove the assertion.
\end{proof}

\subsection{The strong random zero theorem}\label{random:strong-proof}

\begin{theorem}\label{random:strong-zero-theorem}
For the symmetric Euler class over the rational primes, set
\[
 c_\theta=\frac{e^{-\theta/2}}{\pi\sqrt2}.
\]
For every deterministic \(u\ge\log2\), \(T\ge1\), and
\(\diamond\in\{{\rm dist},{\rm mult}\}\),
\begin{equation}\label{random:strong-expectation}
 \bigl|\E N_X^\diamond(u,T)-c_\theta T\bigr|
       \le Ce^{-5u/56}.
\end{equation}
For every \(\eta>0\) there are positive \(c_\eta,C_\eta\) such that
\begin{equation}\label{random:strong-concentration}
 \Pbb\bigl(|N_X^\diamond(u,T)-c_\theta T|>\eta T\bigr)
       \le C_\eta e^{-c_\eta T}.
\end{equation}
Moreover the limit
\[
 B_X^\diamond(u)=\lim_{T\to\infty}
           \{\E N_X^\diamond(u,T)-c_\theta T\}
\]
exists, has absolute value at most \(Ce^{-5u/56}\), and the error in
this limit is \(O(e^{-5(u+T)/56})\). The notation \(B_X^\diamond\)
denotes a deterministic quantity depending on the law.
All constants are uniform over the fixed Euler class.
These estimates concern each deterministic
interval; they do not assert a single event valid for every interval.
\end{theorem}

\begin{proof}[Proof of the expectation estimate]
We record both the Gaussian crossing calculation and the control of
multiple zeros, since sign changes alone would not prove
\eqref{random:strong-expectation}.
Let \(p_\theta(h)\) be the probability of opposite strict signs for
\(\mathcal G(0),\mathcal G(h)\), where now \(m=v=\theta\).
Put
\[
 U=(g(0)+g(h))/2,\qquad V=(g(h)-g(0))/h.
\]
They are independent centered Gaussians, with variances
\((1+r(h))/2=1+O(h^2)\) and \(2(1-r(h))/h^2=1/2+O(h^2)\).
The crossing event is
\(|U+\sqrt\theta|<h|V|/2\).
If \(q_\sigma\) is the density of a centered Gaussian of variance
\(\sigma\), then
\[
 \frac{p_\theta(h)}h
 =\E\left[|V|\int_{-1/2}^{1/2}
 q_{(1+r(h))/2}(-\sqrt\theta+h|V|z)\,dz\right]
 =c_\theta+O(h^2),\quad 0<h\le1/2.
\]
The linear Taylor term integrates to zero, the second derivative of
the density is uniformly bounded, and \(\E|V|^3=O(1)\).
The leading term is
\((2\pi)^{-1/2}e^{-\theta/2}/\sqrt\pi=c_\theta\).
All bounds are uniform in \(\theta\in[\theta_*,1]\).
The same calculation for the general process in
\eqref{random:gaussian-kernel} gives
\begin{equation}\label{random:crossing-constant}
 p_{m,v}(h)=c(m,v)h+O(h^3),\qquad
 c(m,v)=\frac1{\pi\sqrt2}\exp(-m^2/(2v)).
\end{equation}

For one or two Euler coordinates at times at least \(t\), smooth a
half-line or a strict crossing test on scale \(\epsilon=e^{-t/2}\).
Each specified \(k\)-th derivative is \(O(\epsilon^{-k})\).
The Gaussian marginals have bounded densities, and
\eqref{random:GC} therefore gives
\begin{align}
 \Pbb(|G_X(v)|\le a)&\le Ca+Ce^{-v/2},&
 \Pbb(G_X(v)=0)&\le Ce^{-v/2},\label{random:soft-small}\\
 |\Pbb(G_X(v)G_X(v+h)<0)-p_\theta(h)|
    &\le Ce^{-v/2}. \label{random:sign-comparison}
\end{align}
For example, the smooth crossing test is
\(a_\epsilon(x)(1-a_\epsilon(y))+
(1-a_\epsilon(x))a_\epsilon(y)\), where \(a_\epsilon\) is a
smooth step between \(-\epsilon\) and \(\epsilon\).
Its disagreement with strict crossing is supported on the two
marginal strips. Thus no lower bound on the two-point covariance
eigenvalue is used.

Lemma \ref{random:general-model} and Cauchy's formula give
\[
 \sup_{v\ge\log2}\E\sup_{[v,v+1]}|G_X''|^8<\infty.
\]
Lemma \ref{random:zero-exponential} gives a uniform fourth moment for
the multiplicity count on a unit interval.
For a cell \(I=[v,v+d]\), \(0<d\le1/2\), write \(N_I\) for its
multiplicity count, \(D_I=\sup_I|G_X''|\), and choose \(K=d^{-1/4}\).
If \(N_I\ge2\), Rolle's theorem, including a repeated root, gives a
point with derivative zero and a point with value zero. Hence, when
\(D_I\le K\), \(|G_X(v)|\le Kd^2\).
Markov and \eqref{random:soft-small} imply
\[
 \Pbb(N_I\ge2)\le C(d^{7/4}+e^{-v/2}),\qquad
 \E[N_I\mathbf1_{\{N_I\ge2\}}]
       \le C(d^{21/16}+e^{-3v/8}).
 \tag{R.4}\label{random:cell-excess}
\]
The second bound uses Hölder with the fourth zero-count moment.
At a deterministic point \(v\), its root multiplicity \(Z(v)\)
similarly satisfies \(\E Z(v)\le Ce^{-3v/8}\).

Consider \([t,t+L]\), \(0<L\le1\).
Take \(h=\tfrac12 e^{-2t/7}\), \(n=\lceil L/h\rceil\ge1\),
and \(d=L/n\). Let \(S\) be the strict sign-change count on this mesh.
Every simple interior zero which is the only zero in its cell is
detected by \(S\); all other zeros are accounted for either by
crowded cells or by mesh endpoints. Thus
\[
 S\le N^{\rm dist}\le N^{\rm mult}
 \le S+\sum_I N_I\mathbf1_{\{N_I\ge2\}}+
                          2\sum_{\text{mesh }v}Z(v).
\]
Equations \eqref{random:sign-comparison}, \eqref{random:cell-excess},
and the crossing calculation give
\[
 |\E S-c_\theta L|\le C(h^2+h^{-1}e^{-t/2}),\qquad
 \E(N^{\rm mult}-S)\le C(h^{5/16}+h^{-1}e^{-3t/8}).
\]
Here \(n\le1+h^{-1}\), and \(nd^{21/16}=Ld^{5/16}\le h^{5/16}\).
Both leading exponents in the second bound equal \(5t/56\).
Consequently
\begin{equation}\label{random:short-expectation}
 |\E N^\diamond(t,L)-c_\theta L|\le Ce^{-5t/56},
                    \qquad 0\le L\le1.
\end{equation}
For \(L=0\) use the point-multiplicity estimate.

Partition a longer closed interval into unit intervals and a last
fraction. The sum of their counts overcounts precisely the shared
endpoint roots; their expectations form a convergent geometric sum.
Summing \eqref{random:short-expectation} proves
\eqref{random:strong-expectation}.
The same argument applied to \([u+T_1,u+T_2]\), with its common
endpoint correction, bounds the difference of the two centered
expectations by \(Ce^{-5(u+T_1)/56}\), for \(T_2\ge T_1\).
The Cauchy criterion proves the asserted limit and remainder.
No equality between the two possible limits is asserted.
\end{proof}

For the concentration proof we give the late-interval estimates explicitly.
They use a fixed mesh, chosen after the required tolerance.

\begin{lemma}[Crowded cells and small mesh values]\label{random:late-cells}
Fix \(\tau,\zeta>0\). There is a sufficiently small fixed \(h>0\)
such that, for any mesh of spacing \(h\) in an interval of length at
most \(T\) starting at \(v\ge\log2+\tau T\), with at least one cell,
\[
 \Pbb\left(\sum_I N_I\mathbf1_{\{N_I\ge2\}}>\zeta T\right)
       \le Ce^{-cT}.
\]
For this \(h\), there is a fixed \(\epsilon>0\) such that
\[
 \Pbb\left(\sum_{\text{mesh }x}
                \mathbf1_{\{|G_X(x)|\le\epsilon\}}>\zeta T\right)
       \le Ce^{-cT}.
\]
One may decrease \(h\), and then decrease \(\epsilon\), while retaining
these conclusions.
\end{lemma}
\begin{proof}
Fix \(H_0\ge\max(h_0,1)\). For cells of length at most \(1/2\)
whose centers \(c_i\) are \(H_0\)-separated, Jensen and
Lemmas \ref{random:joint-large}--\ref{random:joint-small} imply
\[
 \E e^{a_N\sum_iN_i}\le C_N^k,\qquad
 \E e^{\sum_iD_i}\le C_D^k,\quad D_i=\sup_{I_i}|G_X''|.
 \tag{R.5}\label{random:joint-cell-moments}
\]
Indeed Jensen at the center uses inner radius \(1/4\) and outer radius
\(3/4\), or the weaker constant \(\log(5/4)^{-1}\);
Cauchy gives \(D_i\le8A(c_i)\).
Choose \(a_N>0\) small enough to use Cauchy--Schwarz and
\eqref{random:negative-moment}.

For every fixed \(0<z<e^{-1}\) and arbitrarily large fixed \(B\),
the conditional estimate \eqref{random:conditional-small} gives
\begin{equation}\label{random:late-small-ball}
 \Pbb(|G_X(c_i)|\le z\text{ for all }i\in S)
       \le (C_s z)^{|S|}+C_{B,z,\tau}e^{-BT}.
\end{equation}
To verify uniformity, put \(n_z=\lfloor\log(1/z)\rfloor\ge1\),
take \(Q=DT\), and \(N=n_z|S|\). For large \(T\),
\(Qe^{-c_i}\le DT e^{-\tau T}/2\le1\).
As \(|S|\le T+2\), the error in
\eqref{random:conditional-small} is at most
\(C(T+2)^3(DT+1)^2e^{-DT/2+3n_z(T+2)}\).
Choose \(D/2>B+3n_z+2\); bounded \(T\) is absorbed in the constant.
Also \(e^{-n_z}\le ez\), giving the first term.

For crowded cells choose \(K=h^{-1/4}\) and \(z=h^{7/4}\).
The Rolle argument gives
\(\{N_i\ge2\}\subset\{|G_X(c_i)|\le z\}\cup\{D_i>K\}\).
For any separated collection of \(k\) cells, expand this union over
subsets and apply Hölder with exponents \(8/7\) and \(8\).
Using \eqref{random:late-small-ball} and
\eqref{random:joint-cell-moments}, the probability that all cells
are crowded is at most
\[
 (p_0^{7/8}+p_D^{1/8})^k+
       \epsilon_T^{7/8}(1+p_D^{1/8})^k,
 \quad p_0=C_sh^{7/4},\quad p_D=C_De^{-h^{-1/4}},
 \quad \epsilon_T=C_Be^{-BT}.
 \tag{R.6}\label{random:crowd-probability}
\]
The two displayed contributions are a sum, including for an empty
subset. Because \(B\) can be arbitrarily large, this is
\(p(h)^k+C_Be^{-BT}\), where
\[
 p(h)=O(h^{49/32})+O(e^{-h^{-1/4}/8}).
\]
Hölder once more, now with exponents \(4\) and \(4/3\), yields
\[
 \E\left[e^{(a_N/4)\sum_iN_i}
                   \mathbf1_{\{N_i\ge2\ \forall i\}}\right]
 \le q(h)^k+C_N^{k/4}C_B^{3/4}e^{-3BT/4},
\]
where
\(q(h)=C_N^{1/4}p(h)^{3/4}
 =O(h^{147/128})+O(e^{-3h^{-1/4}/32})=o(h)\).
Expand the exponential of \(\sum Y_i\), \(Y_i=N_i\mathbf1_{\{N_i\ge2\}}\),
as a product of \(1+(e^{a_NY_i/4}-1)\), and use the last bound
for every subset. For a separated class of \(m\) cells this gives
\[
 \E e^{(a_N/4)\sum_iY_i}\le
 (1+q(h))^m+C_B^{3/4}e^{-3BT/4}(1+C_N^{1/4})^m
 \le2e^{q(h)m},
\]
by choosing \(B\) sufficiently large.
Partition the complete mesh into \(L=\lceil H_0/h\rceil\)
residue classes. Hölder across classes gives
\(\E e^{a_N\sum Y_i/(4L)}\le2e^{q(h)n/L}\).
Since \(n\le T/h\), its Markov exponent at \(\zeta T\) is at most
\[
 \left[-\frac{a_N\zeta h}{4(H_0+1)}
                   +\frac{q(h)}{H_0}\right]T.
\]
Choose \(h\) so that this is strictly negative.

For the small mesh indicators \(J_\epsilon\), the same subset expansion
using \eqref{random:late-small-ball} gives
\[
 \E e^{J_\epsilon/L}
       \le2\exp\{(e-1)C_s\epsilon(n+1)/L\}.
\]
Choose
\(\epsilon\le\zeta hH_0/[2(e-1)C_s(H_0+1)]\).
Markov proves the second assertion, again with bounded \(T\) absorbed.
\end{proof}

\begin{lemma}[Concentration of the smooth sign count]\label{random:soft-sign-concentration}
Fix \(h,\epsilon,\tau,\zeta>0\).
On the mesh \(x_j=v+jh\), \(0\le j\le n\), where
\(n\ge1\), \(nh\le T\), and \(v\ge\log2+\tau T\), let
\[
 S_\epsilon=\sum_{j<n}
 \{a_\epsilon(G_X(x_j))(1-a_\epsilon(G_X(x_{j+1})))
 +(1-a_\epsilon(G_X(x_j)))a_\epsilon(G_X(x_{j+1}))\}.
\]
If \(m_\epsilon\) is the mean of the analogous Gaussian expression, then
\[
 \Pbb(|S_\epsilon-m_\epsilon|>\zeta T)\le Ce^{-cT},
 \qquad |m_\epsilon-c_\theta nh|\le CT(h^2+\epsilon/h).
\]
\end{lemma}
\begin{proof}
The Gaussian covariance on this mesh has operator norm at most \(C/h\):
the row sum of \(|r((j-k)h)|\) has this bound.
The squared gradient norm of the smooth sign sum in its \(n+1\)
coordinates is at most \(C(n+1)/\epsilon^2\), because each coordinate
occurs in at most two summands.
After writing the Gaussian vector as its mean plus a covariance square
root times standard Gaussians, its squared Lipschitz constant is therefore
at most \(CT/(h^2\epsilon^2)\).

For completeness, the mean-centered Gaussian concentration used here
is obtained from the Gaussian logarithmic Sobolev inequality
\(\operatorname{Ent}_\gamma(f^2)\le2\int|\nabla f|^2d\gamma\)
\cite[Theorem 2.5, pp.~18--19]{LedouxBonn}.
For an \(L\)-Lipschitz function \(F\), apply it to \(f=e^{\lambda F/2}\).
Writing \(\Lambda(\lambda)=\E e^{\lambda F}\) gives
\(\lambda\Lambda'-\Lambda\log\Lambda
\le \lambda^2L^2\Lambda/2\).
Integrate the derivative of \(\lambda^{-1}\log\Lambda\), after
subtracting \(\E F\), to obtain
\(\E e^{\lambda(F-\E F)}\le e^{\lambda^2L^2/2}\).
Truncation and smooth approximation extend this to every Lipschitz
\(F\). Chernoff applied with both signs yields
\[
 \Pbb(|S_{\epsilon,\mathrm{G}}-m_\epsilon|>sT)
       \le2e^{-cs^2h^2\epsilon^2T}.
\]
This is also the argument in \cite[pp.~20--21]{LedouxBonn}.

To transfer this event, majorize each tail by a smooth function which
changes from zero to one over a band of width \(\zeta T/2\).
Its composition with the sign sum has every specified derivative of
order \(k\le3\) bounded by \(C_\zeta\epsilon^{-k}\), independently of
the dimension: a fixed coordinate enters only two adjacent terms.
In \eqref{random:GC}, \(d=n+1=O(T/h)\) and
\(b\le e^{-\tau T}/2\).
The resulting error is \(C(T+1)^3e^{-\tau T}\le Ce^{-\tau T/2}\).
This proves the probability assertion. A smooth sign test differs
from strict crossing only in marginal strips of probability \(O(\epsilon)\).
Equation \eqref{random:crossing-constant}, multiplied by \(n\),
proves the estimate for the mean.
\end{proof}

\begin{proof}[Proof of \eqref{random:strong-concentration}]
We specify the deterministic counting step. For a real analytic
function not identically zero, a mesh of \(n\ge1\) cells satisfies,
with \(S\) its strict sign changes and \(J_\epsilon\) its small-value
mesh count,
\[
 S\le N^{\rm dist}\le N^{\rm mult}
 \le S+\sum_I N_I\mathbf1_{\{N_I\ge2\}}
                         +2\sum_{\text{mesh }x}\mathbf1_{\{G_X(x)=0\}}.
\]
Every endpoint root of multiplicity at least two is already included
in a crowded adjacent cell; a simple endpoint needs at most the
displayed indicator correction. Also \(|S-S_\epsilon|\le2J_\epsilon\).
It follows that
\begin{equation}\label{random:sign-sandwich}
 N^{\rm mult}\le S_\epsilon+\sum_IY_I+4J_\epsilon,\qquad
 N^{\rm dist}\ge S_\epsilon-2J_\epsilon.
\end{equation}
The condition \(n\ge1\) is essential here: an interval consisting of
one point may have arbitrary root multiplicity.

Let \(\eta'=\min(\eta,1)\), \(\zeta=\eta'/100\), and let \(a,b\) be
the constants of Lemma \ref{random:zero-exponential}.
Choose
\(\tau\le\min(1/4,a\zeta/(4b),\zeta/c_{\max})\),
where \(c_{\max}=1/(\pi\sqrt2)\).
Next choose \(h\) small enough for Lemma \ref{random:late-cells}
and \(Ch^2\le\zeta/2\); then choose \(\epsilon\) small enough for
that lemma and \(C\epsilon/h\le\zeta/2\).
All these choices are fixed before \(T\).
For sufficiently large \(T\), put
\[
 v=u+\tau T,\quad n=\lfloor(1-\tau)T/h\rfloor\ge1,\quad w=v+nh.
\]
The exponential zero moment shows that the front interval \([u,v]\)
and the last interval \([w,u+T]\), of length less than \(h\), each
contain at most \(\zeta T\) zeros with multiplicity, except with
probability \(Ce^{-cT}\).
For the front interval, for example, the Markov bound is
\(e^b e^{(b\tau-a\zeta)T}\).
On the late mesh, the two previous lemmas and
\eqref{random:sign-sandwich} give, outside another exponentially small set,
\[
 N^{\rm mult}([v,w])\le c_\theta nh+7\zeta T,\qquad
 N^{\rm dist}([v,w])\ge c_\theta nh-4\zeta T.
\]
The full multiplicity count is at most the sum of the three counts,
so is at most \(c_\theta T+9\zeta T\).
The full distinct count is at least the late one, hence at least
\(c_\theta T-6\zeta T\), once \(c_{\max}h\le\zeta T\).
Both deviations are less than \(\eta T\).
Increasing \(C_\eta\) covers bounded \(T\), and proves the theorem.
\end{proof}

\subsection{A finite-block polynomial test}

\begin{lemma}\label{random:finite-block-test}
Let \(X_\alpha\in\{0,\pm1\}\) be independent symmetric variables with
\(\E X_\alpha^2=\theta_\alpha\), indexed by a finite set. For
\(a_\alpha,b_\alpha,\mu\in\R^r\) put
\[
 \xi_\alpha=a_\alpha X_\alpha+
                b_\alpha(X_\alpha^2-\theta_\alpha),\qquad
 Y=\mu+\sum_\alpha\xi_\alpha,\qquad \Sigma=\operatorname{Cov}Y.
\]
Suppose, for fixed \(c_0,C_0>0\),
\[
 c_0I\le\Sigma\le C_0I,\quad \|\mu\|^2\le C_0r,\quad
 \sum_\alpha(a_\alpha a_\alpha^{\mathsf T}
                  +b_\alpha b_\alpha^{\mathsf T})\le C_0I,\quad
 \beta_\alpha:=\|a_\alpha\|+\|b_\alpha\|\le1.
\]
There is a sufficiently small fixed \(\epsilon_0>0\) such that, for
all sufficiently large \(r\), with
\(A=\operatorname{tr}\Sigma+\|\mu\|^2\), \(m=\lfloor\epsilon_0r\rfloor\),
and
\[
 \mathcal Q(z)=\left(\frac{A-\|z\|^2}{A-1}\right)^{2m},
 \qquad Z\sim N(\mu,\Sigma),
\]
one has \(\mathcal Q\ge0\), \(\mathcal Q(z)\ge1\) for \(\|z\|\le1\), and
\begin{equation}\label{random:polynomial-test}
 \E\mathcal Q(Z)\le e^{-cr},\qquad
 |\E\mathcal Q(Y)-\E\mathcal Q(Z)|
             \le e^{Cr}\sum_\alpha\beta_\alpha^3.
\end{equation}
The constants depend only on \(c_0,C_0\) and the fixed choice of
\(\epsilon_0\).
\end{lemma}
\begin{proof}
We have \(c_0r\le A\le2C_0r\); take \(r\) large enough that
\(A-1\ge c_0r/2\) and \(m\ge\epsilon_0r/2\ge1\).
Nonnegativity and the unit-ball majorization follow from the even power.
Diagonalize the Gaussian as \(Z_i=u_i+\sqrt{\lambda_i}g_i\),
where \(c_0\le\lambda_i\le C_0\). For \(V=\|Z\|^2-A\), direct Gaussian
integration gives
\[
 \log\E e^{tV}
 =\sum_i\left\{-\tfrac12\log(1-2t\lambda_i)-t\lambda_i
             +\frac{2t^2\lambda_i u_i^2}{1-2t\lambda_i}\right\}
 \le Ct^2r,\quad |t|\le(4C_0)^{-1}.
\]
Chernoff with both signs, choosing \(t\) proportional to
\(\min(v/r,1)\), gives
\[\Pbb(|V|>v)\le2e^{-c\min(v^2/r,v)}.\]
Tail integration therefore gives
\(\|V\|_q\le C(\sqrt{rq}+q)\), \(q\ge2\).
At \(q=2m\), its ratio to \(A-1\) is at most
\(C(\sqrt{\epsilon_0}+\epsilon_0)\).
Choose \(\epsilon_0\) so that this is at most \(1/2\).
Then \[\E\mathcal Q(Z)\le2^{-2m}\le e^{-cr}.\]

Replace the \(\xi_\alpha\) successively by independent centered Gaussian
blocks \(g_\alpha\) with matching covariances. If \(W\) is a centered
intermediate sum with the current block omitted, the bounded-variable
inequality proved in Lemma \ref{random:general-model} gives
\(\E e^{\langle h,W\rangle}\le e^{C\|h\|^2}\).
Indeed the squared range lengths sum to at most \(8C_0\|h\|^2\);
the Gaussian replacements satisfy the same bound.
A maximal \(1/2\)-separated set on the unit sphere is a \(1/2\)-net
of at most \(5^r\) points, by disjoint radius-\(1/4\) balls and
volume comparison. The norm is at most twice the largest absolute
projection on this net. Scalar Chernoff and a union bound give
\(\Pbb(\|W\|>C\sqrt r+s)\le2e^{-cs^2}\).
Consequently, uniformly throughout the replacement,
\begin{equation}\label{random:intermediate-norm}
 \bigl(\E\|W+\mu\|^q\bigr)^{1/q}\le C(\sqrt r+\sqrt q),\qquad q\ge2.
\end{equation}

Write \(p=2m\) and \(q(z)=A-\|z\|^2\).
Differentiating the polynomial three times gives
\[
 D^3\mathcal Q(z)[h,h,h]=(A-1)^{-p}
 \{p(p-1)(p-2)q^{p-3}(Dq[h])^3
       +3p(p-1)q^{p-2}Dq[h]D^2q[h,h]\}.
\]
When \(p=2\), the first term is absent, so no negative power is evaluated
at \(q=0\). Since \(|Dq[h]|\le2\|z\|\|h\|\),
\(|D^2q[h,h]|\le2\|h\|^2\), \(p=O(r)\), and \(A-1\ge cr\),
\[
 |D^3\mathcal Q(z)[h,h,h]|
 \le e^{Cr}\|h\|^3(1+\|z\|/\sqrt r)^{2p+3}.
 \tag{R.7}\label{random:polynomial-third}
\]
For \(z=W+\mu+th\), \(0\le t\le1\), bound the last factor by the
product of the corresponding factors for \(W+\mu\) and \(h\).
The first has expectation at most \(e^{Cr}\) by
\eqref{random:intermediate-norm}, since its power is \(O(r)\).
For \(h=\xi_\alpha\), \(\|h\|\le\beta_\alpha\le1\), so
\[
 \E[\|h\|^3(1+\|h\|/\sqrt r)^{2p+3}]
       \le e^{Cr}\beta_\alpha^3.
\]
For \(h=g_\alpha\), its covariance trace is at most
\(\beta_\alpha^2\), and Gaussian diagonalization gives
\(\E\|g_\alpha\|^k\le(C\sqrt k\,\beta_\alpha)^k\).
Expanding the power \(K=2p+3\) proves the same bound:
\[
 \sum_{j=0}^K\binom Kj r^{-j/2}\E\|g_\alpha\|^{j+3}
 \le\beta_\alpha^3
 \sum_{j=0}^K\binom Kj C^{j+3}(j+3)^{(j+3)/2}r^{-j/2}
 \le e^{Cr}\beta_\alpha^3.
\]
The omitted block is independent of \(W\).
Taylor's integral remainder, \eqref{random:polynomial-third}, and
the equality of means and covariances show that a single replacement
costs at most \(e^{Cr}\beta_\alpha^3\). Summing proves
\eqref{random:polynomial-test}.
\end{proof}

\subsection{Finite Euler polynomials and finite-word orthogonality}

We use the explicit weight
\begin{equation}\label{transfer:weight}
 w_y(n)=\frac{\log_+^2(y/n)-2\log_+^2(y^2/n)+\log_+^2(y^3/n)}
                   {2(\log y)^2},\qquad y=e^\ell,\quad\ell\ge8.
\end{equation}
It is between zero and one, equals one for \(n\le y\), vanishes for
\(n>y^3\), and is nonincreasing. These facts follow by evaluating
the three quadratic polynomials on the intervals cut out by
\(\log n=\ell,2\ell,3\ell\).
For the real model of \eqref{random:WP} put
\[
 P_{y,E}(s)=\sum_{p^k\le y^3}
       w_y(p^k)(\log p)a_{p,k}p^{-ks}.
\]
An arithmetic family \(\mathcal F_X\), equipped with its original
probability measure, has corresponding coefficients \(a_{p,k}(f)\).
A word \(W=\prod_{j=1}^r a_{p_j,k_j}\) is allowed to repeat primes
and indices; set \(n(W)=\prod_jp_j^{k_j}\).
Our orthogonality hypothesis is
\begin{equation}\label{transfer:ORTH}
 |\E_X W-\E_E W|
       \le C X^{-\kappa}C_0^r n(W)^A,\qquad
 \kappa>0,\quad A\ge0,\quad C_0\ge1.
\end{equation}
The outside constant is uniform in every word and \(X\).
No conditioning of the arithmetic family is implicit in this hypothesis.

\begin{lemma}[The arithmetic norm]\label{transfer:word-orthogonality}
Fix a formal representation \(P=\sum_Wc_WW\), and set
\(\|P\|_{\rm ar}=\sum_W|c_W|C_0^{r(W)}n(W)^A\).
Products are represented by word concatenation. Then
\[
 \|PQ\|_{\rm ar}\le\|P\|_{\rm ar}\|Q\|_{\rm ar},\qquad
 |\E_XP-\E_EP|\le CX^{-\kappa}\|P\|_{\rm ar}.
\]
For \(\Re s\ge1/2\) and bounded \(|a|\),
\begin{equation}\label{transfer:euler-norm}
 \|aP_y(s)\|_{\rm ar}\le Ce^{C_A\ell}.
\end{equation}
There is no need to minimize over equivalent formal representations.
\end{lemma}
\begin{proof}
Both \(r(W)\) and \(\log n(W)\) are additive under concatenation.
The triangle inequality proves submultiplicativity; summing
\eqref{transfer:ORTH} proves the expectation bound.
Each term in \(aP_y\) is a word of length one, so its cost contains
one factor \(C_0\). Its coefficient has modulus at most
\(C\log(p^k)(p^k)^{-1/2}\).
Enlarge the sum to all integers \(n\le e^{3\ell}\) and use
\(\sum_{n\le e^{3\ell}}(\log n)n^{A-1/2}\le Ce^{C_A\ell}\).
This proves \eqref{transfer:euler-norm}.
\end{proof}

\begin{lemma}[Random polynomial moments and tails]\label{transfer:polynomial-moments}
In a fixed right sector and for bounded \(a\), put
\(Q_E(a)=aP_{y,E}(1/2+a)\).
Then, uniformly for \(q\ge2\),
\[
 \|Q_E(a)\|_q\le C\sqrt q.
\]
If \(\Re(a)\ell\ge1\), then
\begin{equation}\label{transfer:random-tail}
 \|aF(a)-Q_E(a)\|_2
       \le C(1+|a|\ell)^C e^{-c\Re(a)\ell}.
\end{equation}
For real \(a_j=e^{-t_j}\), \(t_j\ge\log2\), let
\(V_f=\sum_j\tau_j a_jP_{y,f}(1/2+a_j)\),
\(V_E=\sum_j\tau_j Q_E(a_j)\), and \(T=\sum_j|\tau_j|\).
For every integer \(M\ge1\),
\begin{equation}\label{transfer:actual-moment}
 \E_X|V_f|^{2M}\le(CT\sqrt M)^{2M}
            +CX^{-\kappa}(CTe^{C_A\ell})^{2M}.
\end{equation}
This moment bound also holds for complex \(\tau_j\) and bounded complex
\(a_j\) in a fixed right sector, with the same definition of \(T\).
\end{lemma}
\begin{proof}
The squared range lengths of the centered prime blocks of \(Q_E(a)\)
are at most those used for \eqref{random:analytic-moments}.
The bounded-variable exponential estimate therefore gives
\(L^q\) norm \(O(\sqrt q)\). Its mean is bounded as well:
the prime-linear means and terms of degree at least three are
absolutely bounded, while partial integration of the
\(c_p\)-sum in \eqref{random:WP} against the nonincreasing weight
\(w_y(p^2)\) gives
\[
 \left|a\sum_pw_y(p^2)c_p(\log p)p^{-1-2a}\right|\le C.
\]
Explicitly the partial sums of \(c_p\log p\) are \(O(x)\);
the integral of the derivative of \(x^{-1-2a}\) is \(O(1/\Re a)\),
and the weight has total variation one. Multiplication by \(|a|\)
is harmless in a fixed right sector.

For the tail, the centered linear variance is bounded by
\[
 C|a|^2\sum_{p>y}(\log p)^2p^{-1-2\Re a}
 \le C(1+|a|\ell)e^{-2\Re(a)\ell}.
\]
The centered degree-two terms are bounded in \(L^2\) by their absolute
sum, which is \(O((1+|a|\ell)^C e^{-c\Re(a)\ell})\), since their
support has \(p>\sqrt y\). The same partial integration, with the
weight \(1-w_y(p^2)\), treats their mean. The linear mean is absolutely
summable and has an exponentially small tail in \(\ell\).
For completeness, all terms of degree at least three have
\(p^k>y\). Split
\[
 (p^k)^{-1/2-\Re a}
 \le y^{-1/12}(p^k)^{-5/12-\Re a}.
\]
The sum over \(p,k\ge3\) of
\((\log p)(p^k)^{-5/12-\Re a}\) is bounded, because its first
exponent is \(5/4\). This yields \(Ce^{-\ell/12}\), including
the terms at finitely many bad primes. Combining these estimates
proves \eqref{transfer:random-tail}, with a possibly smaller sector
constant \(c\).

Minkowski gives \(\|V_E\|_{2M}\le CT\sqrt M\).
Since \(V_f\) is real, its \(2M\)-th absolute moment equals the
expectation of the polynomial \(V_f^{2M}\).
Apply Lemma \ref{transfer:word-orthogonality} and
\eqref{transfer:euler-norm} to this polynomial to obtain
\eqref{transfer:actual-moment}. For complex values apply the identical
argument to \(V_f^M\overline V_f^{\,M}\); the coefficients \(a_{p,k}(f)\)
are real, so conjugation changes only the deterministic coefficients
and leaves their arithmetic norm unchanged. The same argument applies
to mixed moments by expanding the specified finite polynomial.
\end{proof}

\begin{proposition}[Characteristic-function transfer]\label{transfer:characteristic-functions}
In the notation above, for every integer \(M\ge1\),
\begin{equation}\label{transfer:CF}
 |\E_X e^{iV_f}-\E_E e^{iV_E}|
 \le 2(CT/\sqrt M)^{2M}
       +CX^{-\kappa}
          \exp\{CM(\ell+\log(2+T))\}.
\end{equation}
This applies, in particular, to every fixed-dimensional vector.
The displayed bound also keeps all dimension dependence through \(T\).
If a test function \(\Phi\) has integrable Fourier transform, any
frequency region \(\Omega\) gives the rigorous transfer bound
\[
 |\E_X\Phi(A_f)-\E_E\Phi(A_E)|
 \le(2\pi)^{-d}\left\{
 \int_\Omega|\widehat\Phi(\tau)|\,\Delta(\tau)\,d\tau
       +2\int_{\Omega^c}|\widehat\Phi(\tau)|\,d\tau\right\},
\]
where \(\Delta(\tau)\) is the right side of \eqref{transfer:CF}.
Thus a growing Fourier norm or tail is never discarded.
\end{proposition}
\begin{proof}
Taylor-expand \(e^{iV}\) only to degree \(2M-1\).
For real \(V\) its remainder is bounded by \(|V|^{2M}/(2M)!\).
The two moment bounds in Lemma \ref{transfer:polynomial-moments}
and \((2M)!\ge(2M/e)^{2M}\) control both remainders.
The polynomial part has arithmetic error at most
\[
 CX^{-\kappa}\sum_{j<2M}\frac{\|V\|_{\rm ar}^j}{j!}.
\]
Using \(\|V\|_{\rm ar}\le CTe^{C_A\ell}\) bounds this sum and the
arithmetic part of the remainder by the second term in
\eqref{transfer:CF}. No norm of an infinite exponential is used.
Fourier inversion and Fubini give the final statement; outside
\(\Omega\) each characteristic function has modulus at most one.
\end{proof}

\begin{lemma}[The ideal arithmetic norm]\label{transfer:ideal-norm}
Suppose \(a_f\) is completely multiplicative on integral ideals and
\[
 |\E_{\mu_x}a_f(\mathfrak a)-\E X(\mathfrak a)|
       \le Cx^{-\kappa_o}(N\mathfrak a)^\lambda.
\]
For \(P=\sum_{\mathfrak a}c_{\mathfrak a}a_f(\mathfrak a)\), set
\(\|P\|_{{\rm ar},K}=\sum|c_{\mathfrak a}|(N\mathfrak a)^\lambda\).
This norm is submultiplicative and controls expectation transfer
with factor \(Cx^{-\kappa_o}\).
The ideal versions of \(P_y(s)\) and of
\(\sum_{q_{\mathfrak p}\le y^3}w_y(q_{\mathfrak p})
 a_f(\mathfrak p)q_{\mathfrak p}^{-s}\) have norm at most \(Ce^{C\ell}\)
for \(\Re s\ge1/2\).
For a finite prime-ideal sum \(S_f=\sum c_{\mathfrak p}a_f(\mathfrak p)\),
\[
 \E_{\mu_x}|S_f|^{2m}
 \le(Cm)^m\left(\sum|c_{\mathfrak p}|^2\right)^m
   +Cx^{-\kappa_o}
       \left(\sum|c_{\mathfrak p}|q_{\mathfrak p}^{\lambda}\right)^{2m}.
\]
\end{lemma}
\begin{proof}
Complete multiplicativity makes the product coefficients the convolution
over \(\mathfrak a\mathfrak b=\mathfrak c\).
Multiplicativity of the norm and the triangle inequality prove the
first assertions without identifying ideals of equal norm.
If \(n_K=[K:\mathbb Q]\), the number of ideals of norm \(n\) is at most
the divisor function \(d_{n_K}(n)\): locally,
\(\prod_{i=1}^r(1-z^{f_i})^{-1}\) is bounded coefficientwise by
\((1-z)^{-n_K}\).
Counting divisor tuples gives
\[
 \#\{\mathfrak a:N\mathfrak a\le Y\}
 \le Y(1+\log Y)^{n_K-1}.
\]
Since the ideal von Mangoldt function is at most \(\log N\mathfrak a\),
the polynomial norm is at most
\((y^3)^{\lambda+1}\log(y^3)(1+3\ell)^{n_K-1}\le Ce^{C\ell}\).
For the random moment, expansion of a real prime-ideal sum leaves
only terms in which every prime ideal occurs an even number of times.
Pairing the \(2m\) positions bounds it by
\((2m)!/(2^mm!)\) times the \(m\)-th power of the coefficient square sum.
Split real and imaginary parts for complex coefficients.
Apply the norm transfer to \(S_f^m\overline S_f^m\) to get the last
display. Equal norms still correspond to independent coordinates:
\(\mathfrak p\mathfrak q\) need not be a square ideal when
\(N\mathfrak p=N\mathfrak q\).
\end{proof}

\begin{lemma}[Analytic coefficients near an endpoint]\label{random:cayley-coefficients}
For the symmetric ideal model, \(0<\Delta\le1/2\), and
\(|z|,|w|\le1/2\), put
\[
 a(z)=\Delta\frac{1+z}{1-z},\qquad
 H_\Delta(z)=\frac{\Delta}{(1-z)^2}
             \left(-\frac{L_X'}{L_X}\right)(1/2+a(z)).
\]
Then
\[
 \E H_\Delta(z)=\frac{\theta}{2(1-z^2)}+O(\Delta),\qquad
 \operatorname{Cov}(H_\Delta(z),H_\Delta(w))
       =\frac{\theta}{4(1-zw)^2}+O(\Delta^2).
\]
In particular, if
\(Z_k=2[z^k]H_\Delta(z)/\sqrt{\theta(k+1)}\), then
\[
 \operatorname{Cov}(Z_k,Z_l)=\mathbf1_{k=l}+O(\Delta^2 2^{k+l}),
 \qquad \sum_{k<r}|\E Z_k|^2\le C(1+\log(r+1))+C\Delta^24^r.
\]
Replacing the logarithmic derivative in \(H_\Delta\) by \(P_y\) gives
an \(L^2\) error at every \(|z|\le1/2\) of squared size at most
\(Ce^{-\Delta\ell/3}\).
\end{lemma}
\begin{proof}
Divide \eqref{random:mean-covariance} by its normalizing factors.
The two exact identities
\[
 \frac{\Delta}{(1-z)^2}\frac1{2a(z)}
       =\frac1{2(1-z^2)},\qquad
 \frac{\Delta^2}{(1-z)^2(1-w)^2(a(z)+a(w))^2}
       =\frac1{4(1-zw)^2}
\]
give the first formulas. Cauchy on circles of radius \(1/2\)
gives the coefficient errors; the main means have squares
\(\theta/(k+1)\) for even \(k\) and zero for odd \(k\).

For the sharper squared tail bound in this symmetric model,
\(\E[X(\mathfrak a)X(\mathfrak b)]\ge0\) for all ideals.
Let \(r_z=\Re a(z)\ge\Delta/3\).
In the finite expansion of the second moment of the tail, both ideal
norms exceed \(y\). Remove half the real offset from each norm.
The nonnegative expectations and \(0\le1-w_y\le1\) give
\[
 \E|\mathcal L_X(1/2+a(z))-P_{y,X}(1/2+a(z))|^2
 \le y^{-r_z}\E|\mathcal L_X(1/2+r_z/2)|^2
 \le Cy^{-r_z}r_z^{-2}.
\]
The last inequality follows from the prime variance and the absolute
higher-power sum computed above. Finite sums converge in \(L^2\);
multiplication by \(\Delta/(1-z)^2\) proves the asserted bound.
\end{proof}

\subsection{The abstract two-sided order theorem}

We state precisely the arithmetic hypotheses used by the order theorem.
They concern a fixed number field; none asserts uniformity as the field
or its discriminant varies. The measure of the full finite family is
kept throughout, including in estimates containing indicators.

\begin{definition}[Abstract Euler-family hypotheses]\label{transfer:abstract-axioms}
Let \(K\) be a fixed number field satisfying
\eqref{random:prime-theorem}. For every sufficiently large \(x\), let
\((\mathcal F_x,\mu_x)\) be a finite probability space. Fix a symmetric
prime-ideal law \eqref{random:ternary-law}. We impose the following
conditions, with constants independent of \(x\) and \(f\).
\begin{enumerate}
\item Each \(a_f\) takes values in \(\{0,\pm1\}\), is completely
multiplicative on integral ideals, and satisfies \(a_f(\mathcal O_K)=1\).
At least one prime ideal is active for each \(f\). For \(\Re s>1\),
\[
 L_f(s)=\sum_{\mathfrak a}\frac{a_f(\mathfrak a)}{(N\mathfrak a)^s}
       =\prod_{\mathfrak p}
                 (1-a_f(\mathfrak p)q_{\mathfrak p}^{-s})^{-1}.
\]
\item There are \(\kappa_o>0,\lambda\ge0\) such that, for every ideal,
\[
 |\E_{\mu_x}a_f(\mathfrak a)-\E X(\mathfrak a)|
       \le Cx^{-\kappa_o}(N\mathfrak a)^\lambda,\qquad
 \E X(\mathfrak a)=
 \mathbf1_{\{\mathfrak a=\mathfrak b^2\}}
                     \prod_{\mathfrak p\mid\mathfrak a}\theta_{\mathfrak p}.
\]
The square condition is on the ideal, rather than its norm.
The conductors satisfy, for fixed \(0<b\le B\), \(\eta_c>0\),
\[
 3\le Q_f\le x^B,\qquad
          \mu_x\{Q_f<x^b\}\le Cx^{-\eta_c}.
\]
\item There are finite ideal Dirichlet polynomials \(M_f(s)\) and
fixed \(C_m,C_t,\kappa_m>0\) such that, for
\(0\le v\le3/2\) and all real \(t\),
\begin{equation}\label{transfer:mollified-input}
 \E_{\mu_x}|L_f(1/2+v+it)M_f(1/2+v+it)-1|^2
 \le C(\log x)^{C_m}(1+|t|)^{C_t}e^{-\kappa_m v\log x}.
\end{equation}
In particular the mollifier is holomorphic at the zeros whose
detection is required.
\item For every sufficiently large fixed \(A\), some finite \(C_d(A)\)
and \(C_A\) satisfy, with \(H=\log\log x\), \(\delta=AH/\log x\),
\begin{equation}\label{transfer:central-derivative-input}
 \sup_{|s-1/2|\le8\delta}\E_{\mu_x}|L_f'(s)|^2
                       \le C_Ae^{C_d(A)H}.
\end{equation}
\item The function \(L_f\) is entire, real on the real axis,
and nonvanishing on \(\Re s\ge1\). Its nontrivial zeros lie in
\(0<\Re\rho<1\), and conjugation and \(\rho\mapsto1-\bar\rho\)
preserve their multiplicities. The finite-order completion
\(\Lambda_f(s)=Q_f^{s/2}\gamma_f(s)L_f(s)\) satisfies
\[
 \Lambda_f(s)=w_f\Lambda_f(1-s),\qquad w_f\in\{1,-1\}.
\]
The factor \(\gamma_f\) has no zero or pole on \(|s-1/2|\le1/4\),
and \(\gamma_f'/\gamma_f=O(1)\) there, uniformly in \(f\).
The archimedean remainder in the real-part identity below is
uniformly bounded on \(1/2\le\sigma\le2,\ |t|\le1\).
The nontrivial zero count in each unit height interval is
\(O(\log(Q_f(|T|+2)))\). Horizontal contours avoiding zeros have the
logarithmic-derivative bounds, and left contours have the decay,
needed for the following explicit formulas, which are included
as hypotheses:
\begin{align}
 \mathcal L_f(s)&=P_{e^\ell,f}(s)
       +\sum_{\rho\ {\rm nontrivial}}K_\ell(\rho-s)
       +E_{{\rm tr},f}(s),\qquad \mathcal L_f=-L_f'/L_f,
                                                        \label{transfer:explicit-input}\\
 K_\ell(z)&=\frac{e^{\ell z}-2e^{2\ell z}+e^{3\ell z}}{\ell^2z^3},
 \qquad
 |E_{{\rm tr},f}(s)|\le C e^{-\ell\Re s}/\ell^2,\notag\\
 \sum_{\rho\ {\rm nontrivial}}\frac{\sigma-\Re\rho}{|s-\rho|^2}
   &=\tfrac12\log Q_f+O(1)-\Re\mathcal L_f(s).
                                                        \label{transfer:Hadamard-input}
\end{align}
Here \(\ell\ge8\), \(L_f(s)\ne0\), and the first identity holds
for \(\Re s\ge1/2,\ |\Im s|\le1\), with absolutely convergent
zero sum. The last identity is required on
\(1/2\le\sigma\le2,\ |t|\le1\), with its paired zero sum permitting
the positive absolutely convergent comparisons used in the proof.
In these formulas
\[
 P_{y,f}(s)=\sum_{N\mathfrak a\le y^3}
  \frac{\Lambda_K(\mathfrak a)w_y(N\mathfrak a)
                      a_f(\mathfrak a)}{(N\mathfrak a)^s},\qquad
 \Lambda_K(\mathfrak p^k)=\log N\mathfrak p,
\]
and \(\Lambda_K\) is zero on the other ideals.
\end{enumerate}
\end{definition}

\begin{theorem}[Abstract two-sided order]\label{transfer:abstract-order-theorem}
Under Definition \ref{transfer:abstract-axioms}, there are positive
constants \(c,C,c_-,C_+\) such that, outside a set of \(\mu_x\)-measure
at most \(Ce^{-c\sqrt{\log\log x}}\),
\[
 c_-\log\log Q_f
 \le N_{L_f'}^{\rm dist}([1/2,1])
 \le N_{L_f'}^{\rm mult}([1/2,1])
 \le C_+\log\log Q_f.
\]
Zeros at \(1/2\) are included with their actual multiplicities.
Both root numbers are allowed. If \(\mu_x\) is weighted, the conclusion
is for that same weighted measure.
\end{theorem}

\begin{proof}
The independent probabilistic and algebraic inputs have been proved
above: analytic nontriviality in Lemma \ref{random:analytic-construction},
smooth Gaussian comparison in Lemma \ref{random:gaussian-comparison},
joint growth and negative moments in
Lemmas \ref{random:joint-large} and \ref{random:joint-small},
the finite-dimensional polynomial test in
Lemma \ref{random:finite-block-test}, the coefficient covariance and
tail in Lemma \ref{random:cayley-coefficients}, and arithmetic norm
transfer in Lemma \ref{transfer:ideal-norm}.
The analytic assembly from the displayed family hypotheses, including
the zero detector, retained and endpoint intervals, and the central
functional-equation argument, is proved in
Section \ref{analytic:abstract-order-proof}.
That proof gives both bounds with \(\log\log x\) and an exceptional
measure \(Ce^{-c\sqrt{\log\log x}}\).
Remove also the set \(Q_f<x^b\); on the remainder
\(\log\log Q_f=\log\log x+O_{b,B}(1)\).
Its measure \(O(x^{-\eta_c})\) is absorbed, and changing the two
positive constants proves the displayed conductor-normalized bounds.
\end{proof}

\begin{remark}
The hypotheses do not claim that the mollified estimate follows from
orthogonality, or that the explicit formulas follow merely from a
functional equation. Replacing the logarithmic loss in
\eqref{transfer:mollified-input} by \(x^\epsilon\) would not suffice
at \(v=AH/\log x\). The central derivative bound is required for
each sufficiently large fixed \(A\), after which \(A\) is chosen
once. These distinctions are needed in the analytic proof.
\end{remark}

\section{Analytic approximation and local zero counting}\label{analytic:section}
We first give the analytic argument for real families under GRH. The arithmetic inputs are the finite-word orthogonality, weighted prime sums, and model density established in the preceding section. All expectations, including those with an indicator of a good event, use the original family denominator.

\subsection{Normalized analytic hypotheses}
Write $L_X=\log X$ and $H=\log L_X$. We consider real entire functions $L_D(s)$ with normalized Euler product
\begin{equation}\label{analytic:euler}
 L_D(s)=\exp\left(\sum_{p,k\ge1}\frac{a_{D,p,k}}{k p^{ks}}\right),\qquad
 |a_{D,p,k}|\le d,\quad \Re s>1.
\end{equation}
The degree bound $d$ is fixed and $L_D'\not\equiv0$. Suppose
\[
 \Lambda_D(s)=Q_D^{s/2}\prod_{j=1}^d\GammaR(s+\mu_j)L_D(s),
 \qquad \GammaR(s)=\pi^{-s/2}\Gamma(s/2),
\]
is entire of order one and satisfies $\Lambda_D(s)=\epsilon_D\Lambda_D(1-s)$, $\epsilon_D\in\{1,-1\}$. The nonnegative shifts $\mu_j$ range over a fixed finite set, and $cL_X\le\log Q_D\le CL_X$. For every fixed vertical strip we require
\begin{equation}\label{analytic:growth}
 |L_D(s)|\le C_M[Q_D(2+|\Im s|)]^{C_M}\quad(-M\le\Re s\le M).
\end{equation}
GRH in this section means that every zero of $\Lambda_D$ lies on $\Re s=1/2$. Put $\calL_D=-L_D'/L_D$ and $G_D(w)=e^{-w}\calL_D(1/2+e^{-w})$. This process is holomorphic for $|\Im w|<\pi/2$.

The smoothing weight below is the classical Selberg weight; see
\cite[Section~3 and Lemma~3.1]{LamzouriNath2025} for its quadratic
Dirichlet formulation and the zero-dependent anchor. We give the contour
and anchor estimates needed for the present real families.

\begin{lemma}[Paired zero formula and Selberg approximation]\label{analytic:selberg}
Under these hypotheses, if $\ell\ge8$, $a\ge4/\ell$, $a\le3/2$ and $|t|\le1$, then
\begin{equation}\label{analytic:app}
 |\calL_D(1/2+a+it)-P_{\ell,D}(1/2+a+it)|
 \le C e^{-a\ell}\{L_X+|P_{\ell,D}(1/2+4/\ell+it)|\}.
\end{equation}
Here
\[
 P_{\ell,D}(s)=\sum_{p^k\le e^{3\ell}}w_\ell(p^k)a_{D,p,k}(\log p)p^{-ks},
\]
and, with $x=\log n/\ell$, the weight is
\begin{equation}\label{analytic:weight}
 w_\ell(n)=\tfrac12\{(3-x)_+^2-2(2-x)_+^2+(1-x)_+^2\}.
\end{equation}
In particular $0\le w_\ell\le1$, and $w_\ell=1$ for $n\le e^\ell$.
\end{lemma}
\begin{proof}
Normalization gives $|L_D(2+iT)|\ge\exp(-d\sum_{p,k}p^{-2k}/k)>0$. Jensen's formula on the discs centered at $2+iT$ with radii $2$ and $3$, together with \eqref{analytic:growth}, bounds the number of critical-line zeros with $|\gamma-T|\le1$ by $C\log(Q_D(|T|+2))$. The gamma factors have no zeros, so these are actual zeros of $L_D$. Consequently the paired inverse-square sum converges.

Write $z=s-1/2$. Pair the noncentral zeros $\alpha,-\alpha$ of the completion, retaining one representative in a multiset $\mathcal P_D$, and let $m_D$ be the central multiplicity. The canonical product, paired in this order, converges normally away from its poles. The remaining exponential has the form $e^{az+b}$; parity in the functional equation forces $a=0$. Thus
\begin{equation}\label{analytic:hadamard}
 \calL_D(1/2+z)=B_D(z)-\frac{m_D}{z}
 -\sum_{\alpha\in\mathcal P_D}\frac{2z}{z^2-\alpha^2},
 \quad B_D(z)=\tfrac12\log Q_D+
 \sum_j\frac{\GammaR'}{\GammaR}(1/2+z+\mu_j).
\end{equation}
The function $B_D$ is holomorphic and $O(L_X)$ on $|z|\le1/4$. On $0<a\le3/2$, $|t|\le1$, its real part is $\tfrac12\log Q_D+O(1)$. Under GRH, the real part of \eqref{analytic:hadamard} becomes the positive identity
\begin{equation}\label{analytic:positive}
 \sum_\rho\frac{a}{a^2+(t-\gamma)^2}
 =\Re B_D(a+it)-\Re\calL_D(1/2+a+it).
\end{equation}
Zeros in this sum are counted with multiplicity, including $\gamma=0$.

For completeness the smoothing kernel is
\[
 K_\ell(z)=\frac{e^{\ell z}-2e^{2\ell z}+e^{3\ell z}}{\ell^2z^3}.
\]
Inverse Mellin inversion of $(u_+)^2/2$ gives \eqref{analytic:weight}; the identity
$(3-x)^2-2(2-x)^2+(1-x)^2=2$ explains its normalization at small $n$. Integrating the absolutely convergent logarithmic Euler derivative on the right and moving the contour yields
\begin{equation}\label{analytic:selberg-identity}
 \calL_D(s)=P_{\ell,D}(s)+\sum_\rho K_\ell(\rho-s)+E_{\mathrm{tr},D}(s),
 \qquad |E_{\mathrm{tr},D}(s)|\le C\ell^{-2}e^{-\ell\Re s}.
\end{equation}
Here the last sum of residues is from the fixed gamma progressions $-\mu_j-2n$. Its bound follows by summing their geometric decay; multiplicities are at most the fixed degree. The sign of the nontrivial-zero term follows from using $K_\ell(\rho-s)$, whose pole has residue $+1$ in its argument.

We justify the contour limits explicitly. In each unit interval at large height choose a horizontal line at distance at least $c/\log(Q_D(T+2))$ from the zero ordinates. Subtracting the Hadamard logarithmic derivative at $2+it$ cancels the exponential constant. On these lines the logarithmic derivative on a fixed strip is $O_M(\log^2(Q_D(T+2)))$; distant zeros contribute an absolutely convergent inverse-square tail. The factor $|T|^{-3}$ in the kernel makes the horizontal integrals tend to zero. Choose the left lines a fixed distance from all of the finitely many gamma progressions. The functional equation, the Euler bound on the reflected right line, and the gamma reflection formula give $O(\log(Q_D(M+|t|+2)))$ there. The left exponential in the kernel then makes the remaining integral tend to zero. GRH ensures that a gamma pole is not also a zero of the completion, so its trivial-zero multiplicity is exactly the stated gamma multiplicity.

Set $a_0=4/\ell$. For real $u$,
\[
 |K_\ell(-a_0+iu)|\le
 \frac{4e^{-4}}{\ell^2(a_0^2+u^2)^{3/2}}
 \le\frac{e^{-4}}4\frac{a_0}{a_0^2+u^2}.
\]
Use \eqref{analytic:positive} at $a_0$ in \eqref{analytic:selberg-identity}. Since $e^{-4}/4<1$, its logarithmic-derivative term can be absorbed, giving
$|\calL_D(1/2+a_0+it)|\le C(L_X+|P_{\ell,D}(1/2+a_0+it)|)$. For $a\ge a_0$,
\[
 |K_\ell(-a+iu)|\le\frac{4e^{-a\ell}}{\ell^2aa_0}
 \frac{a_0}{a_0^2+u^2}.
\]
Another use of the positive identity, and $\ell^2aa_0\ge16$, proves \eqref{analytic:app}.
\end{proof}

\subsection{Normalized polynomial moments}
We will repeatedly use the following consequence of finite-word transfer. In a fixed sector $|\arg a|\le\alpha<\pi/2$, all fixed moments of $aP_{\ell,D}(1/2+a)$ are bounded when its random-model moments are bounded and $\ell=o(L_X)$. Indeed the transfer of a fixed even moment has error $O_q(X^{-\kappa}e^{C_q\ell})$. One must normalize before making this assertion.

At the auxiliary anchor $a_0=4/\ell$, the bound also holds uniformly in every vertical height $t$. The range of a centered real or imaginary prime projection of $\ell^{-1}P_{\ell,E}(1/2+a_0+it)$ is bounded by
\[
 C\ell^{-1}(\log p)p^{-1/2-a_0}/(1-p^{-1/2-a_0}).
\]
The sum of its squares is $O(\ell^{-2}a_0^{-2})=O(1)$. The mean from $k\ge2$ is $O(\ell^{-1}a_0^{-1})=O(1)$ and the prime-linear mean is $O(\ell^{-1})$. Hoeffding's inequality for real projections therefore gives $\|P_{\ell,E}(1/2+a_0+it)\|_q\le C\sqrt q\,\ell$. The phases have modulus one, so the constants are independent of $t$. Fixed-moment transfer gives the same estimate with $C_q$ in the arithmetic family.

In particular, after multiplication by $|a|$, \eqref{analytic:app} gives the precise normalized error
\begin{equation}\label{analytic:normalized-app}
 \|a(\calL_D-P_{\ell,D})(1/2+a)\|_q
 \le C_qe^{-\Re(a)\ell}(|a|L_X+|a|\ell).
\end{equation}
If $\ell=C_yL_X/H^{120}$ and $\Re(a)\ell\ge cC_yH$ in a fixed sector, put $x=\Re(a)\ell$. Its right side is at most
$C_qH^{120}xe^{-x}\le C_qH^{121}e^{-c'C_yH}$. Cauchy's formula on a slightly larger fixed circle then bounds every fixed moment of analytic suprema and derivatives in the bulk. The weaker condition $\Re(a)\ell\to\infty$ alone would not justify this conclusion.

\subsection{A local meromorphic Jensen estimate}
The next lemma is also useful without GRH and under finite Euler modifications. It is formulated locally so that no unproved global symmetry of a modified function is required.
\begin{lemma}[Moving-anchor local Jensen]\label{analytic:local-jensen}
Let $F_D$ be real entire with $F_D'\not\equiv0$. Suppose on $|z|\le1/4$,
\[
 -F_D'/F_D(1/2+z)=B_D^*(z)-m_D/z-
 \sum_{\alpha\in\mathcal P_D}2z/(z^2-\alpha^2),
\]
where $B_D^*$ is holomorphic and $O(L_X)$, and the paired series and its inverse-square tail converge locally. The near poles, with their indicated multiplicities, must agree with the actual zeros of $F_D$. Put $\Delta=\nu/L_X$, $1\ll\nu=o(H)$, and
\[
 N_D=m_D+2\#\{\alpha:|\alpha|\le12\Delta\},\qquad
 W_D=\Delta^2\sum_{|\alpha|>12\Delta}|\alpha|^{-2}.
\]
If $\E(N_D+W_D)\le C(\nu+1)$, then, for $U$ independently uniform on $[1,2]$, $A_{D,U}=-\Delta F_D'/F_D(1/2+U\Delta)$, and all $a,\eta>0$,
\begin{equation}\label{analytic:jensen-prob}
 \Pbb\{R_{F_D'}^{\mult}([1/2,1/2+\Delta])>\eta H\}
 \le\Pbb\{|A_{D,U}|<e^{-a}\}
 +\frac{C(\nu+1+\log(\nu+2)+a)}{\eta H}.
\end{equation}
Restricted estimates on a good set hold with its indicator and the original denominator.
\end{lemma}
\begin{proof}
Take $c=U\Delta$, $z=c+4\Delta e^{i\theta}$. For every $0<p<1$,
\[
 \int_0^{2\pi}\left|\frac{\Delta}{z-\alpha}\right|^p\frac{d\theta}{2\pi}\le C_p
\]
uniformly in $\alpha$. To see uniformity, rescale the circle to unit radius; away from the closest point the denominator is bounded below by a fixed multiple of angular distance, whose negative $p$-power is integrable. Near poles contribute at most $C_pN_D$ by subadditivity. For far paired poles, $|z|\le6\Delta$ and $|\alpha|>12\Delta$, so $|z^2-\alpha^2|\ge3|\alpha|^2/4$ and their entire normalized sum is at most $16W_D$. The analytic term is $O(\nu)$. Concavity of the logarithm gives a positive boundary-log mean bounded by $C\log(2+\nu+N_D+W_D)$; its expectation is $O(\log(\nu+2))$.

Every actual pole in the outer disc is a near zero of $F_D$. Its meromorphic Jensen weight satisfies
\[
 \int_1^2\log^+\frac4{|u-\pi/\Delta|}\,du\le8.
\]
For example integrate the positive logarithm on the larger interval $|u-\Re(\pi/\Delta)|<4$; discarding the imaginary part only increases it. The expected total pole cost is thus at most $8\E N_D$. Meromorphic Jensen between radii $2\Delta$ and $4\Delta$ has denominator $\log2$. At a zero of $F_D$ of order $r$, the additional zero of $F_D'$ has order $r-1$, which is bounded by the near-zero count. At all other points zeros of $F_D'$ equal zeros of $-F_D'/F_D$ with the same multiplicities. We obtain pointwise
\[
 R_{F_D'}^{\mult}\le
 \frac{B_{D,U}^++\log^-|A_{D,U}|+J_{D,U}}{\log2}+N_D.
\]
The target interval is contained in the inner disc for all $U\in[1,2]$. Remove the event $|A_{D,U}|<e^{-a}$, and apply Markov to the remaining nonnegative terms. This proves \eqref{analytic:jensen-prob}. Boundary poles and zeros follow by radial limits of the circle-average formula; their logarithmic singularities are integrable. Tonelli applies throughout to nonnegative majorants.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.45,>=Latex]
\fill[BMblue!8] (0,0) circle (.75);
\draw[BMorange,thick,dashed] (0,0) circle (.8);
\draw[BMblue,thick] (0,0) circle (.75);
\draw[BMgreen,thick] (0,0) circle (.125);
\draw[BMgray,densely dotted] (.09,.045) circle (.625);
\draw[very thick] (-.25,0)--(.25,0);
\fill (.09,.045) circle (.012) node[above right] {$z_*$};
\fill (0,0) circle (.01) node[below] {$t_j$};
\node[BMgreen,right] at (.8,.12) {$V_j$, radius $1/8$};
\node[BMblue,right] at (.8,.58) {$U_j$, radius $3/4$};
\node[BMorange,right] at (.8,.35) {$W_j$, radius $4/5$};
\node[align=left,right] at (.8,-.35) {Choose $|f(z_*)|=\max_{V_j}|f|$.\\
The radius-$5/8$ circle about $z_*$\\lies inside $U_j$.};
\end{tikzpicture}
\caption{The shifted Jensen construction in the $w$-plane. The thick
segment is $[t_j-1/4,t_j+1/4]$; it lies inside the radius-$1/2$ circle about
any $z_*\in V_j$. The dotted circle is one possible outer Jensen circle.
The figure is geometric and shows no numerical zero locations.}
\label{analytic:jensen-geometry}
\end{figure}

\subsection{Eight fixed anchors}
In the GRH setting the near poles satisfy a useful deterministic gap: if $c\in[\Delta,2\Delta]$, then $|c-i\gamma|\ge\Delta$. We use eight possible centers instead of averaging over all centers.
\begin{lemma}[Finite anchors for the central interval and bridge]\label{analytic:finite-anchors}
Fix $0<\eps<1/16$. Under the real Euler-model and analytic hypotheses, including GRH, put
\begin{gather}\label{analytic:central-parameters}
 \nu=H^{1/2+\eps/4},\quad\Delta=\nu/L_X,\quad
 \ell_c=L_X/H^{1/2+\eps/8},\quad r=H^{-1/4},\\
 T_F=H^{1/4+\eps/32},\qquad M=\lceil H^{1/2+3\eps/32}\rceil.\notag
\end{gather}
For $H^{-1/2+\eps}\le z\le1$, the number, with multiplicity, of zeros of $L_D'$ on
$[1/2,1/2+e^5H^{121}/L_X]$ exceeds $C_\eps zH$ with probability at most
\begin{equation}\label{analytic:central-bound}
 C_\eps H^{-2}\log H+C_\eps H^{-6}.
\end{equation}
The same conclusion holds with a fixed finite Euler modification of the type treated below.
\end{lemma}
\begin{proof}
First take eight distinct fixed shifts $v_1,\ldots,v_8$, and consider locations $\delta_j=e^{-t-v_j}$ in $[c\Delta,CH^{121}/L_X]$. The positive majorant
$f_r(x)=\exp(8C_0^2)\exp(-\|x\|^2/r^2)$ bounds the indicator of $|x_j|\le C_0r$. With the Fourier convention $\widehat f(\tau)=\int e^{-i\tau\cdot x}f(x)\,dx$, its \emph{normalized} Fourier $L^1$ norm is
$(2\pi)^{-8}\|\widehat f_r\|_1=f_r(0)$, independent of $r$. The Fourier tail outside the box of width $T_F$ is $O(e^{-c(rT_F)^2})$. The transfer parameters satisfy
\begin{equation}\label{analytic:eight-budget}
 \Delta\ell_c=H^{\eps/8},\quad rT_F=H^{\eps/32},\quad
 T_F/\sqrt M=O(H^{-\eps/64}),\quad M\ell_c/L_X=O(H^{-\eps/32}).
\end{equation}
Also $M\log(2+T_F)=o(L_X)$. The finite Taylor remainder and the arithmetic error, even after Fourier integration, are smaller than every fixed power of $H^{-1}$. The normalized approximation error is bounded by a fixed power of $H$ times $\exp(-cH^{\eps/8})$; multiplying by the Lipschitz norm $O(r^{-1})$ preserves this property. The random truncation tail has the same property.

The smooth Gaussian comparison has maximum distance $\delta_j\ll H^{121}e^{-H}$ and derivative norms $O(r^{-j})$, $j\le3$, so again its error is smaller than every fixed power of $H^{-1}$. The limiting covariance is $(v/4)\sech^2((v_i-v_j)/2)$. This matrix is positive definite: for $\lambda_j=e^{-v_j}$ it is a fixed positive multiple of the Gram matrix of $\lambda_j e^{-\lambda_jx}$ in $L^2(x\,dx)$. Distinct exponential functions are linearly independent, as follows by successively removing the smallest decay exponent at infinity. Thus the joint Gaussian density is bounded by a fixed constant and
\begin{equation}\label{analytic:sv-eight}
 \Pbb\bigl\{|G_D(t+v_j)|\le C_0r\ (1\le j\le8)\bigr\}
 \le Cr^8+O_A(H^{-A})=O(H^{-2}).
\end{equation}
No independence among the eight observations is assumed.

At scale $\Delta$ define the positive zero statistic
\[
 K_D(\Delta)=\sum_\rho\frac{\Delta^2}{\Delta^2+\gamma^2}
 =\Delta\{B_D(\Delta)-\calL_D(1/2+\Delta)\}.
\]
The polynomial moments and \eqref{analytic:normalized-app} at cutoff $\ell_c$ give $\|K_D(\Delta)\|_q\le C_q(\nu+1)$ for every fixed $q$. The near count and far paired tail of Lemma~\ref{analytic:local-jensen} satisfy pointwise
\[
 N_D\le145K_D(\Delta),\qquad W_D\le(145/288)K_D(\Delta).
\]
The second constant accounts for the fact that a representative $\alpha$ corresponds to two zeros. Hence $\|N_D\|_q+\|W_D\|_q\le C_q(\nu+1)$.

Choose $U_j=1+j/9$ and $c_j=U_j\Delta$. The eight-anchor estimate applies with $v_j=-\log U_j$. In the local Jensen proof the boundary term at each such center is pointwise at most $C\log(2+\nu+N_D+W_D)$. Since $|c_j-i\gamma|\ge\Delta$, every pole Jensen weight is at most $\log8$ (the weaker gap $\Delta/2$ would suffice). If one anchor $|\Delta\calL_D(1/2+c_j)|\ge r$, then
\[
 R_D^{\mult}([1/2,1/2+\Delta])
 \le C(1+\nu+N_D+W_D+\log(1/r)).
\]
The probability that no anchor works is $O(H^{-2})$. Markov in the fixed $q$th moment bounds the other failure probability by
$C_q((\nu+1+\log H)/T)^q$ at threshold $CT$.

The bridge from $\Delta$ to $e^5H^{121}/L_X$ is covered in the $t$-variable by $O(\log H)$ fixed-radius discs. In each small disc choose eight distinct real points. A small maximum below $r$ forces all eight values below $r$, so \eqref{analytic:sv-eight} and a union bound cost $O(H^{-2}\log H)$. Otherwise the sum of the negative logarithms of these maxima is $O((\log H)^2)$. The sum of large-disc suprema has $q$th norm $O_q(\log H)$ by Cauchy, the normalized moment bound, and Minkowski. Local shifted Jensen now bounds the bridge count, with failure at threshold $CT$, by
$CH^{-2}\log H+C_q(\log H/T)^q$. All the larger discs remain in the same fixed-sector approximation range of \eqref{analytic:eight-budget}.

Finally choose $q=\lceil8/\eps\rceil$ before taking $X\to\infty$ and put $T=zH$. Uniformly in the stated range, $\nu/T\le H^{-3\eps/4}$ and $T\gg(\log H)^2$. The high-moment terms are $O_\eps(H^{-6})$. This proves \eqref{analytic:central-bound}.
\end{proof}

\subsection{Retained local moments in the bulk}
Let
\begin{equation}\label{analytic:bulk-parameters}
 \ell_b=C_yL_X/H^{120},\quad d_X=H^{121}/L_X,\quad
 b=H-121\log H,\quad t_*=50\log H.
\end{equation}
Use a fixed-radius disc cover of $[\log2,b]$, with slightly larger discs still inside $|\Im w|<\pi/2$. Their real distances satisfy $\Re(e^{-w})\ell_b\ge cC_yH$. The constants in this construction are fixed before $X$.
\begin{lemma}[Local moments on one retained event]\label{analytic:retained-moments}
There is an event $\mathcal R_X$ with $\Pbb(\mathcal R_X^c)\ll H^{-7}$ such that, on every interval of length at most one in the indicated cover, every fixed moment of its real-root count is bounded after multiplication by $\ind_{\mathcal R_X}$. Every fixed moment of each analytic supremum and fixed derivative supremum is also bounded. The event is constructed from $O(H)$ fixed discs and is independent of the fine mesh chosen below.
\end{lemma}
\begin{proof}
The normalized moments and Cauchy's formula give the supremum and derivative assertions directly. The uniform density of the full random model, the positive Gaussian test, and finite characteristic-function transfer imply
\begin{equation}\label{analytic:scalar-small}
 \Pbb\{|G_D(t)|\le r\}\le Cr+O_A(H^{-A}),
 \qquad H^{-8}\le r\le1/4,
\end{equation}
uniformly in $t$. One permissible frequency cutoff and Taylor half-degree are $H^{10}$ and $\lceil H^{22}\rceil$: their ratio is $H^{-1}$, their degree-cutoff product divided by $L_X$ is $O(H^{-98})$, and $rH^{10}\ge H^2$. At the bounded initial times we use the full random density, rather than a Gaussian approximation requiring $t\to\infty$.

Let $m_j$ and $M_j$ be maxima on a small and a larger disc in the fixed cover. Remove the events $m_j<H^{-8}$; each is contained in a scalar small-value event at its center. The union has probability $O(H^{-7})$. On the retained event, $V_j=\log^+(1/m_j)\le8\log H$, and
\[
 \Pbb(\mathcal R_X\cap\{V_j>u\})\le Ce^{-u}+O_A(H^{-A})\quad(0\le u\le8\log H).
\]
Integrating this truncated tail gives $\E(\ind_{\mathcal R_X}V_j^q)\le C_q$ for every fixed $q$. Shifted Jensen bounds the roots in a unit interval by a fixed sum of $C(M_j+V_j)$. This proves the claim. The unretained tail of a root count is never integrated.
\end{proof}

\section{Crossing meshes and the uniform quantile estimate}\label{analytic:quantile-section}
We give the quantitative argument because it identifies both the sampling variance and the loss from the central region.
\subsection{Two nearby crossings of the Gaussian process}
Let $g$ be stationary with covariance $r(t)=\sech^2(t/2)$ and unit variance. Fix a level $u$. By Lemma~\ref{random:gaussian-regularity}, its paths may be taken $C^2$, its zeros at a fixed level are almost surely finite and simple on compact intervals, and the one-point Rice intensity is
$c_u=e^{-u^2/2}/(\pi\sqrt2)$.
\begin{lemma}[Two-point crossing bound]\label{analytic:two-crossings}
For intervals $I,J$ with disjoint interiors,
\[
 \E(N_u(I)N_u(J))\le C_u\int_I\int_J\min(|s-t|,1)\,ds\,dt.
\]
For two distinct cells of length $h\le1$, their crossing indicators have covariance in absolute value at most $C_uh^2$. A diagonal variance is at most $C_uh$.
\end{lemma}
\begin{proof}
For $t>0$, set $r=r(t)$. Then $r'^2=r^2(1-r)$ and $\Var g'(0)=1/2$. Conditional on $g(0)=g(t)=u$, the derivative means are $-ur'/(1+r)$ and $ur'/(1+r)$, and each variance equals
\[
 v_c=\frac12-\frac{r'^2}{1-r^2}
 =\frac{(1-r)(1+2r)}{2(1+r)}.
\]
Conditional Cauchy--Schwarz bounds the absolute product of the two derivatives in expectation by
$v_c+u^2r'^2/(1+r)^2\le C_u(1-r)$. The two-value density at $(u,u)$ is
\[
 p_t(u,u)=\frac{e^{-u^2/(1+r)}}{2\pi\sqrt{1-r^2}}.
\]
Thus its product with the conditional derivative moment, denoted $\rho_2(t)$, satisfies
\[\rho_2(t)\le C_u\sqrt{1-r(t)}\le C_u\min(t,1).\]

To justify the required Rice upper bound without presupposing a second-moment identity, replace the root count by
$(2\delta)^{-1}\int_I\ind_{|g-u|<\delta}|g'|$. On every fixed compact interval, the inverse function theorem at the finitely many simple zeros shows that this converges almost surely to the count. If $I,J$ have a positive separation, Gaussian conditioning and dominated convergence evaluate the limit of the expected product as the double integral of $\rho_2$. The covariance matrix is uniformly nonsingular at positive separation, which supplies the domination. Fatou gives the stated upper bound. If the intervals touch, trim them from inside and use monotone convergence; a fixed endpoint is a zero with probability zero. Finally a crossing indicator is bounded by its cell root count, so its product expectation is $O(h^2)$ and its individual mean is $O(h)$. These give the covariance and diagonal bounds.
\end{proof}

The probability $p_u(h)$ of opposite signs at two points distance $h$ is
\begin{equation}\label{analytic:crossing-mean}
 p_u(h)=c_uh+O_u(h^3).
\end{equation}
Indeed the average $(g(0)+g(h))/2$ and difference $(g(h)-g(0))/2$ are independent Gaussians of variances $(1+r(h))/2$ and $(1-r(h))/2$. Opposite signs at level $u$ occur exactly when the average lies within the absolute difference of $u$. Taylor expansion of the density of the average over this symmetric interval has error $O(\E|\text{difference}|^3)=O(h^3)$. Its variance differs from one by $O(h^2)$, and the standard deviation of the difference is $h/(2\sqrt2)+O(h^3)$. The leading term is $c_uh$.

For cells separated by distance $R\ge1$, whiten each of the two Gaussian value pairs. The smallest eigenvalue of a within-cell covariance is $1-r(h)\asymp h^2$, while the cross covariance entries are $O(e^{-R})$. The whitened cross matrix is therefore $O(h^{-2}e^{-R})$. Once this is small, the relative entropy from the product Gaussian law is bounded by its squared Hilbert--Schmidt norm: expand $-\log\det(I-AA^*)$ as a convergent power series. The elementary entropy bound on total variation, or its direct Gaussian-density proof by Cauchy--Schwarz, gives a crossing-indicator covariance $O(h^{-2}e^{-R})$. We only use this bound when $R=16\log H$ and $h=H^{-3/2}$.

\subsection{Sign tests without a separation restriction}
In the bulk $[t_*,b]$, smooth the sign at scale $\rho=H^{-5}$ and truncate each coordinate outside $[-K,K]$, $K=H$. Choose the smooth factors constant off the transition intervals and with $j$th derivative bounded by $C_j\rho^{-j}$; use a compact cutoff with the usual scaled derivative bounds at $K$. For $d\le4$ coordinates, integration by parts in each variable gives
\begin{equation}\label{analytic:fourier-budget}
 \|\widehat f\|_1\le CK^d\rho^{-2d},\qquad
 \int_{\|\tau\|_\infty>T_F}|\widehat f(\tau)|\,d\tau
 \le CK^d\rho^{-4d}T_F^{-2}.
\end{equation}
For example apply $1-\partial_{x_j}^2$ in every coordinate for the first bound and two further derivatives in a coordinate exceeding $T_F$ for the second; the supports have volume $O(K^d)$ and all relevant derivatives have the displayed bounds. At $d=4$, $T_F=H^{50}$, $M=\lceil H^{102}\rceil$, these costs are at most $CH^{44}$ and $CH^{-16}$. Moreover
\[
 T_F/\sqrt M=O(H^{-1}),\qquad M\ell_b/L_X=O(H^{-18}),
 \qquad M\log(2+T_F)=o(L_X).
\]
Finite characteristic-function transfer thus pays the entire Fourier norm. Approximation errors are $H^{O(1)}e^{-cH}$ and can be made smaller than the required power by fixing $C_y$ first. The full random-to-Gaussian comparison has maximum distance $e^{-t_*}=H^{-50}$; its first three derivative costs are $H^5,H^{10},H^{15}$, so the respective errors are $O(H^{-45}),O(H^{-90}),O(H^{-135})$. Scalar boundary layers cost $O(\rho)$ by positive small-value tests. The fixed eighth moment pays $O(K^{-8})$ for the tails, and retention costs $O(H^{-7})$. Consequently every two-point or four-point bounded sign test differs from its Gaussian counterpart by
\begin{equation}\label{analytic:sign-error}
 \delta_H\le CH^{-5}.
\end{equation}
This proof uses no inverse of the covariance of the observation vector. It remains valid for close or repeated times.

\begin{theorem}[Quantile estimate for real Euler families under GRH]\label{analytic:quantile}
Under the real model, finite-word, weighted-prime, density, and analytic hypotheses above, for each fixed $0<\eps<1/16$ and all $H^{-1/2+\eps}\le z\le1$,
\[
 \Pbb_X\left\{\max_{C\in\{R^{\dist},R^{\mult},S\}}|C-c(m,v)H_Q|>A_\eps zH_Q\right\}
 \le C_\eps\frac{\log H}{Hz^2}.
\]
The conclusion persists under the finite Euler modifications described below.
\end{theorem}
\begin{proof}
Set $h=H^{-3/2}$, $R=16\log H$. Shift the deterministic mesh by an arbitrarily small offset so that its endpoints are not zeros of any member of the finite arithmetic family. There are finitely many forbidden endpoints in a compact bulk interval because all derivatives are nontrivial analytic functions. All previous estimates are uniform in this offset. Use cells wholly inside $[t_*,b-2]$; the fixed terminal remainder lies in the bridge overlap, or is bounded by a fixed number of retained unit-window counts.

Let $S_X^{\mathrm{mesh}}$ be the crossing sum of the process equal to $G_D$ on $\mathcal R_X$ and to the constant one outside. There are $O(H/h)$ cells. The Gaussian diagonal variance costs $O(H)$; Lemma~\ref{analytic:two-crossings} bounds pairs within distance $R$ by a total $O(H(R+1))$. Far pairs cost, after division by $H^2$, $O(h^{-4}e^{-R})$. The actual two- and four-point comparison adds $O(\delta_H/h^2)$. Hence
\begin{equation}\label{analytic:mesh-variance}
 \frac{\Var S_X^{\mathrm{mesh}}}{H^2}
 \ll\frac{\log H}{H}+h^{-4}e^{-R}+\delta_H/h^2
 \ll\frac{\log H}{H}.
\end{equation}
This is a variance bound for a bounded mesh statistic. It does not bound the variance of the full root count. From \eqref{analytic:crossing-mean} and \eqref{analytic:sign-error},
\begin{equation}\label{analytic:mesh-bias}
 \left|\frac{\E S_X^{\mathrm{mesh}}}{H}-c(m,v)\right|
 \ll h^2+\frac{\log H}{H}+\frac{\delta_H}{h}
 \ll\frac{\log H}{H}.
\end{equation}
Here the Gaussian level is $u=-m/\sqrt v$; multiplication by the positive scale $\sqrt v/2$ does not change crossings.

It remains to bound roots missed by the mesh, including multiple roots. On a cell containing at least two roots counted with multiplicity, Rolle's theorem and Taylor's formula give
\[
 |G_D(t_i)|\le CK_1h^2\quad\hbox{or}\quad
 \sup_{I_i}|G_D''|>K_1,
 \qquad K_1=h^{-1/8}.
\]
The assertion includes a double zero, where the first derivative vanishes. The small-value radius is $Ch^{15/8}=CH^{-45/16}$, which exceeds $H^{-8}$. Equation \eqref{analytic:scalar-small} and the sixteenth derivative moment bound the event by $Ch^{15/8}+Ch^2\ll h^{15/8}$. Hölder with the retained sixteenth root-count moment yields
\[
 \E\bigl(\ind_{\mathcal R_X}N(I_i)\ind_{N(I_i)\ge2}\bigr)
 \ll(h^{15/8})^{15/16}=h^{225/128}.
\]
Summing the cells and the $O(\log H)$ initial segment gives a nonnegative total excess $E_X$ with
\begin{equation}\label{analytic:mesh-excess}
 H^{-1}\E E_X\ll h^{97/128}+\log H/H
 =H^{-291/256}+O(\log H/H).
\end{equation}
At the initial segment we use retained local root moments, not a Gaussian limit. A cell with precisely one simple root contributes a crossing; all other discrepancies are bounded by the indicated excess. Endpoint corrections are bounded because the shifted mesh avoids roots.

Uniformly for $z\ge H^{-1/2+\eps}$, the bias in \eqref{analytic:mesh-bias} is $o(z)$. Chebyshev and Markov, applied respectively to \eqref{analytic:mesh-variance} and \eqref{analytic:mesh-excess}, give a bulk failure probability at tolerance $CzH$ of at most
\[
 C\left\{z^{-2}\frac{\log H}{H}+z^{-1}H^{-291/256}
 +z^{-1}\frac{\log H}{H}+H^{-7}\right\}
 \ll\frac{\log H}{Hz^2}.
\]
For the absorption, the ratio of the second term to the first is at most $H^{-35/256}/\log H$, and that of the third is $z\le1$. Lemma~\ref{analytic:finite-anchors} bounds the missing central and bridge multiplicity by $C_\eps zH$, except on the smaller event \eqref{analytic:central-bound}. Thus the closed distinct and multiple counts both lie within $C_\eps zH$ of $c(m,v)H$.

The strict-sign count follows from Lemma~\ref{analytic:sign-sandwich} below. The bounded conductor comparison $|H_Q-H|\le C$ and $zH\to\infty$ permit replacement by the actual $H_Q$ on the good event. No bound on every exceptional sample is used. This proves the theorem.
\end{proof}

\begin{lemma}[Closed counts and strict signs]\label{analytic:sign-sandwich}
For a nonzero real analytic function on a neighborhood of $[a,b]$, with $q$ distinct zeros and total multiplicity $M$ on the closed interval and $S$ strict sign changes on the open interval,
\[
 2q-M-2\le S\le q.
\]
\end{lemma}
\begin{proof}
An interior zero has a strict sign change exactly when its multiplicity is odd. If there are $e$ even-multiplicity interior zeros, their extra multiplicities give $M-q\ge e$. At most two distinct zeros are endpoints. Therefore $S\ge q-2-e\ge2q-M-2$, and $S\le q$. This proof permits arbitrarily high multiplicity.
\end{proof}

\subsection{Finite Euler changes and summing dyadic families}
\begin{proposition}[Finite Euler stability]\label{analytic:finite-euler}
Suppose the hypotheses above hold for $L_D$. Fix a finite prime set and a finite collection of real Euler polynomials
\[
 E(s)=\prod_{p\in S}\prod_{j=1}^{d_p}(1-\alpha_{p,j}p^{-s}),\qquad |\alpha_{p,j}|\le1.
\]
For a fixed such $E$, the full quantile conclusion holds for $(L_DE)'$, with the same constant and the reference conductor $Q_D$. If $E$ varies over the finite collection, the conclusion holds provided every nonempty class, each of positive limiting density, has the stated arithmetic inputs under its own original conditional measure.
\end{proposition}
\begin{proof}
All zeros of $E$ have $\Re s\le0$. Thus $g_E=-E'/E$ and all fixed derivatives are bounded on the compact regions used here. Its logarithmic coefficients are bounded and supported on finitely many primes. We have
\[
 -\frac{(L_DE)'}{L_DE}=\calL_D+g_E,
 \quad \widetilde G_D(w)=G_D(w)+e^{-w}g_E(1/2+e^{-w}).
\]
The weighted means $m,v$ and the limiting Gaussian covariance are unchanged, and the full-model density proof uses arbitrarily large primes outside $S$. Expanding a modified word into old words costs at most a fixed exponential in its degree, so finite-word transfer and the moment bounds persist. The finite-prime Selberg truncation error for $g_E$ is $O_E(e^{-\ell\Re s})$, since the geometric tails start at $p^k>e^\ell$ and the weight equals one below that point. This gives the same approximation \eqref{analytic:app} with modified polynomials.

In the central disc replace $B_D$ in \eqref{analytic:hadamard} by $B_D+g_E(1/2+z)$. The actual near zeros and their multiplicities are exactly those of $L_D$. The reference positive zero statistic still supplies the near and tail moments; local Jensen applies without assigning a global functional equation to $L_DE$. Its pole gap is unchanged. All bulk and finite-anchor estimates can therefore be applied to the modified process itself. We have not asserted that an analytic perturbation changes the number of zeros by only $O(1)$.

Finally $L_DE$ is nonconstant. Otherwise its limit at $+\infty$ forces $L_DE\equiv1$. If $E$ is nonconstant it has a zero, contradicting the entireness of $L_D=1/E$; if $E\equiv1$, use $L_D'\not\equiv0$. A finite union of verified conditional classes proves the last assertion. An arbitrary thin subfamily is not covered by this argument.
\end{proof}

For a family of cardinality $\asymp X^a$, $a>0$, a fixed-tolerance dyadic estimate sums without an extra logarithmic factor. Discard parameters at most $\sqrt X$, whose total size is $O(X^{a/2})$. All remaining dyadic blocks have $H_{\mathrm{block}}=H+O(1)$, and their sizes form a geometric sum $O(X^a)$. This proves the cumulative fixed-tolerance estimate and the two regular shrinking-tolerance corollaries \eqref{intro:twothirds}--\eqref{intro:half}. An arbitrary function $z(X)$ may behave differently on the dyadic blocks; no unstated uniform envelope is used.

\section{Three unconditional families}\label{uncond:section}

We count zeros of the derivative of the uncompleted $L$-function.  In
particular, differentiating a gamma factor would give a different problem.
For a real analytic function $F$, let $R^{\rm dist}(F)$ and
$R^{\rm mult}(F)$ denote its numbers of distinct zeros and zeros counted
with multiplicity in $[1/2,1]$, and let $S^-(F)$ denote its strict changes
of sign in $(1/2,1)$.  Put
\[
 c_*={e^{-1/2}\over \pi\sqrt2}.
\]
All the probability measures in this section are the original uniform
counting measures.  Restricting an expectation to a good event always
means inserting its indicator, without renormalizing the measure.

\begin{theorem}\label{uncond:quadratic}
Let $\mathcal F(X)$ be the set of fundamental discriminants $D$ with
$1<|D|\le X$.  For each fixed $\eta>0$, all but $o_\eta(X)$ members satisfy,
simultaneously for $C=R^{\rm dist},R^{\rm mult},S^-$,
\[
 \big|C(L'(\cdot,\chi_D))-c_*\log\log|D|\big|
       \le\eta\log\log|D|.
\]
Both signs of the discriminant and every possible conductor at $2$ are
included.
\end{theorem}

\begin{theorem}\label{uncond:gaussian}
Let $K=\mathbb Q(i)$ and
\[
 \mathcal D_X=\{d\in\mathbb Z[i]:(d,2)=1,\ (d)\text{ square-free},
                               \ X<N(d)\le2X\}.
\]
For $d\in\mathcal D_X$, let $L_d(s)=L(s,\chi_{(1+i)^5d})$.  Its finite
conductor has norm $32N(d)$; write $Q_d=128N(d)$ for the conductor
including the field discriminant.  For each fixed $\eta>0$, all but
$o_\eta(X)$ labels satisfy
\[
 \max_{C=R^{\rm dist},R^{\rm mult},S^-}
 \big|C(L'_d)-c_*\log\log Q_d\big|\le\eta\log\log Q_d.
\]
The same assertion holds with uniform measure on the distinct primitive
characters occurring in this family.
\end{theorem}

\begin{theorem}\label{uncond:weight}
Let $k$ tend to infinity through all even integers and let $H_k$ be the
normalized level-one Hecke eigenbasis of weight $k$.  Use the unitary
normalization
\[
 L(s,f)=\prod_p(1-\lambda_f(p)p^{-s}+p^{-2s})^{-1}.
\]
For each fixed $\eta>0$, all but $o_\eta(|H_k|)$ forms satisfy
\[
 \max_{C=R^{\rm dist},R^{\rm mult},S^-}
 \big|C(L'(\cdot,f))-c_*\log\log(k^2)\big|
           \le\eta\log\log(k^2).
\]
The measure is unweighted, and the assertion includes both root numbers
$i^k=1$ and $i^k=-1$.
\end{theorem}

No theorem above assumes the Riemann hypothesis, nonvanishing at the
central point, or simplicity of a zero.  We give the arithmetic and
analytic inputs in some detail, since the passage from a mollified moment
to the very short interval next to the centre is sensitive to the family
and to the range of the shift.

\subsection{The arithmetic probability spaces}\label{uncond:arithmetic}
For the rational quadratic family the independent model has variables
$X_p\in\{0,1,-1\}$ with
\[
 \mathbb P(X_p=1)=\mathbb P(X_p=-1)={p\over2(p+1)},\qquad
 \mathbb P(X_p=0)={1\over p+1}.
\]
This includes $p=2$.  For every positive integer $n$,
\begin{equation}\label{uncond:qorth}
 \E_{\mathcal F(X)}\chi_D(n)
 =\mathbf1_{n=\square}\prod_{p\mid n}{p\over p+1}
       +O(X^{-1/2}n).
\end{equation}
Here and below sufficiently large implied constants also cover bounded
parameters.  One elementary derivation, which will also fix the
normalization needed for the mollifier, is as follows.  Write
$D=\epsilon cd$, where $d>0$ is odd and square-free, $\epsilon=\pm1$,
$c\in\{1,4,8\}$, and $d\equiv r\pmod8$.  The allowed classes are
\[
 c=1:\ \epsilon r\equiv1\pmod4;\qquad
 c=4:\ \epsilon r\equiv3\pmod4;\qquad
 c=8:\ r\text{ arbitrary odd}.
\]
Expanding $\mu^2(d)=\sum_{\alpha^2\mid d}\mu(\alpha)$ shows that each
odd class contains $Y/\pi^2+O(\sqrt Y)$ elements up to $Y$.  For odd
nonsquare $n$ the complete character sum in the progression modulo $8$
vanishes; summing the incomplete-period error over $\alpha\le\sqrt Y$
costs $O(\sqrt Y n)$.  For square $n$, inclusion-exclusion for $(d,n)=1$
gives the local factors $p/(p+1)$ and the same error.  The classes with
$c=1,4,8$ contribute respectively $4X/\pi^2,X/\pi^2,X/\pi^2$.
In the first group $\chi_D(2)=(-1)^{(r^2-1)/8}$; in the other two it is
zero.  Summing the classes proves \eqref{uncond:qorth}, including the
factor $2/3$ at $2$, and
\begin{equation}\label{uncond:qsize}
 |\mathcal F(X)|={6X\over\pi^2}+O(\sqrt X).
\end{equation}

For $K=\mathbb Q(i)$, use independent variables $X_{\mathfrak p}$ with
the same ternary law with $p$ replaced by $N\mathfrak p$, except that
$X_{(1+i)}=0$.  Distinct prime ideals of the same norm are distinct
independent coordinates.  We have
\begin{equation}\label{uncond:korth}
 |\mathcal D_X|={2\pi X\over3\zeta_K(2)}+O(\sqrt X\log(2X)),\qquad
 \left|\E_{\mathcal D_X}\chi_d(\mathfrak n)-\E X_{\mathfrak n}\right|
       \ll X^{-1/3}N\mathfrak n.
\end{equation}
For completeness, the number of points of one residue class modulo an
ideal $\mathfrak q$ in a norm annulus $(Y,2Y]$ is
$\pi Y/N\mathfrak q+O(\sqrt{Y/N\mathfrak q}+1)$.  This follows by
covering the boundary circle with fundamental squares of the rotated
lattice $\mathfrak q$.  A nonprincipal character modulo $\mathfrak n$
therefore has annular sum
$O(\sqrt{YN\mathfrak n}+N\mathfrak n)$, also with the oddness condition.
Apply this after the ideal-M\"obius expansion and sum
$N\mathfrak a\le\sqrt{2X}$; the error is
$O(\sqrt X N\mathfrak n\log(2X))$.  In the square-ideal case the main
Euler product is
\[
 {\pi X\over2}\prod_{\mathfrak p\mid\mathfrak n}(1-(N\mathfrak p)^{-1})
 \prod_{\mathfrak p\nmid2\mathfrak n}(1-(N\mathfrak p)^{-2})
 ={2\pi X\over3\zeta_K(2)}
       \prod_{\mathfrak p\mid\mathfrak n}{N\mathfrak p\over N\mathfrak p+1}.
\]
The elementary bound $2^{\omega(\mathfrak n)}\le N\mathfrak n$ suffices
for inclusion-exclusion.  Ideals divisible by $(1+i)$ have character
value zero.  Division by the first formula in \eqref{uncond:korth}
proves the second.

Gao's family definition and functional equation give
\begin{equation}\label{uncond:kcompletion}
 \Lambda_d(s)=(128N(d))^{s/2}(2\pi)^{-s}\Gamma(s)L_d(s)
                 =\Lambda_d(1-s)
\end{equation}
and primitivity of conductor $((1+i)^5d)$
\cite[\S2.3, (2.1)--(2.4)]{GaoReal2020}.
Equal primitive characters must have equal conductor ideals, so their
labels differ by a unit.  The supplementary quadratic law gives
$(-1/\mathfrak n)=1$ for odd ideals, whereas $(i/n)=-1$ for a primary
$n\equiv-1+2i\pmod4$ \cite[(2.2)]{GaoFourth2020}.
The Chinese remainder theorem permits the
additional condition $n\equiv1\pmod{\operatorname{rad}(d)}$.
Consequently the fibers of $d\mapsto\chi_d$ are exactly $\{d,-d\}$.
Thus passing to distinct characters divides both the numerator and the
denominator of every character-dependent event by two.

The weight family has a different local law.  If
$U_j=U_j(x/2)$ are the Chebyshev polynomials, set
\begin{equation}\label{uncond:plancherel}
 d\mu_p(x)={1+p^{-1}\over(1+p^{-1})^2-p^{-1}x^2}
                  {\sqrt{4-x^2}\over2\pi}\,dx,\quad -2\le x\le2.
\end{equation}
The identity
$\sum_{j\ge0}p^{-j}U_{2j}(x/2)
=(1+p^{-1})/((1+p^{-1})^2-p^{-1}x^2)$ and Sato--Tate
orthogonality show that $\E U_j(X_p/2)=p^{-j/2}$ for even $j$ and zero
otherwise.  The density relative to Sato--Tate lies between $2/3$ and
$6$.  Put $A_1(x)=x$ and $A_j(x)=U_j(x/2)-U_{j-2}(x/2)$ for $j\ge2$.
Then $|A_j|\le2$, $\E X_p^2=1+p^{-1}$, and
\begin{equation}\label{uncond:weightdrift}
 \E A_{2j}(X_p)=-(1-p^{-1})p^{-j+1},\qquad \E A_{2j-1}(X_p)=0.
\end{equation}
Hough's unweighted coefficient estimate says that, for fixed
$0<\epsilon<2$ and $n<k^{2-\epsilon}$,
\[
 {1\over |H_k|}\sum_{f\in H_k}\lambda_f(n)
       ={\mathbf1_{n=\square}\over\sqrt n}+O_\epsilon(k^{-\gamma(\epsilon)}),
 \qquad |H_k|=(k-1)/12+O(1).
\]
See \cite[Lemma 2.2]{HoughLog2014}.
There is no additional factor of $n$ in this error.  This coefficient
lemma holds for all even weights; a restriction to root number $+1$ in
the central-value application of that paper is not a restriction of the
coefficient lemma.

To multiply finite polynomials, use the Hecke algebra
$e_m e_n=\sum_{d\mid(m,n)}e_{mn/d^2}$ and the norm
\[
 \left\|\sum a_ne_n\right\|_{\rm H}=\sum |a_n|\tau(n)n.
\]
It is submultiplicative, since
$\sum_{d\mid(m,n)}\tau(mn/d^2)=\tau(m)\tau(n)$, as is checked prime by
prime.  Taking $\epsilon=1$ in Hough's estimate and using
$|\lambda_f(n)|,|\lambda_X(n)|\le\tau(n)$ for $n\ge k$ proves, with
some fixed $\kappa>0$,
\begin{equation}\label{uncond:hecketransfer}
 |\E_{H_k}P-\E P(X)|\ll k^{-\kappa}\|P\|_{\rm H}
\end{equation}
for every finite Hecke polynomial, with no support restriction.  In the
two quadratic families the analogous submultiplicative norm is
$\sum|a_n|n$ or $\sum|a_{\mathfrak n}|N\mathfrak n$, and the exponents
are $1/2$ and $1/3$ by \eqref{uncond:qorth} and \eqref{uncond:korth}.

\subsection{A central mollified bound for all signed discriminants}
\label{uncond:cbcsub}
The following extension of the quadratic mollifier calculation is needed
on the complete family, rather than only on $\chi_{-8d}$.

\begin{proposition}\label{uncond:cbc}
Write $L=\log X$, $H=\log L$, $M=X^{1/100}$, and let
$Q(v)=0$ for $v\le0$, $Q(v)=3(2v)^2-2(2v)^3$ for $0<v<1/2$, and
$Q(v)=1$ for $v\ge1/2$.  The entire mollifier
\[
 M_D(s)=(1-\chi_D(2)2^{-s})
       \sum_{\substack{n\le M\\n\ \mathrm{odd}}}
       {\mu(n)Q(\log(M/n)/\log M)\chi_D(n)\over n^s}
\]
satisfies
\begin{equation}\label{uncond:cbcestimate}
 \E_{\mathcal F(X)}|L(1/2+it,\chi_D)M_D(1/2+it)|^2
       \ll H^{20}\qquad (|t|\le\tfrac12 L^{-5/6}).
\end{equation}
\end{proposition}

\begin{proof}
We retain the class notation $D=\epsilon cd$, $d\equiv r\pmod8$ used
above, and work first with a fixed nonnegative smooth weight on
$Y<d<2Y$.  Write $a=(1-\epsilon)/2$ and $\zeta=\chi_D(2)$.
The completed primitive function is
$(cd/\pi)^{(s+a)/2}\Gamma((s+a)/2)L(s,\chi_D)$ with root number $+1$.
Removing the Euler factor at $2$ does not give it a new primitive
functional equation; we keep that factor explicitly throughout.

Here are the modifications of the calculation in
\cite[\S\S3--6]{CS2002}.  They are recorded also to identify the
secondary terms which would be lost by replacing a fixed congruence
class by the sum of its classes.  For odd $n$, let
$\tau_j(n)=\sum_{b\bmod n}(b/n)e(jb/n)$ and
$\widehat F(\xi)=\int F(v)e(-v\xi)\,dv$.  The Chinese remainder theorem
and Poisson summation give exactly
\begin{equation}\label{uncond:crtpoisson}
 \sum_{d\equiv r(8)}(d/n)F(d/Y)
 ={Y\over8n}(8/n)\sum_{j\in\mathbb Z}
             e(jrn/8)\tau_j(n)\widehat F(jY/(8n)).
\end{equation}
After truncating the square-free expansion at $\alpha\le V$, the
normalized expression has the factor
$(8/n)/(8n)\sum_{\alpha\le V,(\alpha,2n)=1}\mu(\alpha)/\alpha^2$,
with Fourier argument $jY/(8\alpha^2n)$.  Including the factor
$(\epsilon c/n)$ from $\chi_D(n)$, the total character multiplier
is $(8\epsilon c/n)$.

Set $A=(1+i)/2$, $B=(1-i)/2$, and
$\epsilon_n=1$ or $i$ according as $n\equiv1$ or $3\pmod4$.
Writing $G_j(n)=\tau_j(n)/\epsilon_n$, the phase
$e(jrn/8)\epsilon_n$ is
\[
 \begin{cases}
 \chi_8(jr)e^{is\pi/4}(2s/n),&j\text{ odd},\ s=\chi_4(jr),\\
 i^{jr/2}\{B+A\chi_4(n)\},&j\equiv2\pmod4,\\
 (-1)^{j/4}\{A+B\chi_4(n)\},&4\mid j.
 \end{cases}
\]
At an unramified odd prime, $G_j(p)=(j/p)\sqrt p$.  The resulting
quadratic character is principal precisely on the following branches:
\[
 \begin{array}{c|c}
 c&j\\ \hline
 1&\pm m^2\ (m\text{ odd}),\quad \pm2m^2\\
 4&\pm2m^2\\
 8&\pm4m^2.
 \end{array}
\]
Indeed, the mod-$8$ phases above can only alter the sign and the power
of $2$ in the radicand, never a nontrivial odd square-free part.

Let $T_\epsilon(u)=\cos(\pi u/2)+\epsilon\sin(\pi u/2)$.  Summing the
principal branches, including their Fourier Mellin phases, gives
\begin{align}
 S_8(u)&=-{2^{-2u}(1-2^{1-2u})\over1-2^{-2u}}T_\epsilon(u),\notag\\
 S_4(u)&=2^u S_8(u),\qquad
 S_1(u)=\left(\sqrt2\zeta+{2^{-u}\over1-2^{-2u}}\right)T_\epsilon(u).
 \label{uncond:2adicsums}
\end{align}
For example the $c=8$ branch with $2$-adic valuation $2$ has scalars
$-A,-B$ for signs $\epsilon,-\epsilon$, and the branches of valuations
$4,6,\ldots$ have $A,B$.  For $c=4$ these valuations are $1$ and
$3,5,\ldots$; for $c=1$ the odd branch contributes
$\zeta e^{i\pi/4},\zeta e^{-i\pi/4}$ and the odd positive valuations
contribute $A,B$.  These geometric series give \eqref{uncond:2adicsums}.

Put $\tau=(\delta_1+\delta_2)/2$, $\delta=(\delta_1-\delta_2)/2$ and
\[
 \Gamma_{a,z}(s)=\Gamma((1/2+a+s+z)/2)\Gamma((1/2+a+s-z)/2).
\]
The parity change in the secondary integral follows from the exact
reflection identity
\begin{equation}\label{uncond:parityidentity}
 {\Gamma_{0,z}(s)T_+(s-z)\over\Gamma_{1,z}(s)T_-(s-z)}
          ={\Gamma_{0,s}(z)\over\Gamma_{1,s}(z)}.
\end{equation}
To check it, apply reflection to
$p=(1/2+s+z)/2$, $q=(1/2+s-z)/2$; the gamma ratio is
$\cot(\pi q)$, while $T_+=\sqrt2\sin(\pi q)$ and
$T_-=\sqrt2\cos(\pi q)$.

In the odd-conductor case define
\[
 B_2=(1-\zeta2^{-1/2-\tau-\delta})
              (1-\zeta2^{-1/2-\tau+\delta}),\qquad
 E_2(s)={B_2\over(1-\zeta2^{-1/2-s+\delta})
                       (1-\zeta2^{-1/2-s-\delta})}.
\]
At either secondary residue $z=\delta$ or $z=-\delta$, put
$q=2^s$, $t=2^z$.  The relative secondary factor is
\begin{equation}\label{uncond:R2factor}
 R_\zeta(s,z)=8^{-s}{S_1(s-z)\over S_8(s-z)}E_2(s)
       ={-\sqrt2\zeta t^{-2}B_2\over
                q+q^{-1}-\zeta(\sqrt2t+(\sqrt2t)^{-1})}.
\end{equation}
The equality with $E_2(s)$ in \eqref{uncond:R2factor} is asserted only
for $z=\pm\delta$.  For other $z$ we define $R_\zeta(s,z)$ by the
last rational expression; this is the continuation used below.
It is even in $s$.  For $c=4$ the relative factor is $2^{-z}$, and for
$c=8$ it is $1$.  The apparent poles in \eqref{uncond:R2factor} cancel
against the $2$-Euler factor
\[
 \eta_{2,s}(1+2z)=(1-(2t^2q^2)^{-1})(1-(2t^2)^{-1})
                                      (1-q^2/(2t^2)).
\]
Their product is the entire, even expression
\begin{equation}\label{uncond:entire2factor}
 {\zeta\over\sqrt2}t^{-4}B_2(1-(2t^2)^{-1})
       \{q+q^{-1}+\zeta(\sqrt2t+(\sqrt2t)^{-1})\}.
\end{equation}
Thus this cancellation removes all the periodic denominator zeros, not
just their real representatives.

An additional precaution is necessary in the even-character classes.
Removing the square-free condition can produce the principal character
when $d=l^2$.  Use the even polynomial
\begin{equation}\label{uncond:killpoly}
 H_{\delta,\tau}(s)=
 {\{s^2-(1/2+\delta)^2\}\{s^2-(1/2-\delta)^2\}
  \over\{\tau^2-(1/2+\delta)^2\}\{\tau^2-(1/2-\delta)^2\}}
\end{equation}
in the approximate functional equation, whose Mellin kernel is
$\Gamma_{a,\delta}(s)H_{\delta,\tau}(s)2s/(s^2-\tau^2)$.
Since $H(\tau)=H(-\tau)=1$, the functional-equation contour proves the
same exact product formula.  In its odd-series representation the kernel
also has the factor $E_c(s)$: for $c=1$ this is obtained by multiplying
the primitive product formula by $B_2$ and removing the two Euler factors
inside the integral.  No functional equation for $L_D^{(2)}$ is assumed.  It kills the artificial principal poles
$\pm(1/2\pm\delta)$, with their required multiplicities.  The possible
extra gamma poles of $\Gamma_{0,s}(z)$ at $s=\pm(1/2+z)$ are killed
either by \eqref{uncond:entire2factor} when $\zeta=-1$, or by $H$ when
$\zeta=1$.  No such poles occur for $a=1$ in $|\Re s|<3/4$.

Here is a precise form of the resulting four main terms.  Define
$r_v(n)=\sum_{ab=n}(a/b)^v$, $Z(s;v)=\zeta(s-2v)\zeta(s)\zeta(s+2v)$,
write $l=l_1l_2^2$ with $l_1$ square-free, and put
$\check\Psi(w)=\int_0^\infty\Psi(x)x^w\,dx$.
For odd $p$, the Euler factors of $\eta_v(s;l)$ are
\[
 {p\over p+1}\begin{cases}
 (1-p^{-s})\{1+p^{-1}+p^{-s}-(p^{2v}+p^{-2v})p^{-s-1}
                                      +p^{-2s-1}\},&p\nmid l,\\
 1-p^{-s},&p\mid l_1,\\
 1-p^{-2s},&p\mid l, p\nmid l_1,
 \end{cases}
\]
and the factor at $2$ is
$(1-2^{-s-2v})(1-2^{-s})(1-2^{-s+2v})$.
Let $E_c(s)=1$ for $c=4,8$ and $E_1(s)=E_2(s)$; let
$R_8=1$, $R_4(s,z)=2^{-z}$, and $R_1=R_\zeta$.  More precisely, on square-free $d$ put
$\mathcal A_{\delta,\tau,c}(d)=(cd/\pi)^\tau
\Gamma_{a,\delta}(\tau)L_D^{(2)}(1/2+\delta_1)
L_D^{(2)}(1/2+\delta_2)$, and extend it to the square-free expansion
by the exact $H$-kernel formula above.  The sum
$Y^{-1}\sum_{d\equiv r(8)}(\sum_{\alpha^2\mid d,\,\alpha\le V}\mu(\alpha))
\chi_D(l)\mathcal A_{\delta,\tau,c}(d)\Psi(d/Y)$ equals
\begin{align}
 {1\over\pi^2\sqrt{l_1}}\bigg[&
 \sum_{\mu=\pm1}r_\delta(l_1)\Gamma_{a,\delta}(\mu\tau)
 (cY/(\pi l_1))^{\mu\tau}E_c(\mu\tau)\check\Psi(\mu\tau)
 Z(1+2\mu\tau;\delta)\eta_\delta(1+2\mu\tau;l)\notag\\
 &+\sum_{z=\pm\delta}r_\tau(l_1)\Gamma_{a,\tau}(z)
 (8Y/(\pi l_1))^zR_c(\tau,z)\check\Psi(z)
 Z(1+2z;\tau)\eta_\tau(1+2z;l)\bigg]
 \label{uncond:fourmain}
\end{align}
with error
\begin{equation}\label{uncond:twistederror}
 \ll_\epsilon Y^\epsilon l^\epsilon
       \{l_1^{-1/4}Y^{-1/4}+l_1^{-1/2}V^{-1}
                                    +l^{1/2}VY^{-1/2}\}.
\end{equation}
Coincident residues in \eqref{uncond:fourmain} mean their joint
holomorphic continuation.

We justify both this continuation and the error bounds, rather than
appealing to a change of conductor in the original calculation.
The zero Fourier mode in \eqref{uncond:crtpoisson} has $ln$ square,
so $n=l_1m^2$; its Euler product is exactly the $\eta$ product above.
Moving its contour to $\Re s=-1/4+\epsilon$ gives the first error in
\eqref{uncond:twistederror} and the residues at $\pm\tau,\pm\delta$.
On the principal nonzero branches, \eqref{uncond:parityidentity} and
\eqref{uncond:entire2factor} make the secondary integrand even.  At
$s=z=\pm\delta$ one has $R_\zeta(z,z)=8^{-z}E_2(z)$; these residues
cancel those of the first contour.  The remaining residues are the four
terms displayed above, and \eqref{uncond:killpoly} equals one there.

For nonprincipal branches, start the Fourier--Mellin calculation with
$w=-1/2+\epsilon+iv$ and an $s$-line $b=\epsilon$; this is the common
absolute-convergence strip $\max(|\Re\tau|,\Re w)<b<1+\Re w$.
Only after this identity has been obtained do we move to
$b=\epsilon+A_0$.  All poles of $\Gamma(s-w)$, $\Gamma_{a,\delta}(s)$,
$E_2(s)$ and $s^2-\tau^2$ lie to the left; the gamma decay remains after
the Fourier phase is included.  The Mellin transform is bounded by
\[
 Y^{-1/2+\epsilon}{\alpha\sqrt l\over\sqrt{|j|}}
 (1+|w|)^C|\check\Psi(w)|
              (1+|j|/(\alpha^2l))^{-A_0}.
\]
The odd Euler series factors as two quadratic $L$-functions and a
remainder bounded by
\[
 \alpha^\epsilon|j|^\epsilon l^{1/2+\epsilon}(l,j_2^2)^{1/2},
\]
where $j=j_0j_2^2$ and $j_0$ is square-free, with a bounded number of
$2$-adic twists.  Sum $j_2$ first, obtaining
$O(\alpha\sqrt{l/|j_0|})$, and apply Cauchy--Schwarz and the all-real-
primitive fourth-moment bound \cite[Lemma 3.5]{CS2002} to the dyadic
$j_0$-sum.  It costs $(\alpha^2l)^\epsilon(1+|w|)^C$.  Summing
$\alpha\le V$ gives the last error in \eqref{uncond:twistederror}.
The principal zeta factor, when present in the square-free tail, is
handled with \eqref{uncond:killpoly} before shifting contours.

For clarity, the shifts here have imaginary parts as large as
$L^{-5/6}$, not just $O(L^{-1})$.  Fix the final $\epsilon$ first and
choose $0<\vartheta<\min(10^{-4},\epsilon/100)$.  For large $Y$ the
shifts have modulus at most $\vartheta/4$.  Extend the $\alpha$ Euler
sum using $\Re s=\vartheta+1/\log Y$ and the circle
$|z|=\vartheta+1/(2\log Y)$.  The factor $2z$ cancels the zeta pole
at $z=0$, and $\Re(s-z)\ge1/(2\log Y)$.  The omitted tail is
\[
 \ll l^{\epsilon_1}l_1^{2\vartheta-1/2}
             Y^{\vartheta+\epsilon_1}V^{-1+4\vartheta}.
\]
With $V=Y^{1/20}$, $l\le M^2\le Y^{.04}$, and
$\epsilon_1<\epsilon/10$, this is absorbed by the middle term of
\eqref{uncond:twistederror}.  This $Y^\epsilon$ occurs only in a
power-saving error, never in the main bound \eqref{uncond:cbcestimate}.

The full square-free remainder can be checked separately.  Write
$d=l^2m$ with $m$ odd and square-free and $l>V$.  With $Y_l=Y/l^2$,
the large sieve \cite[Lemma 3.4]{CS2002} bounds the fourth mollifier
sum by $Y^\epsilon(Y_l+M^2)$, and the product approximate functional
equation and \cite[Lemma 3.5]{CS2002} bound the second $L$-sum by
$Y^\epsilon Y_l$.  The principal case $m=1$ is bounded separately and
is included in $M^2$.  Two applications of Cauchy--Schwarz and summation
over $l$ give $Y^\epsilon(V^{-1}+MY^{-1/2}\log Y)$ after normalization.
Summing \eqref{uncond:twistederror} against the two mollifier coefficients
therefore leaves at most
\begin{equation}\label{uncond:cbcerror}
 Y^\epsilon\{MY^{-1/4}+MV^{-1}+M^2VY^{-1/2}
                              +V^{-1}+MY^{-1/2}\},
\end{equation}
a fixed negative power when $.009\le\log M/\log Y\le.02$.

It remains to bound the main terms uniformly through colliding shifts.
We give the cancellation estimate used for this purpose.  For a generic
term $(w,v)$ in \eqref{uncond:fourmain}, its mollifier sum is
\[
 \mathcal A(w,v)=\sum_{r,s\ \mathrm{odd}}{\lambda(r)\lambda(s)\over
 r^{1/2+\delta_1}s^{1/2+\delta_2}}
 {r_v(l_1)\over l_1^{1/2+w}}\eta_v(1+2w;rs),\quad
 \lambda(n)=\mu(n)Q(\log(M/n)/\log M).
\]
The square-free rearrangement of the Euler factors gives
\begin{equation}\label{uncond:flatfactor}
 \mathcal A(w,v)=\eta_v(1+2w;1)
 \sum_{\gamma\ \mathrm{odd}}{H_{w,v}(\gamma)\over
            \gamma^{1+2\tau}h_{w,v}(\gamma)}
 S_\gamma(\delta_1+w,v)S_\gamma(\delta_2+w,v),
\end{equation}
where
\begin{align*}
 h_{w,v}(p)&=1+p^{-1}+p^{-1-2w}
       -(p^{2v}+p^{-2v})p^{-2-2w}+p^{-3-4w},\\
 H_{w,v}(p)&=1+p^{-1-2w}-r_v(p)^2p^{-1-2w}/h_{w,v}(p),\\
 S_\gamma(u,v)&=\sum_{a\le M/\gamma\atop a\ \mathrm{odd}}
 {r_v(a)\mu(a\gamma)\over a^{1+u}h_{w,v}(a)}
                   Q(\log(M/(a\gamma))/\log M).
\end{align*}
Let $E_\gamma=\prod_{p\mid\gamma}(1+C/\sqrt p)$.  The residue formula
of \cite[Lemma 6.1]{CS2002}, applied to these explicit Euler factors,
gives
\begin{equation}\label{uncond:flatbound}
 |S_\gamma(u,v)|\ll E_\gamma H^6
                  (|u+v|+L^{-1})(|u-v|+L^{-1}).
\end{equation}
Here are the estimates within that application.  Its generating series
is $\mu(\gamma)G(1+s,\gamma;u,v)J(s+u+v)J(s+u-v)$, with
$J(z)=1/\zeta(1+z)=z+O(z^2)$.  The derivatives of $G$ through order
three are $O(E_\gamma H^{2j})$: local ratios are $1+O(p^{-1})$ and
their logarithmic derivatives cost
$\sum_{p\mid\gamma}(\log p)^j/p\ll1+H^{j+1}$.
The cubic residues are divided by $(\log M)^j$, and the error is
$O(E_\gamma/L^2)$.  For $\gamma>M/2$ use $Q(v)=O(v^2)$ directly.
For $\gamma\le M^{1/2}$ apply the residue formula at $M$ and at
$M^{1/2}$ to the two pieces of the flat cutoff; their derivative
residues cancel.  These observations prove \eqref{uncond:flatbound}
also across the join of $Q$.  Finally
\[
 \sum_{\gamma\le M}{|H_{w,v}(\gamma)/h_{w,v}(\gamma)|E_\gamma^2\over\gamma}
       \ll\prod_{p\le M}(1+p^{-1}+Cp^{-3/2})\ll L.
\]
For $\delta_1=it$, $\delta_2=-it$, $|t|\ge4/L$, the two primary
residues must be taken together on $|w|=1/L$.  There
$\mathcal A\ll H^{12}(|t|+L^{-1})^2/L$ and
$Z(1+2w;it)\ll L/(|t|+L^{-1})^2$; the kernel $2/w$ and the contour
length cancel.  Each secondary term at $w=\pm it$, $v=0$ is
$O(H^{12}/(|t|L))$.  Thus the main contribution is $O(H^{12})$.
For $|t|\le4/L$, apply two-variable Cauchy to the entire mollified
moment on $|\delta_1|=10/L$, $|\delta_2|=20/L$.  The boundary shifts
are separated, $Z=O(L^3)$, and $\mathcal A=O(H^{12}L^{-3})$.
The Cauchy kernels have bounded total norm.  This proves the same
bound inside.  Bounding individual primary residues at $\tau=0$
would not be legitimate.

Divide by $(cY/\pi)^\tau\Gamma_{a,\delta}(\tau)$, take
$\Psi(x)=x^{-\tau}\Phi(x)$, and normalize by the actual class mass
$\check\Phi(0)/\pi^2+O(Y^{-1/2})$.  Equations
\eqref{uncond:cbcerror}--\eqref{uncond:flatbound} prove the weighted
bound, weakened to $H^{20}$.  Fixed plateaus which are at least one on
$[6/5,9/5]$, at scales $5Y/6$ and $10Y/9$, remove the weight.  For
$|D|\ge X^{.9}$ the single global choice $M=X^{.01}$ remains in the
compact interval $.009\le\log M/\log Y\le.02$.  The sum of the
dyadic conductor masses is $O(X)$, so no logarithm is lost in combining
the blocks.  For $|D|<X^{.9}$, the fourth-moment and large-sieve bounds
in \cite[Lemmas 3.4--3.5]{CS2002} give, by Cauchy--Schwarz, a
normalized contribution $O(X^{-.08})$.  This proves
\eqref{uncond:cbcestimate} on the original family.
\end{proof}

\subsection{Zero detectors in the three families}\label{uncond:detectorsub}
In this subsection a zero is written $\rho=1/2+\beta+i\gamma$.
The notation $N(\sigma,T)$ counts, with multiplicity, zeros with
$\beta>\sigma$ and $|\gamma|\le T$.

We first record the logarithmic fourth-moment bound needed to turn
Proposition~\ref{uncond:cbc} into a zero detector:
\begin{equation}\label{uncond:ss4}
 \E_{\mathcal F(X)}|L(1/2+it,\chi_D)|^4
                 \ll (\log X)^{10}(1+|t|)^8.
\end{equation}
Here is a derivation with a harmless, but explicit, height exponent.
For the fixed smooth partition function $G$ in
\cite[Lemma 2.9(ii)]{ShenStucky2024}, Proposition 1.3 of that paper
bounds the dyadic conductor sum of
$|\sum\chi_D(n)n^{-1/2-it}G(n/N)|^4$ by
\[
 C(1+|t|)^2\{M+N^2\log(2+N^2/M)\}\log^6(2+MN).
\]
Put $T=1+|t|$.  If $N\le\sqrt{MT}$ this is
$O(MT^4\log^6(2+M))$, since $\log^7(2+T)\ll T$.
For $N>\sqrt{MT}$ set $N_1=MT/N$.  The functional-equation Mellin
transform has the gamma quotient
\[
 {\Gamma(1/4+(s-it+a)/2)\over
  \Gamma(1/4-(s-it-a)/2)},\qquad a=0,1.
\]
Decompose the transformed series into dyadic blocks $N_0$ and insert
$V(x)=G(2x)+G(x)+G(x/2)$, which equals one on the support of $G$.
For $N_0\le N_1$ move the Mellin line only to $\Re s=-1/8$;
the first possible numerator pole has real part $-1/2$ and is not
crossed.  For $N_0>N_1$ move it to $\Re s=4$.
Stirling's formula and rapid Mellin decay give the pointwise majorant
\begin{align*}
 C\sum_{N_0\le N_1}^{\rm dyad}(N_0/N_1)^{1/8}
  \int_{\mathbb R}{|A_D(N_0,v-t)|\over(1+|v|)^9}\,dv
 +C\sum_{N_0>N_1}^{\rm dyad}(N_1/N_0)^4
  \int_{\mathbb R}{|A_D(N_0,v-t)|\over(1+|v|)^9}\,dv,
\end{align*}
where $A_D(N_0,w)=\sum\chi_D(n)n^{-1/2-iw}V(n/N_0)$.
The lower-line bound uses
$T\le(1+|v|)(1+|v-t|)$; two Mellin factors with decay of order $24$
leave the displayed integrable weight.  All contour shifts can first
be made on finite blocks.  The high-block tail is absolutely summable
using $|A_D|\ll\sqrt{N_0}$, so passage to the full series is justified.
Weighted H\"older and Proposition 1.3 now give
\[
 CT^2\left\{\sum_{N_0\le N_1}(N_0/N_1)^{1/8}F_M(N_0)
       +\sum_{N_0>N_1}(N_1/N_0)^4F_M(N_0)\right\},
\]
where $F_M(v)=\{M+v^2\log(2+v^2/M)\}\log^6(2+Mv)$.
For $N_1\ge1$ this is $O(T^2F_M(N_1))$ by geometric summation;
for $N_1<1$ it is $O(MT^2\log^6(2+M))$.  Thus the same
$MT^4\log^6(2+M)$ bound holds for every $N$.
Summing conductor blocks and dividing by \eqref{uncond:qsize} bounds
each smooth block in $L^4$ by $CL^{3/2}T$.  Take a partition cutoff
$Y\asymp X^4T^4$.  Periodicity and the vanishing complete sum of a
nonprincipal primitive character show by partial summation that the
remaining tail is $O(XTY^{-1/2})=O(1)$.  There are
$O(L+\log(2+T))$ blocks.  Minkowski proves \eqref{uncond:ss4}.
This argument avoids moving a localized even-character gamma quotient
past its pole at $-1/2+it$.

\begin{lemma}\label{uncond:qdetector}
For the rational family let $r=L/\ell\to\infty$, $\ell\to\infty$,
and $0\le T_*\le L^{-5/6}/32$.  With probability at least
\begin{equation}\label{uncond:qdetectorerror}
 1-CH^{20}(1+T_*\ell)e^{-cr}-Ce^{-KH},
\end{equation}
there is no zero with
$\beta>2/\ell$ and $|\gamma|\le T_*+\ell^{-1}e^{3\ell\beta}$.
Here $K$ is any fixed constant, and the constants in the estimate may
depend on $K$.  For $\nu=A\sqrt H$, the probability of a zero with
$\beta>\nu/(2L)$ and $|\gamma|\le2\beta$ is
\begin{equation}\label{uncond:qwedgebound}
 \ll H^{20}e^{-c\nu}+e^{-KH}.
\end{equation}
There is also a coarse detector, valid for $8\le\ell\le c_0L$,
$\alpha\ge1/L$, and $T_*\le1$, with error
$CL^{C_G}e^{-c_G\alpha L}$ for the same region with $\beta>\alpha$.
\end{lemma}

\begin{proof}
Put $B_D(s)=L(s,\chi_D)M_D(s)-1$.  The mollifier fourth moment is
$O(L^6)$: the square diagonal is bounded by
$\prod_{p\le M}(1+6/p+1/p^2)\ll L^6$, and the error from
\eqref{uncond:qorth} is $O(X^{-1/2}M^6)$.  Cauchy--Schwarz and
\eqref{uncond:ss4} give
$\E|B_D(1/2+it)|^2\ll L^8(1+|t|)^C$.
The flat part of the mollifier annihilates coefficients $1<n\le M^{1/2}$
of $LM-1$ and the remaining coefficients are at most $\tau(n)$.
Thus $|B_D(2+it)|\ll LX^{-1/200}$.
Apply the vector-valued three-lines theorem after division by a fixed
power of $s+3$.  For $0\le x\le3/2$ it gives
\begin{equation}\label{uncond:qcoarse}
 \E|B_D(1/2+x+it)|^2
         \ll L^8(1+|t|)^C e^{-(2/300)xL}.
\end{equation}
At an $L$-zero, $B_D=-1$; no assertion that the mollifier is zero-free
is needed.  Submean disks of radius comparable to $1/L$ and dyadic
height bands in \eqref{uncond:qcoarse} give the coarse detector.  More
explicitly the area and height weights cost a fixed power of $L$ and
a fixed power of $e^{3\ell\beta}$, absorbed by the exponential in
$\beta L$ after choosing $c_0$ sufficiently small.  The resulting
geometric sum is $CL^{C_G}e^{-c_G\alpha L}$.

To remove the power of $L$ near the centre, let
$h=L^{-5/6}/2$, $b=B_0H/L$, and
$u(x,t)=\log\|B_D(1/2+x+it)\|_{L^2(\mathcal F(X))}$.
Proposition~\ref{uncond:cbc} bounds $u(0,t)$ by
$Q_0=\tfrac12\log(C'H^{20})$ for $|t|\le h$.
Choose $B_0\ge16C_0/\kappa_0$, where
$u\le C_0H-\kappa_0xL$ follows from \eqref{uncond:qcoarse}.
The subharmonic function $u-Q_0+(\kappa_0/2)Lx$ is nonpositive on
the two vertical sides of $(0,b)\times(-h,h)$ and at most $C_0H$
on the horizontal sides.  Their harmonic measure satisfies
\[
 p(x,t)=\sum_{n\ \mathrm{odd}}{4\over\pi n}\sin(n\pi x/b)
        {\cosh(n\pi t/b)\over\cosh(n\pi h/b)}
 \le {9x\over b}e^{-\pi h/(2b)}\quad(|t|\le h/2).
\]
Since $h/b\to\infty$, it follows that
\begin{equation}\label{uncond:qboundarydecay}
 \E|B_D(1/2+x+it)|^2\ll H^{20}e^{-\kappa_0xL/2}
              \quad(0\le x\le b, |t|\le h/2).
\end{equation}
Submean disks of radius $\sigma/4$ centred at zeros with
$\sigma<\beta\le2\sigma$, $|\gamma|\le T$, lie in
$3\sigma/4\le x\le9\sigma/4$, $|t|\le T+\sigma/4$.
Integrating \eqref{uncond:qboundarydecay} gives probability
\begin{equation}\label{uncond:qlocalband}
 \ll H^{20}(1+T/\sigma)e^{-c\sigma L}
\end{equation}
provided this rectangle lies in the preceding one.

Take $a_c=A_cH/L$ with
$A_c=(K+C_G+2)/c_G$ and increase $B_0$ to at least $8A_c$.
Zeros with $\beta>a_c$ cost $O(e^{-KH})$ by the coarse detector.
Below $a_c$ use bins $j/\ell<\beta\le(j+1)/\ell$, $j\ge2$,
and height $2(T_*+\ell^{-1}e^{3(j+1)})$ in
\eqref{uncond:qlocalband}.  If $2/\ell\ge a_c$ there are no such
bins.  Otherwise their nonconstant heights have logarithm
$-H+\log r+3A_cH/r+O(1)=-H+o(H)$ and hence are $o(h)$.
The sum is bounded by
$CH^{20}(1+T_*\ell)\sum_{j\ge2}(1+e^{3(j+1)})e^{-crj}$,
which proves \eqref{uncond:qdetectorerror}.
For the wedge use the same high-zero cutoff and, below it, the bands
$\sigma=2^{j-1}\nu/L$, $T=4\sigma$.  Their geometric sum proves
\eqref{uncond:qwedgebound}.
\end{proof}

We next derive the Hecke-family detector from the precise range of
Gao's mollified moment.  Fix $\kappa=10^{-3}$, $m=1/2-5\kappa$,
$b=1/2$, $M=X^m$, and the cubic flat cutoff $Q$ used above, with join
at $b$.  The mollifier is the sum over primary Gaussian integers
$n\equiv1\pmod{(1+i)^3}$, with coefficient
$\mu_K(n)Q(\log(M/Nn)/\log M)$ and denominator $(Nn)^s$.
For a fixed nonnegative weight $\Phi$ on $[1,2]$, let
$W(z)=\E_\Phi|L_d(1/2+z)M_d(1/2+z)|^2$.
Gao's Proposition 3.5 \cite{GaoReal2020} states, with
$z=\tau+it$, $L_0=\log(32X/\pi^2)$,
\begin{align}
 W(z)=1+&\left\{{1-e^{-2\tau L_0}\over2\tau mL}
                   -e^{-\tau L_0}{\sin(tL_0)\over tmL}\right\}
 \int_0^b e^{-2\tau mL(1-v)}
       \left|Q'(v)+{Q''(v)\over2zmL}\right|^2dv\notag\\
 &+O_\Phi(X^{-\kappa-\epsilon}
                 +e^{-2m(1-b)\tau L}|z|^6L^5),
 \label{uncond:gaomoment}
\end{align}
for fixed $\epsilon>0$, $\tau\ge-1/(\epsilon L)$ and
$\epsilon/L\le|z|\le\kappa$.  Quotients at zero are interpreted by
continuity.  This is the second moment of $LM$, not of $LM-1$.
Put $\eta_0=m(1-b)$.  For $\tau\ge1/L$, the prefactor is nonnegative
and bounded: use $\sinh y/y\ge1$ and $\sin y/y\le1$.
Since $|z|L\ge1$, the integral is $O(e^{-2\eta_0\tau L})$, and the
$\tau^6L^5$ part of the error is absorbed into that exponential.
Consequently
\begin{equation}\label{uncond:gaodecay}
 |W(\tau+it)-1|\ll(1+|t|^6L^5)e^{-\eta_0\tau L}+X^{-\kappa}.
\end{equation}
In particular the loss is logarithm-free only at height
$|t|\le L^{-5/6}$.

\begin{lemma}\label{uncond:kdensity}
There are fixed positive $\sigma_0,\tau_0,c$ such that
\begin{equation}\label{uncond:kdensitybound}
 \E_{\mathcal D_X}N(\sigma,T)
       \ll(1+TL)(1+T^6L^5)e^{-c\sigma L}
       \quad(4/L\le\sigma\le\sigma_0, 0\le T\le\tau_0).
\end{equation}
For every fixed $\alpha>0$ there is $\theta_\alpha>0$ such that
\begin{equation}\label{uncond:kfar}
 \mathbb P_{\mathcal D_X}\{N(\alpha,X^{\theta_\alpha})>0\}
                       \ll X^{-c_\alpha}.
\end{equation}
Also, for $8\le\nu=o(L)$, the probability of a zero with
$\beta>\nu/(2L)$, $|\gamma|\le2\beta$ is
\begin{equation}\label{uncond:kwedge}
 \ll \nu e^{-c\nu}+X^{-c_0}.
\end{equation}
\end{lemma}

\begin{proof}
We spell out the application of Selberg's rectangle lemma, because
discarding its signed logarithm would lose \eqref{uncond:kdensitybound}.
Take $\lambda=\eta_0/100$, $S=\pi/(2\lambda)$, and rectangle half-height
$h=S/L$, with left side $1/2+\sigma/2$ and right side $2$.
A zero with $\beta>\sigma$ and $|\gamma-t_0|\le h/2$ contributes at
least $4h\cos(\pi/4)\sinh(\lambda\sigma L/2)$.
On each boundary average the signed $\log|LM|$ and use
$\E_\Phi\log|LM|\le\frac12\log W\le\frac12|W-1|$.
The left side is bounded by
$Ch\{(1+(T+2h)^6L^5)e^{-\eta_0\sigma L/2}+X^{-\kappa}\}$.
On the horizontal sides split the offset $u$ into
$[\sigma/2,\kappa/2]$, $[\kappa/2,.6]$, and $[.6,1.5]$.
The first uses \eqref{uncond:gaodecay} and integrates to
$C(1+(T+2h)^6L^5)L^{-1}e^{-\eta_0\sigma L/2}$ plus a fixed power
error.  On the second use Gao's Proposition 3.2 with a fixed
$\epsilon_0<\eta_0\kappa/100$:
\[
 |W(u+it)-1|\ll X^{\epsilon_0}
       \{e^{-2\eta_0uL}+e^{(\eta_0(1/2-u)-1/2)L}\}.
\]
After multiplication by the boundary weight $e^{\lambda uL}$ both
exponents are negative fixed multiples of $L$.
For the last interval the flat mollifier gives directly
$|LM(1/2+u+it)-1|\ll Le^{-\eta_0(u-1/2)L}$.
It also makes $LM$ zero-free near the right edge and gives
$|\log LM(2+it)|\ll Le^{-\eta_0L}$.  Thus the last interval and the
right edge contribute fixed negative powers of $X$.
Divide by the zero weight and cover $[-T,T]$ with $O(1+TL)$ rectangles.
Shrinking fixed $\sigma_0,\tau_0$ absorbs all these fixed-power errors
and proves the weighted form of \eqref{uncond:kdensitybound}.
Two fixed plateaus at scales $5X/6$ and $10X/9$ remove the weight;
using $4/L$ in the stated lower endpoint allows for the bounded change
of logarithmic scale.  The denominator is still $|\mathcal D_X|$.

For \eqref{uncond:kfar} a polynomial height bound is needed, rather
than the compact-height statement of Proposition 3.2 alone.
Its proof, using Gao's Lemmas 2.7--2.8, decomposes $B=LM-1$ as
$T_1-T_2$.  The large sieve gives
$\E|T_1|^2\ll X^\epsilon e^{-2\eta_0uL}$ uniformly in the phases
$n^{-it}$.  The second term is a Mellin integral on $\Re w=-u$;
the inverse Mellin weight is $e^{-Nn/X}$.  For
$\alpha/2\le u\le.7$, the fourth-moment bounds
\[
 \E|L(1/2+iv)|^4\ll X^\epsilon(1+v^2)^{1+\epsilon},\qquad
 \E|M(1/2+iv)|^4\ll X^\epsilon(2+M^2/X)
\]
and gamma decay imply
$\E|T_2|^2\ll X^{-2u+\epsilon}(1+|t|)^4$.
Hence $\E|B(1/2+u+it)|^2\ll
X^\epsilon(1+|t|)^4e^{-2\eta_0uL}$.
Cover $\beta\ge\alpha$, $|\gamma|\le T$ by
$O_\alpha(T+1)$ submean disks of fixed radius $\alpha/8$.
Since $B=-1$ at an $L$-zero, the probability is at most
$C_\alpha X^{\epsilon-\eta_0\alpha}(1+T)^5$.
Take $\epsilon=\theta_\alpha=\eta_0\alpha/100$.
For larger fixed $u$ the deterministic right-hand estimate applies.
This proves \eqref{uncond:kfar}.

Finally take $\beta_0<\min(\sigma_0/2,\tau_0/16)$.
The part $\beta>\beta_0$ of the wedge is controlled by
\eqref{uncond:kfar}.  Below it use the bands
$b_j=2^{j-1}\nu/L$, with height $8b_j$, in
\eqref{uncond:kdensitybound}.  Writing $v_j=b_jL$, their bound is
$Cv_j(1+v_j^6/L)e^{-cv_j}\ll Cv_je^{-cv_j/2}$.
Its geometric sum proves \eqref{uncond:kwedge}.
\end{proof}

For the weight family the needed zero density is a direct literature
input.  Hough's Main Theorem 1.1 \cite{HoughDensity2012} states, for
some sufficiently small fixed positive $\theta,\delta$,
\begin{equation}\label{uncond:hdensity}
 \E_{H_k}N(\sigma,T)\ll T\log k\,e^{-\theta\sigma\log k},
 \quad {2\over\log k}<\sigma<\tfrac12,\quad
       {10\over\log k}<T<k^\delta.
\end{equation}
Its measure is unweighted and its range includes all even weights.
Set $L=\log k$.  Binning $\beta$ into intervals of length $1/\ell$
shows that, for $r=L/\ell\to\infty$, $\ell\to\infty$, $T_*\le1$,
\begin{equation}\label{uncond:hdetector}
 \mathbb P\{\exists\rho:\beta>2/\ell,       |\gamma|\le T_*+\ell^{-1}e^{3\ell\beta}\}
       \ll(T_*L+r)e^{-cr}.
\end{equation}
Indeed the $j$th bin uses
$T_j=2(T_*+\ell^{-1}e^{3(j+1)})$, $j\ge2$.
Its smallest height is greater than $10/L$, its smallest offset is
greater than $2/L$, and its largest height is $e^{3\ell/2+O(1)}=k^{o(1)}$.
Thus every bin is within \eqref{uncond:hdensity}, and summing
$C(T_*L+re^{3(j+1)})e^{-crj}$ proves the assertion.
The same estimate on the bands $2^{j-1}\nu/L$, with height eight times
the offset, proves the wedge bound
\begin{equation}\label{uncond:hwedge}
 \mathbb P\{\exists\rho:\beta>\nu/(2L), |\gamma|\le2\beta\}
                  \ll\nu e^{-c\nu},\qquad \nu\to\infty,\quad\nu=o(L).
\end{equation}

\subsection{A zero-free complex approximation}\label{uncond:appsub}
Write $\mathcal L=-L'/L$.  For the rational and weight families use
\[
 K_\ell(z)={e^{\ell z}(e^{\ell z}-1)^2\over\ell^2z^3},\qquad
 P_\ell(s)=\sum_{n\le e^{3\ell}}\Lambda_L(n)w_\ell(n)n^{-s},
\]
where $\Lambda_L(p^j)=\chi_D(p)^j\log p$ in the rational family and
$\Lambda_L(p^j)=A_j(\lambda_f(p))\log p$ in the weight family, and
\[
 w_\ell(n)={ (3\ell-\log n)_+^2-2(2\ell-\log n)_+^2
                         +(\ell-\log n)_+^2\over2\ell^2}.
\]
The weight lies in $[0,1]$, is one for $n\le e^\ell$, and is zero for
$n>e^{3\ell}$.  The arithmetic norms of $P_\ell$ are at most
$Ce^{9\ell/2}$ and $Ce^{7\ell}$, respectively.  In the second case
expand $A_j$ as $e_{p^j}-e_{p^{j-2}}$ and use
$\tau(n)\le2\sqrt n$ to bound the norm by
$C\sum_{n\le e^{3\ell}}n\log n$.

The Gaussian Hecke family needs a kernel with stronger vertical decay.
Choose a fixed $\tau>0$ smaller than $\tau_0/10$, put $a=4/\tau$,
$k_\ell=\lfloor\ell/a\rfloor$, and define
\begin{equation}\label{uncond:dampedkernel}
 K_\ell^*(z)=K_\ell(z)
           \left({\sinh(az/2)\over az/2}\right)^{k_\ell}.
\end{equation}
If $U_1,U_2$ are uniform on $[0,\ell]$ and the $V_j$ are uniform on
$[-a/2,a/2]$, then
$K_\ell^*(z)=\E e^{Vz}/z$ for
$V=\ell+U_1+U_2+\sum V_j\in[\ell/2,7\ell/2]$.
Thus its Dirichlet weight $w_\ell^*(n)=\mathbb P(V\ge\log n)$ is
nonnegative, at most one, equals one up to $e^{\ell/2}$, and vanishes
above $e^{7\ell/2}$.  The corresponding ideal polynomial $P_\ell^*$
has arithmetic norm at most $Ce^{8\ell}$.  The kernel satisfies
\begin{equation}\label{uncond:kernelbounds}
 |K_\ell^*(u+iv)|\le{4\over\ell^2|u+iv|^3}
 \begin{cases}e^{7\ell u/2},&u\ge0,\\e^{\ell u/2},&u\le0.
 \end{cases}
\end{equation}
Moreover, for $\beta\le\beta_0=\tau/1000$, $\delta\ge0$, $|v|\ge\tau$,
\begin{equation}\label{uncond:verticaldamping}
 |K_\ell^*(\beta-\delta+iv)|
 \le {4e^{-\ell\delta/2-\tau\ell/20}\over\ell^2|v|^3}
                        (\tau/|v|)^{k_\ell}.
\end{equation}
Indeed the extra factor is at most
$\{\tfrac12 e^{a|u|/2}\tau/|v|\}^{k_\ell}$ and
$k_\ell\ge\tau\ell/8$ for large $\ell$.  The loss
$7\beta_0\ell/2$ is smaller than the gain from $2^{-k_\ell}$.

We use the following basic analytic facts in their unconditional form.
The primitive completed functions are entire of order one, their zeros
are in $0\le\Re s\le1$, and their real functional equations pair
$\rho$ with $1-\rho$ and $\bar\rho$.  These facts follow from the usual
theta-integral continuation for the two degree-one families, and from
the Mellin integral of the cusp form in the weight family.  Euler
coefficients bound the function on a right-hand line; the functional
equation, Stirling's formula and the maximum principle give polynomial
bounds on every fixed vertical strip.  Jensen at $2+iT$, with inner
radius $3$ and outer radius $4$, then gives
\begin{equation}\label{uncond:unitzeros}
 \#\{\rho:|\Im\rho-T|\le1\}\ll\log(Q(|T|+2))
\end{equation}
in the degree-one families.  The lower bound at the centre of the
Jensen disk is supplied by the absolutely convergent Euler product.
For weight $k$, the same bound is $O(\log(k+|T|+2))$; alternatively
take the real part of the completed logarithmic derivative at $2+iT$,
where each zero in the indicated band has weight at least $1/5$ and
the Euler logarithmic derivative is bounded.

Writing $z=s-1/2$, the order-one product and functional equation give
\begin{equation}\label{uncond:pairedhadamard}
 \mathcal L(1/2+z)=B(z)-{m_0\over z}
                         -\sum_{\alpha\in\mathcal P}{2z\over z^2-\alpha^2}.
\end{equation}
Here $m_0$ is the central multiplicity, $\mathcal P$ contains one
representative of each pair of noncentral completed zeros, and
\[
 B(z)=\begin{cases}
 \tfrac12\log(|D|/\pi)+\tfrac12\psi((1/2+a_D+z)/2),&\chi_D,\\
 \tfrac12\log Q_d+\psi(1/2+z)-\log(2\pi),&K,\\
 \psi(k/2+z)-\log(2\pi),&H_k.
 \end{cases}
\]
In particular $B=O(L)$ near $z=0$.  The paired series and its
inverse-square tail converge by \eqref{uncond:unitzeros}.  For root
number $-1$, the completed function is $z^{m_0}$ times an even
nonzero function at zero, with $m_0$ odd; its logarithmic derivative
is still odd after the $m_0/z$ term is retained.  No assumption
$m_0=1$ has been made.

The contour formula is
\begin{equation}\label{uncond:selbergidentity}
 \mathcal L(s)=P_\ell(s)+\sum_{\rho}K_\ell(\rho-s)+E_{\rm tr}(s),
\end{equation}
with starred versions for $K$.  Start the convolution integral on
$\Re z=2$, so that its Dirichlet series is absolutely convergent.
Move left across the completed zeros and the gamma poles, using
horizontal edges a distance $\gg1/\log(Q(2+T))$ from zero ordinates.
The local count \eqref{uncond:unitzeros} and the order-one product bound
the logarithmic derivative there by a fixed power of the logarithm.
The kernels have vertical decay $|z|^{-3}$, or $|z|^{-3-k_\ell}$.
The functional equation on left vertical edges, chosen a fixed distance
from gamma poles, and exponential kernel decay let the edges tend to
infinity.  The residue of $-L'/L$ at a zero is its negative
multiplicity; consequently the sign in
\eqref{uncond:selbergidentity} is positive when the argument is
$\rho-s$.  This also fixes the sign if the denominator is instead
written $(s-\rho)^3$.
The trivial-zero contribution is
$O(\ell^{-2}e^{-\ell\Re s})$ in the unstarred cases, and
$O(\ell^{-2}e^{-\ell\Re s/2})$ in the starred case.  For the latter
the gamma poles are $0,-1,-2,\ldots$; a completed zero at a boundary
point, if present, is counted separately with its multiplicity.

\begin{lemma}\label{uncond:approximation}
For the rational and weight families, outside the detector in
Lemma~\ref{uncond:qdetector} or \eqref{uncond:hdetector}, the function
$L$ is zero-free at $s=1/2+\delta+it$, simultaneously for
$|t|\le T_*$, $4/\ell\le\delta\le3/2$, and
\begin{equation}\label{uncond:app}
 \mathcal L(s)=P_\ell(s)+
 O\left(e^{-\delta\ell}
           \{L+|P_\ell(1/2+4/\ell+it)|\}\right).
\end{equation}
For $K$, outside a set of probability
\begin{equation}\label{uncond:kappbad}
 C(T_*L+r)(1+T_*^6L^5)e^{-cr}+CX^{-c_0},
       \qquad r=L/\ell\to\infty,\quad T_*\le\tau/4,
\end{equation}
the analogous assertion holds for $8/\ell\le\delta\le3/2$, with
$P_\ell^*$ and $e^{-\delta\ell/2}$ in place of $P_\ell$ and
$e^{-\delta\ell}$.  If $T_*\le L^{-5/6}$ the factor
$1+T_*^6L^5$ in \eqref{uncond:kappbad} is bounded.
\end{lemma}

\begin{proof}
At the anchor $s_0=1/2+a+it$, set
$S_0=\sum_\rho a/|s_0-\rho|^2$ and
$T_0=\sum_\rho(a-\beta)/|s_0-\rho|^2$.
The ratio of the contribution of a horizontal pair to $T_0$ and to
$S_0$ is
\[
 {a^2+(\gamma-t)^2-\beta^2\over
  a^2+(\gamma-t)^2+\beta^2}\ge3/5
\]
whenever $|\beta|\le a/2$ or $|\gamma-t|>2|\beta|$.
For $a=4/\ell$, the unstarred detector gives exactly these alternatives.
In the variables $A=\ell a=4$, $B=\ell\beta$, $C=\ell(\gamma-t)$,
the sum of the three exponential terms in $K_\ell$ divided by the
anchor summand is, for $B\le2$, at most
\[
 {2\over A^2}(e^{-A/2}+2e^{-A}+e^{-3A/2})<1/32.
\]
For $B>2$, $|C|>e^{3B}$ and it is at most
$(e^{-2A}+2e^{-5A/2}+e^{-3A})/A<1/32$.
The real part of \eqref{uncond:pairedhadamard} and
\eqref{uncond:selbergidentity} therefore absorb the zero sum with
coefficient $3/5-1/32=91/160$, giving
$S_0\ll L+|P_\ell(s_0)|$.
At a rightward point with $A_1=\ell\delta\ge4$, the same comparison
gives $Ce^{-A_1}$ times the anchor sum: if $B\le2$ use
$|s-\rho|\ge|s_0-\rho|$ and $\ell|s-\rho|\ge A_1/2$;
if $B>2$ use $|C|>e^{3B}$ to remove the positive exponential.
This proves \eqref{uncond:app}.  The inequalities hold up to
$\delta=3/2$; this endpoint is useful for the first complex disks.

For the starred kernel exclude the following two sets of zeros:
\[
 \begin{array}{ll}
 4/\ell<\beta\le\beta_0,&
 |\gamma|\le T_*+\min(\tau,\ell^{-1}e^{4\ell\beta}),\\
 \beta>\beta_0,&|\gamma|\le Y=X^{\theta_{\beta_0}}.
 \end{array}
\]
The second has probability $O(X^{-c_0})$ by
\eqref{uncond:kfar}.  Apply \eqref{uncond:kdensitybound} to the first
in bins $j/\ell<\beta\le(j+1)/\ell$, $j\ge4$.
Their heights are at most $2(T_*+\min(\tau,\ell^{-1}e^{4(j+1)}))$.
The two prefactors are bounded by
$C(T_*L+r)e^{4(j+1)}$ and
$C(1+T_*^6L^5)(1+r^6/L)e^{24(j+1)}$.
The geometric sum and $r\to\infty$ absorb $1+r^6/L$, proving
\eqref{uncond:kappbad}.

Now take $a=8/\ell$.  The pair ratio is again at least $3/5$.
Zeros with $\beta\le\beta_0$, $|\gamma-t|>\tau$ contribute, by
\eqref{uncond:verticaldamping} and \eqref{uncond:unitzeros},
$O(Le^{-\ell\delta/2-\tau\ell/20})$.
Those with $\beta>\beta_0$ have $|\gamma-t|>Y/2$ and contribute
\[
 O\left(\ell^{-2}e^{7\ell/4-\ell\delta/2}
                          Y^{-2}\log(QY)\right)
             \ll Le^{-\ell\delta/2}X^{-c},
\]
because $\ell=o(L)$.  For the remaining zeros put $A=8$, and use
\eqref{uncond:kernelbounds}.  If $B\le4$ the kernel-to-anchor ratio
is at most $8A^{-2}e^{-A/4}=e^{-2}/8<1/32$.
If $B>4$, then $|C|>e^{4B}$, and the ratio is at most
$4A^{-1}e^{-9A/4}<1/32$.  The same absorption works.
At $A_1=\ell\delta\ge8$ the ratio is $Ce^{-A_1/2}$, using
$|s-\rho|\ge|s_0-\rho|$ in the first case and
$|C|>e^{4B}$ in the second.  This proves the starred assertion,
including zero-freeness throughout the stated complex region.
\end{proof}

\subsection{Model bounds and the central interval}\label{uncond:central}
In all three families set
\[
 G_D(w)=e^{-w}\mathcal L_D(1/2+e^{-w}),\qquad
 G_E(w)=e^{-w}\sum_{p,j\ge1}a_{p,j}(\log p)p^{-j(1/2+e^{-w})},
\]
with prime ideals and their norms in the Hecke case.  In the quadratic
cases $a_{p,j}=X_p^j$; in the weight case $a_{p,j}=A_j(X_p)$.
The analytic construction, moment bounds and Gaussian comparison of
Lemmas~\ref{random:analytic-construction}, \ref{random:general-model}
and \ref{random:gaussian-comparison} apply.  Here their parameters are
\begin{equation}\label{uncond:modelparameters}
 \begin{aligned}
 \E G_E(t)&=\mu+O(e^{-t}),\\
 \operatorname{Cov}(G_E(t),G_E(s))
   &={1\over4}\operatorname{sech}^2((t-s)/2)+O(e^{-t-s}),\\
 \mu&=\begin{cases}1/2,&\text{quadratic cases},\\-1/2,&H_k.\end{cases}
 \end{aligned}
\end{equation}
We indicate the checks that distinguish these applications.  The prime
sum is an analytic $L^2$ martingale; Cauchy's formula on a slightly
larger fixed sector gives local uniform convergence and derivative
moments.  Higher prime powers converge absolutely there.  The prime
number theorem, or the prime-ideal theorem for the fixed field $K$,
gives
$\sum(\log p)p^{-1-z}=z^{-1}+O(1)$ and
$\sum(\log p)^2p^{-1-z}=z^{-2}+O(1)$ in the required small sectors.
The second prime powers have mean $1+O(p^{-1})$ in the quadratic
cases and $-1+O(p^{-1})$ by \eqref{uncond:weightdrift}; these give
the two means in \eqref{uncond:modelparameters}.  The first powers
give the covariance.  All remaining covariance terms are absolutely
summable.  Whole-prime blocks have range at most
$C|a|(\log p)p^{-1/2-\Re a}/(1-p^{-1/2-\Re a})$.
The squared ranges sum to $O(1)$ in each fixed sector, and their cubes
sum to $O(|a|^3)$.  Thus the moment and Lindeberg estimates also hold
for the continuous local laws \eqref{uncond:plancherel}.

In particular, for a fixed finite number of points and every $q\ge2$,
the normalized model polynomials have $L^q$ norm $O(\sqrt q)$.
The same holds for the actual polynomials for fixed $q$, by the
arithmetic norm estimates above.  At an anchor $a_0=4/\ell$ or
$8/\ell$, the precise bound is
\begin{equation}\label{uncond:anchormoment}
 \|\ell^{-1}P_\ell(1/2+a_0+it)\|_q\ll_q1,
\end{equation}
uniformly in the height $t$; the unnormalized norm is $O_q(\ell)$.
Phases do not affect the range estimates.  Finite-word transfer bounds
the error for a product of degree $2m$ by
$X^{-\kappa}\exp(Cm\ell+O(m\log m))$, with $X$ replaced by $k$ in
the weight family.  Taylor expansion of $e^{ivY}$ to order $2m-1$
then gives characteristic-function error
\begin{equation}\label{uncond:cfbudget}
 2(C|v|/\sqrt m)^{2m}
       +X^{-\kappa}\exp(Cm(\ell+\log(2+|v|)+\log m)).
\end{equation}
The actual even remainder is transferred before it is bounded; this
is why the estimate is valid on the original family.  This is the
argument of Proposition~\ref{transfer:characteristic-functions},
with the actual arithmetic norms verified here.

The ternary models have a uniform negative one-point moment, by
Lemma~\ref{random:joint-small} and
Corollary~\ref{random:ideal-onepoint-negative}:
\begin{equation}\label{uncond:ternarynegative}
 \E|G_E(t)|^{-a_0}\le C\qquad(t\ge\log2)
\end{equation}
for some $a_0>0$.  The prime-ideal version is obtained by precisely
the same prime-window argument: the fixed-field prime-ideal theorem
counts every logarithmic window, the active local variances are at
least $3/4$, and prime ideals of equal norm remain independent.
The single inactive ideal $(1+i)$ is omitted.  No assertion about
independence of equal norms is used.
For the weight model the following substitutes suffice:
\begin{equation}\label{uncond:weightsmall}
 \mathbb P(|G_E(t)-v|\le h)\ll e^th,\qquad
 \mathbb P(|G_E(t)-v|\le h)\ll h+e^{-t/4}.
\end{equation}
For the first inequality condition on all primes except $2$.
If $a=e^{-t}$ and $r=2^{-1/2-a}$, its exact block is
$a\log2\,(rx-2r^2)/(1-rx+r^2)$, whose derivative divided by $a$ is
$\log2\,r(1-r^2)/(1-rx+r^2)^2\gg1$ on $[-2,2]$.
The density in \eqref{uncond:plancherel} is bounded, giving density
$O(a^{-1})$.  For the second inequality smooth an interval at width
$e^{-t/4}$ and use the Gaussian comparison; its first three derivative
costs are absorbed by $e^{-t}$, $e^{-2t}$ and $e^{-3t}$, respectively.
The Gaussian marginal density is bounded.

Take now $\nu=A\sqrt H$, $\Delta=\nu/L$, with fixed $A>0$,
and $\ell=L/\sqrt\nu$.  On an interval
$c\Delta\le\delta\le C\Delta$ the detectors and
Lemma~\ref{uncond:approximation} imply
\[
 \|\mathbf1_{\rm good}\,\delta(\mathcal L-P_\ell)
                      (1/2+\delta)\|_1
                \ll\nu e^{-c\sqrt\nu}=o(1).
\]
Here \eqref{uncond:anchormoment} was used with its normalization.
The detector probabilities tend to zero, including the factor $H^{20}$
in the rational case.  In \eqref{uncond:cfbudget} choose
$m=\lfloor\nu^{1/8}\rfloor$ and $|v|\le\nu^{1/64}$.
Then $|v|/\sqrt m\ll\nu^{-3/64}$ and
$m\ell/L\ll\nu^{-3/8}$.  The model tail tends to zero, so uniformly
in these real shifts
\begin{equation}\label{uncond:anchorlaw}
 \delta\mathcal L_D(1/2+\delta) \Longrightarrow\ N(\mu,1/4).
\end{equation}
For $U$ uniform on $[1,2]$, the same statement implies
\begin{equation}\label{uncond:anchoravoid}
 \mathbb P\bigl(|\Delta\mathcal L_D(1/2+U\Delta)|<e^{-\sqrt H}\bigr)
                         =o(1).
\end{equation}
To justify the shrinking threshold, first bound it by the probability
of a fixed interval of radius $\varepsilon$, pass to the limit using
\eqref{uncond:anchorlaw}, and then let $\varepsilon$ decrease to zero.
Uniformity for $U\in[1,2]$ follows from the uniform estimates just
proved.  No quantitative conclusion is being extracted from weak
convergence.

\begin{proposition}\label{uncond:centralnegligible}
In each of the three families,
\[
 R^{\rm mult}_{L'_D}([1/2,1/2+\Delta])=o_{\mathbb P}(H).
\]
\end{proposition}
\begin{proof}
Remove the wedge exceptional sets in
\eqref{uncond:qwedgebound}, \eqref{uncond:kwedge}, or
\eqref{uncond:hwedge}, and, in the rational case, the
$O(X^{-1/2})$ proportion $|D|\le\sqrt X$.  Every remaining zero
has $|\beta|\le\Delta/2$ or $|\gamma|>2|\beta|$.
For a horizontal pair its real resolvent at $\Delta$ is at least
\[
 {6\over5}{\Delta\over\Delta^2+\beta^2+\gamma^2}.
\]
This follows by writing $D_0=\Delta^2+\beta^2+\gamma^2$:
the numerator is at least $3D_0/5$ and the denominator at most
$D_0^2$.  Zeros on the symmetry line give nonnegative terms directly.
Thus the positive statistic
\[
 K_D=\sum_\rho{\Delta^2\over\Delta^2+|\rho-1/2|^2}
       \le{5\over3}\Delta\Re\{B(\Delta)-\mathcal L_D(1/2+\Delta)\}
\]
has restricted expectation $O(\nu+1)$ by the anchor estimate and
$B=O(L)$.  If $N_D$ counts the near zeros $|\rho-1/2|\le12\Delta$
and $W_D=\Delta^2\sum_{|\alpha|>12\Delta}|\alpha|^{-2}$ is over the
paired representatives in \eqref{uncond:pairedhadamard}, then
$N_D\le145K_D$ and $W_D\le145K_D/288$.
All hypotheses of Lemma~\ref{analytic:local-jensen} now hold with
the original denominator and its good-set indicator.
Using \eqref{uncond:anchoravoid}, that lemma bounds the probability
of a count exceeding $\eta H$ by
\[
 o(1)+{C\{\nu+1+\log(\nu+2)+\sqrt H\}\over\eta H}=o(1).
\]
The central pole $m_0/z$ is included in $K_D$ and in $N_D$.
At a central zero of order $m_0$, the derivative has order $m_0-1$;
the lemma counts this contribution.  The argument consequently applies
unchanged to every root-number $-1$ form, without a rank-one assumption.
Finally $L'\not\equiv0$: a quadratic character has an active prime,
and for a level-one form $\lambda_f(2)=0$ implies $\lambda_f(4)=-1$.
\end{proof}

\subsection{The short bridge}\label{uncond:bridgesub}
We will need a growing-dimensional small-ball test for the weight
family as well as for the ternary models.  The following variant makes
the necessary hypothesis on continuous blocks explicit.

\begin{lemma}\label{uncond:rangeblock}
Let $Y=\mu+\sum\xi_p\in\mathbb R^r$ be a finite sum of independent
centred blocks, with covariance $cI\le\Sigma\le CI$ and
$\|\mu\|^2\le Cr$.  Suppose $\|\xi_p\|\le\beta_p\le1$ and, for
every $h\in\mathbb R^r$, the directional ranges satisfy
\[
 \sum_p\bigl(\mathop{\rm ess\,sup}h\cdot\xi_p
                 -\mathop{\rm ess\,inf}h\cdot\xi_p\bigr)^2
                         \le C\|h\|^2.
\]
For all sufficiently large $r$, and a sufficiently small fixed
$\epsilon_0>0$, put $A_0=\operatorname{tr}\Sigma+\|\mu\|^2$ and $m=\lfloor\epsilon_0r\rfloor$ and
$\mathcal Q(y)=((A_0-\|y\|^2)/(A_0-1))^{2m}$.  Then
\[
 \mathbf1_{\{\|y\|\le1\}}\le\mathcal Q(y),\qquad
 \E\mathcal Q(Y)\le e^{-cr}+e^{Cr}\sum_p\beta_p^3.
\]
\end{lemma}
\begin{proof}
For sufficiently large $r$, $A_0-1\ge cr/2$ and $m\ge1$.
The Gaussian calculation is that in
Lemma~\ref{random:finite-block-test}: its centred quadratic norm has
$L^q$ norm $O(\sqrt{rq}+q)$, so the expected polynomial is at most
$2^{-2m}$ when $\epsilon_0$ is small.  For completeness, the replacement
argument uses only the displayed directional-range condition.
Hoeffding bounds every mixed partial sum, including Gaussian replacement
blocks, by $\E e^{h\cdot W}\le e^{C\|h\|^2}$.
A $1/2$-net of the sphere with at most $5^r$ points gives
$\|W\|_{L^q}\ll\sqrt r+\sqrt q$.  Write $p=2m$ and
$q(y)=A_0-\|y\|^2$.  The third directional derivative is
\[
 (A_0-1)^{-p}\{p(p-1)(p-2)q(y)^{p-3}(-2y\cdot h)^3
       +3p(p-1)q(y)^{p-2}(-2y\cdot h)(-2\|h\|^2)\}.
\]
Its absolute value is bounded by
$e^{Cr}\|h\|^3(1+\|y\|/\sqrt r)^{2p+3}$.
Taylor's formula to order two cancels the matching means and
covariances.  Independence of the omitted block and the partial sum,
the preceding norm bounds, and
$\|g_p\|_{L^q}\ll\sqrt q\,\beta_p$ for its Gaussian replacement
bound each remainder by $e^{Cr}\beta_p^3$.
For example the expansion of the power in the derivative reduces to
$r^{-j/2}(j+3)^{(j+3)/2}\le C^j(Cr)^{3/2}$ for $j=O(r)$;
the polynomial factor is absorbed in $e^{Cr}$.
Sum over the finite blocks.  The even power makes $\mathcal Q$
nonnegative, and $A_0-\|y\|^2\ge A_0-1>0$ on the unit ball.
\end{proof}

Put $U=H^{1/4}$ and choose
\begin{equation}\label{uncond:cutoffs}
 u=\begin{cases}\lfloor\sqrt H\rfloor,&\mathcal F(X),\\
                 \lfloor H^{1/8}\rfloor,&\mathcal D_X,H_k,
 \end{cases}
 \qquad d={H^8e^{2u}\over L},\qquad \Delta={AU^2\over L}.
\end{equation}
Here $A$ will be a sufficiently large fixed constant.  The bridge is
$[1/2+\Delta,1/2+e^5d]$.

\begin{proposition}\label{uncond:bridge}
For this choice of $A$ the multiplicity count on the bridge is
$o_{\mathbb P}(H)$ in all three families.
\end{proposition}
\begin{proof}
Cover its logarithmic image by half-step cells, with centres $t_j$ and
$\delta_j=e^{-t_j}$.  Extend the endpoint centres by at most $1/2$.
The number of cells is $n=O(u+\log H)$ and, writing $S_j=\delta_jL$,
\begin{equation}\label{uncond:bridgerange}
 e^{-1/2}AU^2\le S_j\le e^{11/2}H^8e^{2u}.
\end{equation}
The required heights are $T_*=3\delta_j$.  In the rational and
Hecke families these are $o(L^{-5/6})$, because
$\delta_jL^{5/6}\le\exp(-H/6+O(u+\log H))$.
Thus every detector is used within its actual height range.

First use $\ell_j=L/\sqrt{S_j}$ to control large maxima.
The detector errors are bounded respectively by
\[
 CH^{20}(1+3\sqrt{S_j})e^{-c\sqrt{S_j}}+Ce^{-4H},\quad
 C(S_j+\sqrt{S_j})e^{-c\sqrt{S_j}}+CX^{-c_0},\quad
 C(S_j+\sqrt{S_j})e^{-c\sqrt{S_j}}.
\]
Their sum over the cells is $o(1)$.  The normalized approximation
error has every fixed restricted $L^q$ norm at most
$C_qS_je^{-c\sqrt{S_j}}$, by \eqref{uncond:anchormoment}.
Cauchy's formula on fixed disks and the polynomial moment bounds
therefore show that the sum of the positive logarithms of the large
disk maxima has expectation $O(n)=o(H)$.

The small disk maximum requires a longer polynomial.  Choose
$r=\lfloor\epsilon U\rfloor$, with fixed
$\epsilon\log64<1/4$, put
$v_j=r+\log(2+S_j)$, and take
\begin{equation}\label{uncond:bridgecoefficientcutoff}
 \ell'_j=C_yv_j/\delta_j.
\end{equation}
The ratio $L/\ell'_j=S_j/(C_yv_j)$ tends to infinity uniformly and is
$\gg U$ after $A$ is chosen.  More precisely,
\[
 \sup_j{\log H+\log S_j\over S_j/(C_yv_j)}\longrightarrow0.
\]
This follows from the monotonicity of $S/(r+\log(2+S))$ for large
$S$ and \eqref{uncond:bridgerange}.  It is needed in the rational
case, where $\log S_j$ is not $o(r)$.  The detector errors for
\eqref{uncond:bridgecoefficientcutoff}, including the $H^{20}$ factor,
again sum to $o(1)$.

Use the Cayley map $a(z)=\delta_j(1+z)/(1-z)$ and define
\[
 \mathcal H_D(z)={\delta_j\over(1-z)^2}
                   \mathcal L_D(1/2+a(z)),\qquad
 Z_k={2\over\sqrt{k+1}}[z^k]\mathcal H_D(z),\quad0\le k<r.
\]
The map is related to logarithmic time by
$\mathcal H_D(z)=G_D(t_j-\log((1+z)/(1-z)))/(1-z^2)$.
On $|z|\le1/64$ the time displacement is at most
$\log(65/63)<1/8$.  If the maximum $m_j$ of $|G_D|$ on the disk of
radius $1/8$ is at most $e^{-U}$, Cauchy's estimate gives
$\|Z\|\le C\sqrt r\,64^re^{-U}<1/4$.

Replace $\mathcal L_D$ by the polynomial with cutoff $\ell'_j$ to
obtain $Y_D$.  On $|z|\le1/2$, $\Re a(z)\ge\delta_j/3$ and
$|\Im a(z)|\le3\delta_j$.  Cover the anchor height segment by
$O(v_j)$ polynomial disks of radius comparable to $1/\ell'_j$.
Equation \eqref{uncond:anchormoment} and Cauchy's formula give
\[
 \E\sup_{|t|\le3\delta_j}|P(1/2+a_0+it)|^2
                           \ll C_yv_j^2(\ell'_j)^2.
\]
For fixed large $b_0$, Markov shows that
$\delta_j\sup|P|>e^{b_0v_j}$ has probability at most
$Cv_j^4e^{-2b_0v_j}\le e^{-b_0v_j}$.
Choose $C_y$ after $b_0$.  The normalized analytic error is then at
most $Ce^{-C_yv_j/6}(e^{b_0v_j}+S_j)\le e^{-30v_j}$
(the denominator $6$ allows the starred kernel).
Another Cauchy estimate, costing $C\sqrt r\,2^r$, gives
$\|Z-Y_D\|<1/4$.  Thus a small actual disk maximum implies
$\|Y_D\|\le1$ outside the stated exceptional set.

We verify the model-vector hypotheses instead of assuming independent
Taylor coefficients.  Expansion of \eqref{uncond:modelparameters}
under the Cayley map gives
\begin{equation}\label{uncond:cayleycov}
 \E Y_k={2\mu\,\mathbf1_{2\mid k}\over\sqrt{k+1}}+O(\delta_j2^k),
 \qquad \operatorname{Cov}(Y_k,Y_l)
           =\mathbf1_{k=l}+O(\delta_j^2 2^{k+l}).
\end{equation}
The squared polynomial-tail contribution is
$O(r4^re^{-\delta_j\ell'_j/6})$.  Also
$\delta_j^2r4^r\to0$ uniformly.  Hence
$\frac12I\le\Sigma\le2I$ and $\|\mu_Y\|^2\le Cr$.
For a ternary prime block write
$\xi_p=a_pX_p+b_p(X_p^2-\theta_p)$.
Odd and even parts are uncorrelated, $\theta_p\ge2/3$ in the rational
case and $\theta_p\ge3/4$ for active ideals.  Thus
$\sum a_pa_p^{\mathsf T}\ll I$, while the higher-power estimate gives
$\sum\|b_p\|^2=o(1)$.  Moreover
$\max\|\xi_p\|\le\delta_je^{Cr}=o(1)$ and
$\sum\|\xi_p\|^3\le\delta_j^3e^{Cr}$.
Lemma~\ref{random:finite-block-test} applies.

For the weight model write instead
$\xi_p=a_pX_p+\eta_p(X_p)$, with $\eta_p$ the centred higher powers.
Cauchy's coefficient estimate on $|z|=1/2$ gives
\[
 \|\eta_p\|_\infty\le b_p=C\delta_j\sqrt r\,2^r
                      (\log p)p^{-1-2\delta_j/3},\qquad
 \|a_p\|\le C\delta_j\sqrt r\,2^r
                      (\log p)p^{-1/2-\delta_j/3}.
\]
Here $\sum b_p^2=o(1)$.  The $L^2$ triangle inequality, used separately
at each prime, implies
\[
 \sum_p\E X_p^2(h\cdot a_p)^2
       \le2\operatorname{Var}(h\cdot Y)+2\sum_p\E|h\cdot\eta_p|^2
       \ll\|h\|^2.
\]
Since $\E X_p^2\ge1$, the linear Gram matrix is bounded.
The directional range is at most
$4|h\cdot a_p|+2\|h\|b_p$, proving the hypothesis of
Lemma~\ref{uncond:rangeblock}.  The block envelopes have
$\sum\beta_p^3\le\delta_j^3e^{Cr}$ and maximum $o(1)$.
Correlation between $X_p$ and its higher powers has not been discarded.

It follows in every family that
$\E\mathcal Q(Y_E)\le e^{-cr}+\delta_j^3e^{Cr}$.
The polynomial $\mathcal Q$ has degree $4m$, not $2m$.
The norm of each coefficient coordinate is bounded by
$C2^r\exp(C_N\ell'_j)$ with $C_N=9/2,8,7$ respectively.
Consequently its arithmetic norm has logarithm at most
\begin{equation}\label{uncond:bridgebudget}
 4C_Nm\ell'_j+O(mr+m\log r+m).
\end{equation}
Choose constants in this order: the arithmetic exponent $\kappa$,
then $\epsilon$, then the small $\epsilon_0$ in the polynomial test,
then $b_0$, then $C_y$, and finally $A$.  Indeed,
\[
 {m\ell'_j\over L}\ll {r(r+\log(2+S_j))\over S_j}
                           \ll {\epsilon^2\over A}+o(1).
\]
Increasing $A$ makes the leading term in
\eqref{uncond:bridgebudget} smaller than $\kappa L/4$, and its
remaining terms are $o(L)$.  The arithmetic error is therefore at
most $X^{-\kappa/2}$ (or $k^{-\kappa/2}$).
This proves, for every cell, the small-maximum probability bound
$Ce^{-cU}+e^{-H}+X^{-\kappa/2}$, including the analytic exceptions
already summed.  Its sum over $n$ tends to zero.

On the retained set all depths $\log^+(1/m_j)$ are at most $U$.
Their sum is at most $nU=o(H)$: in the rational case this is
$O(H^{3/4}+H^{1/4}\log H)$, and in the other cases it is smaller.
The large-log sum has expectation $O(n)$, as proved at the start.
The shifted Jensen inequality \eqref{random:shifted-jensen} on each
cell now proves the assertion by Markov.  The approximation supplies
zero-freeness of $L$ on the surrounding complex disks, so the zeros
and multiplicities of $G_D$ there are exactly those of $L'_D$.
\end{proof}

\subsection{The bulk count with retained local moments}\label{uncond:bulksub}
We provide the transfer and counting argument on the unconditional
good sets just constructed.  In particular an approximation under GRH
is not being used for this step.

Let $d,u$ be as in \eqref{uncond:cutoffs}, and set
\begin{equation}\label{uncond:bulkparameters}
 b_H=-\log d=H-8\log H-2u,\qquad
 \ell_B={C_yH\over d}={C_yL\over H^7e^{2u}},\qquad a_H=H^{1/4}.
\end{equation}
Consider the disks $|w-t|\le.9$ about half-step centres.
For $a=e^{-w}$, $\Re a\ge c_+e^{-t}$ with
$c_+=e^{-.9}\cos(.9)>0$, and $|a|<3/2$ for $t\ge\log2$.
The rational coarse detector, with $T_*=1$, and the weight detector
therefore give one common zero-free event on all disks with centres
$\log2\le t\le b_H$.  For the Hecke family take first
$t\ge t_0=\log(16e^{.9}/\tau)$ and use the starred detector with
$T_*=\tau/4$.  In all cases
\[
 {L\over\ell_B}={H^7e^{2u}\over C_y},\qquad
 {L/\ell_B\over H}\longrightarrow\infty.
\]
This pays any fixed power of $L$ in the detector, including the
$L^5$ factor in \eqref{uncond:kappbad} at fixed height.

The anchor line segment is covered by $O(\ell_B+1)$ disks of radius
$1/(2\ell_B)$ and slightly larger disks of radius $1/\ell_B$.
Equation \eqref{uncond:anchormoment}, finite-moment transfer, and
Cauchy's formula show that
\[
 \mathbb P\left(\sup_{|t|\le T_*}
            |P(1/2+a_0+it)|>Le^{4H}\right)\ll e^{-7H}.
\]
Indeed the second moment costs $O((\ell_B+1)\ell_B^2)$ and division
by $L^2e^{8H}$ gives the assertion since $\ell_B\le L$.
For each prescribed fixed $E>0$, choose $C_y$ sufficiently large.
Lemma~\ref{uncond:approximation} then gives, on this common event,
\begin{equation}\label{uncond:commonapp}
 \sup_{t,w}|G_D(w)-e^{-w}P(1/2+e^{-w})|\le e^{-EH}.
\end{equation}
In the starred case the exponent in the kernel is halved, which is
allowed in the choice of $C_y$.  The squared random tail is
$O(e^{-c\Re(a)\ell_B})$; its $L^2$ norm has half this exponent,
again paid by the same choice.  For every fixed $q$ the normalized
actual polynomial moments are bounded, since
$q\ell_B=o(L)$.  Applying Cauchy's formula to each good path and
then taking expectations bounds all fixed moments of maxima and
fixed derivatives on the smaller disks.  These are restricted moments
with the original denominator.

In the Hecke family the fixed interval $[\log2,t_0+2]$ is treated
without using a shrinking-height detector.  Let $a_*>0$ be a lower
bound for $\Re(e^{-w})$ on its disks, and take $\alpha=a_*/2$ in
\eqref{uncond:kfar}.  Outside probability $O(X^{-c})$, zeros with
$\beta\ge\alpha$ have ordinate larger than $Y=X^{\theta_\alpha}$.
Use the exact starred identity with $\ell=C_yH$.  Zeros with
$\beta<\alpha$ contribute at most
$C\ell^{-2}Le^{-a_*\ell/4}$, by \eqref{uncond:unitzeros} and the
negative-real kernel bound.  The others contribute at most
$C\ell^{-2}e^{7\ell/4}Y^{-2}\log(QY)=O(X^{-c})$.
Thus \eqref{uncond:commonapp} and its moment consequences hold on
these finitely many disks as well, with constants depending on $t_0$.

We next control the lower tails of their small-disk maxima.  Write
$m_j=\max_{|w-t_j|\le1/8}|G_D(w)|$ and
$v_j=\log^+(1/m_j)$.  A convenient nonnegative majorant is
\[
 g_n(x)=\exp(1-e^{2n}x^2/4),
 \qquad \mathbf1_{\{|x|\le e^{-n}\}}\le g_n(x).
\]
Its Fourier transform has bounded normalized $L^1$ norm, and its tail
outside $|v|\le C_E\sqrt H e^n$ is $O(e^{-EH})$.
For the two quadratic models \eqref{uncond:ternarynegative} gives
$\E g_n(G_E(t))\ll e^{-a_0n}$.  Use
$m=\lceil H^4e^{2u}\rceil$ in \eqref{uncond:cfbudget}, for every
$n\le u$.  Uniformly over the disks,
\begin{equation}\label{uncond:depthbudget}
 {|v|\over\sqrt m}=O(H^{-3/2}),\qquad
 {m\ell_B\over L}=O(H^{-3}),\qquad m(u+\log H)=o(L).
\end{equation}
Thus the finite Taylor error and the arithmetic norm error are smaller
than every fixed negative power of $e^H$.
The Lipschitz cost $O(e^n)$ in \eqref{uncond:commonapp} and in the
random tail is also absorbed.  Positivity permits us to drop the
good-set indicator when bounding the polynomial majorant, giving
\begin{equation}\label{uncond:depthtail}
 \mathbb P({\rm good},v_j\ge n)
                       \ll e^{-a_0n}+O(e^{-EH}),\qquad 1\le n\le u.
\end{equation}
For the finitely many Hecke front disks, the same calculation uses
$m\ell/L=O(H^5e^{2u-H})\to0$.
Retain only samples with all these depths below $u$.
The discarded probability is $O(He^{-a_0u})+o(1)=o(1)$.
Summing the truncated tails in \eqref{uncond:depthtail} gives uniformly
bounded restricted fourth moments of $v_j$.
The shifted Jensen inequality, the positive maximum moments, and
Cauchy's formula therefore give
\begin{equation}\label{uncond:retainedmoments}
 \E[\mathbf1_{\rm retained}N_j^4]\ll1,\qquad
 \E[\mathbf1_{\rm retained}\sup_{[t_j-1/4,t_j+1/4]}|G_D''|^8]\ll1,
\end{equation}
where $N_j$ is the multiplicity count on the half-cell.  In particular
the fixed Hecke front interval has count $O_{\mathbb P}(1)$.

The weight model requires a separate early interval because the first
bound in \eqref{uncond:weightsmall} grows with $t$.  On
$[\log2,a_H+2]$ use
$d_F=e^{-a_H-3}$, $\ell_F=C_yH/d_F$, and cap $v_F=4a_H$.
Use $m=\lceil H^4e^{2v_F}\rceil$ for its depth tests.
Then $m\ell_F/L=O(H^5e^{9a_H+3-H})\to0$, and the other two
Taylor budgets are as in \eqref{uncond:depthbudget}.
The first estimate in \eqref{uncond:weightsmall} gives
\[
 \mathbb P({\rm good},v_j\ge n)\ll\min(1,e^{t_j-n})+e^{-EH}.
\]
The union of the early cap failures is
$O(a_He^{-3a_H+3})+o(1)$, and the restricted expected depth is
$O(1+t_j)$.  Jensen summed over the early cells gives expected count
$O(a_H^2)=O(H^{1/2})=o(H)$.
On the late interval $[a_H-2,b_H-2]$ use $\ell_B$ and cap $u$.
The second estimate in \eqref{uncond:weightsmall} gives instead
$\mathbb P({\rm good},v_j\ge n)
 \ll e^{-n}+e^{-t_j/4}+e^{-EH}$.
Its union of cap failures is
$O(H(e^{-u}+e^{-a_H/4}+e^{-EH}))=o(1)$, and its restricted fourth
depth moment is bounded by $C+Cu^4(e^{-a_H/4}+e^{-EH})=O(1)$.
Thus \eqref{uncond:retainedmoments} holds on the late interval also
in the weight family.  No uniform negative moment for the weight
model has been assumed.

\begin{proposition}\label{uncond:bulk}
For each family and each fixed $\eta>0$, outside a proportion $o_\eta(1)$,
both the distinct and the multiplicity counts on
$[1/2+e^2d,1]$ are between $(c_*-\eta)H$ and $(c_*+\eta)H$.
\end{proposition}
\begin{proof}
Work on the retained set just constructed, putting the real process
equal to $1$ on its complement whenever a bounded sign test is used.
Its exceptional probability tends to zero.  The counts on the time
interval before $a_H$ are $o_{\mathbb P}(H)$: for the quadratic cases
this follows from \eqref{uncond:retainedmoments} and $O(a_H)$ cells;
for weight it was proved separately above.

For at most four time points in $[a_H,b_H-2]$, Taylor transfer with
$m=\lceil H^4\rceil$ and Fourier cutoff $H$, followed by fixed smooth
Fourier approximation, gives uniform convergence of bounded smooth
tests to the Gaussian process
\[
 \mathcal G(t)=\mu+\tfrac12 g(t),\qquad
 \E g(t)g(s)=\operatorname{sech}^2((t-s)/2).
\]
The budgets are $H/\sqrt m=H^{-1}$ and
$m\ell_B/L=O(H^{-3}e^{-2u})$.  The model Gaussian comparison is
uniform since the smallest time tends to infinity.  Repeated and
arbitrarily close points are allowed: no inverse covariance matrix
enters the smooth comparison.  To pass to signs, truncate values at
height $K$, costing $O(K^{-2})$, and smooth the sign at width
$\varepsilon$, costing $O(\varepsilon)+o(1)$ by the Gaussian
marginal density.  Let $X$ or $k$ tend to infinity first, then
$K\to\infty$ and $\varepsilon\to0$.  Thus two-point and four-point
strict-sign tests converge uniformly.

Fix a small mesh $h>0$.  Choose a deterministic offset, depending
on the finite arithmetic family if necessary, so that no retained
function vanishes at an internal mesh point.  This is possible because
there are finitely many functions and each has only finitely many
zeros on the compact interval.  Let $S_h$ count crossing cells.
The two-point convergence and stationarity give
\begin{equation}\label{uncond:signmean}
 {\E S_h\over H}\longrightarrow {p(h)\over h},\qquad
 p(h)=\mathbb P(\mathcal G(0)\mathcal G(h)<0).
\end{equation}
For pairs of cells separated by at most $R$ there are only
$O_h(H(R+1))$ pairs.  For the others the off-diagonal Gaussian
covariance block is $O(e^{-R})$.  Interpolate this block for smoothed
sign tests.  Gaussian integration by parts bounds the difference
from the product of expectations by
$O(\varepsilon^{-2}e^{-R})$; the four marginal smoothing strips cost
$O(\varepsilon)$.  With $\varepsilon=e^{-R/3}$ the total is
$O(e^{-R/3})$.  The uniform four-point arithmetic convergence now
implies
\[
 \limsup_{X\to\infty}\operatorname{Var}(S_h/H)\ll_h e^{-R/3}.
\]
Let $R\to\infty$.  The same statement holds with $k$ as the family
parameter.  Therefore $S_h/H-p(h)/h\to0$ in probability.

It remains to recover all multiplicities from mesh signs.
If a cell of length $h$ contains at least two zeros counted with
multiplicity, Rolle's theorem, including a repeated zero, gives
\[
 |G_D(t_{\mathrm{left}})|\le h^2\sup_I|G_D''|.
\]
Set $K=h^{-1/4}$.  One-point transfer and the second bound in
\eqref{uncond:retainedmoments} imply
\[
 \mathbb P({\rm retained},N_I\ge2)
                  \ll h^{7/4}+h^2+o(1).
\]
H\"older and the first bound in \eqref{uncond:retainedmoments} give
$\E[\mathbf1_{\rm retained}N_I\mathbf1_{N_I\ge2}]
 \ll h^{21/16}+o(1)$, uniformly over cells.
Summing $O(H/h)$ cells bounds the expected multiplicity excess by
$CHh^{5/16}+o(H)$.  Cells meeting the two ends cost $O_{\mathbb P}(1)$
by the same local moments.  A cell with one simple zero has a strict
sign change, while all failures of this correspondence are bounded
by the preceding excess.  Hence the distinct and multiplicity counts,
divided by $H$, differ from $S_h/H$ by a quantity with expectation
at most $Ch^{5/16}+o(1)$ on the retained set.

Finally the Gaussian calculation
\eqref{random:crossing-constant}, with the parameters of
\eqref{uncond:modelparameters}, gives
$p(h)=c_*h+O(h^3)$.  The sign change $\mu=1/2$ to $-1/2$ does not
alter this probability.  Choose $h$ sufficiently small for the
prescribed $\eta$, then let the arithmetic parameter tend to infinity.
This proves the proposition.  The interval ends at $b_H-2$ in time,
which is exactly the physical lower offset $e^2d$.
\end{proof}

\subsection{Assembly and normalization}\label{uncond:assembly}
The three physical intervals
\[
 [1/2,1/2+\Delta],\qquad
 [1/2+\Delta,1/2+e^5d],\qquad
 [1/2+e^2d,1]
\]
cover $[1/2,1]$, with overlap between the bridge and bulk.
Propositions~\ref{uncond:centralnegligible} and \ref{uncond:bridge}
make the first two multiplicity counts $o_{\mathbb P}(H)$, while
Proposition~\ref{uncond:bulk} gives both bulk counts
$c_*H+o_{\mathbb P}(H)$.  An upper bound uses the sum of these three
counts; a lower bound uses just the bulk.  Thus on the full closed
interval
\[
 R^{\rm dist}(L')=c_*H+o_{\mathbb P}(H),\qquad
 R^{\rm mult}(L')=c_*H+o_{\mathbb P}(H).
\]
The deterministic multiplicity/sign inequality
of Lemma~\ref{analytic:sign-sandwich} is
\[
 2R^{\rm dist}(L')-R^{\rm mult}(L')-2
                  \le S^-(L')\le R^{\rm dist}(L').
\]
The subtraction of two allows for the closed endpoints, and gives
the same asymptotic for strict changes of sign on the open interval.

For the rational family discard $|D|\le\sqrt X$, which is a proportion
$O(X^{-1/2})$ by \eqref{uncond:qsize}.  On the remaining family,
$H-\log2\le\log\log|D|\le H$.  Given the requested tolerance,
use a smaller fixed tolerance in the $H$-normalized statement; the
bounded difference is then absorbed for all sufficiently large $X$.
This proves Theorem~\ref{uncond:quadratic} with the full cumulative
denominator, not a conditional dyadic denominator.
For the Gaussian family $128X<Q_d\le256X$, so
$\log\log Q_d=H+O(1/L)$ and
$|\mathcal D_X|\asymp X$.  The exact two-label fibers proved after
\eqref{uncond:kcompletion} preserve every probability, proving
Theorem~\ref{uncond:gaussian} also for distinct characters.
The cumulative cutoff follows by discarding $\mathrm N d\le2^{-J}Y$,
summing over the remaining $J$ dyadic blocks, and then letting
$Y\to\infty$ followed by $J\to\infty$.
For the weight family $L=\log k$, so
$\log\log(k^2)=H+\log2$.  Its arithmetic and density inputs were
unweighted throughout.  Its gamma factor was
$(2\pi)^{-s}\Gamma(s+(k-1)/2)$ and its root number was $i^k$;
the central argument retained the arbitrary central multiplicity for
either sign.  This proves Theorem~\ref{uncond:weight} along each even
residue class modulo four, and hence along all even weights.

\section{Three arithmetic families under GRH}\label{families:section}

We verify the arithmetic and analytic hypotheses of the preceding transfer
results for three real families.  All averages in this section are counting
averages.  In particular, no harmonic weight, automorphism weight, or choice
of one member of a conjugate pair is implicit.  We subsequently treat complex
cubic characters separately; their real zeros are not sign changes of a
real-valued process.

For a real $L$-function put
\[
 A_F(p^j)=\text{the coefficient of }(\log p)p^{-js}
       \text{ in }-L_F'/L_F(s),\qquad
 G_F(t)=e^{-t}\frac{-L_F'}{L_F}(1/2+e^{-t}).
\]
A word $W=\prod_{i=1}^r A_F(p_i^{j_i})$ has length $r$ and
support cost $n(W)=\prod_i p_i^{j_i}$.  Factors at the same prime retain
their dependence.  We use independent copies of the entire local block at
different primes.  The estimates proved below have the form
\begin{equation}\label{families:word-condition}
 |\E_{\mathcal F(Y)}W-\E W_E|
       \le C Y^{-\kappa}C_0^r n(W)^A.
\end{equation}
For a formal polynomial $P=\sum_W c_WW$, the norm
\begin{equation}\label{families:word-norm}
 \|P\|_* =\sum_W |c_W|C_0^{|W|}n(W)^A
\end{equation}
is submultiplicative, and the error in its arithmetic mean is at most
$CY^{-\kappa}\|P\|_*$.  Formal words, rather than their possibly
nonunique representations as functions, suffice for this assertion.
These are the inputs of Lemmas~\ref{transfer:word-orthogonality}
and~\ref{transfer:polynomial-moments} and
Proposition~\ref{transfer:characteristic-functions}.

The local parameters needed for the limiting real process are as follows.
Here $Y$ is the size parameter in the second column, $Q_F$ is the analytic
conductor, and $g$ denotes the centered stationary Gaussian process with
covariance $\sech^2((t-s)/2)$.
\begin{center}
\begin{tabular}{lllll}
\toprule
Family & parameter & $Q_F$ & limiting $G_F$ & $(\kappa,A)$\\
\midrule
Fixed modular quadratic twists & $|D|\asymp Y$ & $\asymp_f D^2$
 & $-1/2+g/2$ & $(1/2,1)$\\
Non-Galois cubic fields & $|D_K|\asymp Y$ & $|D_K|$
 & $1/2+g/2$ & $(1/6,1)$\\
Cyclic cubic augmentation & $q_K\asymp Y$ & $q_K^2$
 & $g/\sqrt2$ & $(1/4,2)$\\
\bottomrule
\end{tabular}
\end{center}
The last exponent is expressed in the conductor parameter $Y$; in the
discriminant parameter $Y^2$ it is $1/8$.

\subsection{Fixed modular forms and all quadratic discriminants}
Let $f$ be a normalized primitive holomorphic newform of even weight
$k\ge2$, level $N$, and trivial nebentypus.  Write
\[
 f(z)=\sum_{n\ge1}\lambda_f(n)n^{(k-1)/2}e^{2\pi inz}.
\]
The coefficients are real.  No non-CM hypothesis is imposed.  At $p\nmid N$
write $\alpha_p+\beta_p=\lambda_f(p)$ and $\alpha_p\beta_p=1$.
Deligne's theorem \cite[Th\'eor\`eme~8.2]{Deligne1974} gives
$|\alpha_p|=|\beta_p|=1$.  Hence the logarithmic-derivative coefficients are
\begin{equation}\label{families:modular-coefficients}
 b_f(p^j)=\alpha_p^j+\beta_p^j,\qquad
 b_f(p)=\lambda_f(p),\qquad b_f(p^2)=\lambda_f(p)^2-2.
\end{equation}
The last expression is not the Hecke coefficient $\lambda_f(p^2)$.
At primes dividing $N$, the local factor is
$(1-\lambda_f(p)p^{-s})^{-1}$, where
\begin{equation}\label{families:modular-bad}
 \lambda_f(p)=0\ (p^2\mid N),\qquad
 |\lambda_f(p)|=p^{-1/2}\ (p\Vert N),
\end{equation}
by \cite[Theorem~3]{AtkinLehner1970}.  Thus all the finitely many bad-prime
blocks and their derivatives are bounded on a fixed neighborhood of the
real interval $[1/2,1]$.

\begin{lemma}[Quadratic averages in a fixed progression]
\label{families:quadratic-orth}
Fix $M$ divisible by $8N$, a unit class $a\pmod M$ with $a\equiv1\pmod4$,
and a sign $\eta\in\{1,-1\}$.  Let $\mathcal D(Y)$ consist of fundamental
discriminants satisfying $Y<|D|\le2Y$, $\eta D>0$, and $D\equiv a\pmod M$.
For $p\nmid M$ let $X_p$ be independent, with
\[
 \Pbb(X_p=0)=\frac1{p+1},\qquad
 \Pbb(X_p=1)=\Pbb(X_p=-1)=\frac{p}{2(p+1)}.
\]
At $p\mid M$, set $X_p=\chi_D(p)$, the value fixed by the progression.
Then, uniformly for all positive integers $n$,
\begin{equation}\label{families:quadratic-orth-eq}
 \E_{D\in\mathcal D(Y)}\chi_D(n)
       =\E X(n)+O_M(Y^{-1/2}n),
 \qquad X(n)=\prod_pX_p^{v_p(n)}.
\end{equation}
Also $|\mathcal D(Y)|=c_MY+O_M(\sqrt Y)$, where
$c_M=M^{-1}\prod_{p\nmid M}(1-p^{-2})>0$.
\end{lemma}
\begin{proof}
Write $D=\eta d$, $d>0$, and use
$\mu^2(d)=\sum_{h^2\mid d}\mu(h)$.  Since the progression is a unit
class, only $(h,M)=1$ occur.  Summing $h^{-2}$ proves the count, with an
$O_M(\sqrt Y)$ error.  The part of $n$ supported on $M$ contributes a
fixed factor.  Denote the remaining part by $n_0$.

If $n_0$ is not a square, the Jacobi character $(\cdot/n_0)$ is
nonprincipal modulo $n_0$.  For $(h,n_0)=1$, its sum on the progression
$h^2r\equiv\eta a\pmod M$ vanishes on each complete block of $n_0$
terms; the remainder is $O(n_0)$.  For $(h,n_0)>1$ the character is zero.
Summing $h\le\sqrt{2Y}$ gives $O_M(n_0\sqrt Y)$, while the random mean
is zero.

If $n_0$ is a square, the character equals
$\mathbf1_{(d,n_0)=1}$.  For each $h$ coprime to $Mn_0$, inclusion and
exclusion in $r$ gives the main term
\[
 \frac{Y}{Mh^2}\prod_{p\mid n_0}(1-p^{-1})
\]
and an error $O(2^{\omega(n_0)})$.  Summing $h$ and extending the
absolutely convergent main-term sum gives, after division by $c_MY$,
\[
 \prod_{p\mid n_0}\frac{1-p^{-1}}{1-p^{-2}}
       =\prod_{p\mid n_0}\frac p{p+1}.
\]
The error is $O_M(Y^{-1/2}2^{\omega(n_0)})$, which is bounded by the
error in \eqref{families:quadratic-orth-eq}.  The signs introduced by
$D=\eta d$ are fixed and are $1$ in the square case.
\end{proof}

For $(D,N)=1$, the primitive twist has conductor $Q_D=ND^2$ and
completion
\begin{equation}\label{families:modular-fe}
 \begin{aligned}
 \Lambda_D(s)&=\left(\frac{\sqrt{Q_D}}{2\pi}\right)^s
       \Gamma(s+(k-1)/2)L(s,f\otimes\chi_D),\\
 \Lambda_D(s)&=\epsilon_f\chi_D(-N)\Lambda_D(1-s).
 \end{aligned}
\end{equation}
These are entire functions of order one, with the usual fixed-degree
polynomial growth in vertical strips.  Both root-number signs are allowed;
a forced central zero is dealt with by the central zero estimate, and is
not removed from the family.  The primitive twisting statements used here
are \cite[\S3]{AtkinLi1978}; see also the normalization in
\cite[pp.~1--2]{Petrow2013}.

\begin{lemma}[The modular local process]\label{families:modular-local}
The model of Lemma~\ref{families:quadratic-orth} satisfies, with $a=e^{-t}$,
\begin{align}
 \E G_E(t)&=-\tfrac12+O_{f,M}(a),\label{families:modular-mean}\\
 \Cov(G_E(-\log a),G_E(-\log b))
       &=\frac{ab}{(a+b)^2}+O_{f,M}(ab).\label{families:modular-cov}
\end{align}
The estimates extend to fixed closed subsectors of $\Re a>0$ in their
analytic form.  Normalized local analytic moments of every fixed order
are bounded, with constants allowed to depend on the fixed modulus $M$.
For $p\nmid M$, the full local blocks have a two-atom difference sufficient
for the uniform small-value estimate of
Lemma~\ref{random:uniform-density}.
\end{lemma}
\begin{proof}
The Rankin--Selberg prime number theorem of
\cite[Theorem~2.3]{LiuYe2007}, applied to the self-contragredient
representation of $f$, gives
\[
 \sum_{n\le x}\Lambda(n)|a_f(n)|^2
      =x+O_f(xe^{-c_f\sqrt{\log x}}).
\]
Deligne's bound removes the good prime powers of exponent at least two
with error $O(\sqrt x\log^2x)$; \eqref{families:modular-bad} handles the
finitely many remaining primes.  Consequently
\begin{equation}\label{families:modular-pnt}
 \sum_{\substack{p\le x\\p\nmid N}}\lambda_f(p)^2\log p
       =x+O_f(xe^{-c_f\sqrt{\log x}}).
\end{equation}
This argument includes CM forms.  Partial summation, and the ordinary
prime number theorem, now give
\[
 \sum_p\lambda_f(p)^2\log p\,p^{-1-z}=z^{-1}+O_f(1),\qquad
 \sum_p\lambda_f(p)^2(\log p)^2p^{-1-z}=z^{-2}+O_f(1).
\]
The second formula follows either by differentiating the convergent
remainder integral or by a second partial summation; both are uniform in
a fixed closed subsector of $\Re z>0$.

For $p\nmid M$, odd moments of $X_p$ vanish and each positive even moment is
$p/(p+1)$.  The finitely many fixed blocks at $p\mid M$ contribute
$O_{f,M}(a)$ to the normalized mean and zero to the covariance.
The $j=2$ terms outside $M$, by
\eqref{families:modular-coefficients}, therefore have mean
$-1/(2a)+O_{f,M}(1)$ before multiplication by $a$.  The terms $j\ge4$
have bounded total mean.  The centered terms with $j\ge2$ have bounded
$L^2$ norm before multiplication by $a$: their individual bounds are
$O_f((\log p)/p)$, whose squares are summable.  The $j=1$ terms and
\eqref{families:modular-pnt} give
\eqref{families:modular-cov}; covariance cross terms are summable as
well.  The bounded independent prime blocks give the fixed-order moment
bounds by the exponential-moment inequality, followed by Cauchy's
formula on a slightly larger sectorial disc.

For clarity, the atom calculation concerns the full block, not just its
first term.  Put $u=p^{-1/2-a}$ and
\[
 B_p(x)=(\log p)\frac{\lambda_f(p)xu-2x^2u^2}
                         {1-\lambda_f(p)xu+x^2u^2}.
\]
Then
\begin{equation}\label{families:modular-atom-gap}
 B_p(1)-B_p(-1)
 =\frac{2\lambda_f(p)u(1-u^2)\log p}
              {(1+u^2)^2-\lambda_f(p)^2u^2}.
\end{equation}
The factor multiplying $\lambda_f(p)u\log p$ is bounded above and
below by positive absolute constants for $p\ge2$, $a>0$.
For $p\nmid M$, both atoms have probability bounded below.  Although $\lambda_f(p)$
can vanish, \eqref{families:modular-pnt} supplies the required weighted
prime mass on dyadic intervals.  It is thus unnecessary to impose a
pointwise lower bound on $|\lambda_f(p)|$ or to invoke Sato--Tate.
\end{proof}

Lemma~\ref{families:quadratic-orth} and $|b_f(p^j)|\le2$ give
\eqref{families:word-condition} with $(\kappa,A,C_0)=(1/2,1,2)$.
For a Selberg polynomial supported on $p^j\le e^{3\ell}$, the
norm \eqref{families:word-norm} is at most $e^{C_{f,M}(\ell+1)}$ throughout
the fixed region under consideration.  Its normalized $2m$th moment is
bounded by
\begin{equation}\label{families:polynomial-moment}
 (C_{f,M}\sqrt m)^{2m}+Y^{-1/2}\exp(C_{f,M}m(\ell+1)).
\end{equation}
Indeed, the random estimate follows from independent bounded prime
blocks, and expansion of the finite power followed by
\eqref{families:word-condition} proves the arithmetic estimate.  This
also proves the required weighted-polynomial input when the number of
primes grows; there is no fixed-cylinder restriction.

\begin{proposition}[All discriminants and coefficientwise twists]
\label{families:modular-full}
The preceding inputs apply to all signed fundamental discriminants,
with $L(s,f\otimes\chi_D)$ interpreted as the primitive twist and
$Q_D\asymp_f D^2$.  They also apply to the coefficientwise twist
\[
 L_D^{\rm coeff}(s)=\sum_{n\ge1}\lambda_f(n)\chi_D(n)n^{-s},
\]
using the conductor of its primitive representative as the reference
conductor.  The GRH assumption is imposed on the primitive twists.
\end{proposition}
\begin{proof}
Let $S$ consist of the primes dividing $2N$, and set
$p^*=(-1)^{(p-1)/2}p$ for odd $p$.  The prime-discriminant decomposition
is unique:
\[
 D=D_2\prod_{\substack{p\mid D\\p\ \text{odd}}}p^*,
       \qquad D_2\in\{1,-4,8,-8\}.
\]
Separate the factors supported on $S$, obtaining $D=D_Sd$ and
$\chi_D=\theta\chi_d$, where $\theta=\chi_{D_S}$ belongs to a fixed
finite set and $d$ is an odd fundamental discriminant prime to $S$.
Successive prime-primary twists in \cite[Theorem~3.2]{AtkinLi1978}
produce a fixed primitive form $f_\theta$ of the same weight and trivial
nebentypus, whose level $N_\theta$ is supported on $S$.  Uniqueness of
the primitive representative follows from
\cite[Theorem~4]{AtkinLehner1970}, since its Hecke eigenvalues away
from $S$ are $\lambda_f(p)\theta(p)$.  Twisting by $\chi_d$ is now
coprime twisting, so
\begin{equation}\label{families:modular-conductor-full}
 L(s,f\otimes\chi_D)=L(s,f_\theta\otimes\chi_d),\qquad
 Q_D=N_\theta d^2=\frac{N_\theta}{|D_S|^2}D^2.
\end{equation}
Partition the remaining $d$ into finitely many unit classes modulo a
multiple of $8\prod_{p\in S}p$ and their two signs, and apply the
preceding lemmas to $f_\theta$.  All constants remain fixed.  Possible
CM self-twists do not affect this argument: the discriminant labels,
which are the objects being averaged, have a unique decomposition.

The coefficientwise twist differs at only the common ramified primes:
\begin{equation}\label{families:depletion}
 L_D^{\rm coeff}(s)=L(s,f_\theta\otimes\chi_d)E_D(s),\qquad
 E_D(s)=\prod_{p\mid(D,N)}L_p(s,f_\theta\otimes\chi_d)^{-1}.
\end{equation}
This is also the depletion assertion of
\cite[Theorem~3.2]{AtkinLi1978}.  The local inverse factors have real
coefficients and all reciprocal roots of modulus at most one.  After a
further finite partition, $E_D$ ranges over a fixed finite set.  Its
zeros lie in $\Re s\le0$, and all derivatives of $E_D'/E_D$ are bounded
on a neighborhood of $[1/2,1]$.  Thus it adds $O_f(|a|)$, with the same
bound for fixed analytic derivatives, to the normalized process.
The Selberg approximation and its moments acquire only this bounded
term; the local limiting law and the bulk small-value and sign
comparison estimates are unchanged.  The local Jensen and central
estimates apply to the nonvanishing finite factor in exactly the same
way.  This proves the required stability, without asserting equality
of the two derivative zero counts or assigning a primitive functional
equation to $L_D^{\rm coeff}$; equivalently one can apply
Proposition~\ref{analytic:finite-euler} to each of the finite classes.
\end{proof}

\subsection{Non-Galois cubic fields}
Let $\mathcal F_\pm(Y)$ be the isomorphism classes of non-Galois cubic
fields $K$ with $Y<|D_K|\le2Y$ and prescribed discriminant sign.  The
standard two-dimensional Artin representation has
\begin{equation}\label{families:s3-analytic}
 L_K(s)=\frac{\zeta_K(s)}{\zeta(s)},\qquad Q_K=|D_K|.
\end{equation}
This Artin $L$-function is entire of order one unconditionally.  Its
completion has root number $+1$, with archimedean factor
$\GammaR(s)^2$ for $D_K>0$ and
$\GammaR(s)\GammaR(s+1)$ for $D_K<0$, where
$\GammaR(s)=\pi^{-s/2}\Gamma(s/2)$.
These facts and the local factors below are recorded in
\cite[Propositions~3.1--3.2 and (22)]{SST2026}.  GRH here concerns
$L_K$ itself; no auxiliary assumption on $\zeta$ is made.

Put $D_p=p^2+p+1$.  The five aggregate local types and their limiting
probabilities are
\begin{center}
\begin{tabular}{llll}
\toprule
Type & inverse Euler factor, $x=p^{-s}$ & $A(p^j)$ & probability\\
\midrule
$(111)$ & $(1-x)^2$ & $2$ & $p^2/(6D_p)$\\
$(12)$ & $1-x^2$ & $1+(-1)^j$ & $p^2/(2D_p)$\\
$(3)$ & $1+x+x^2$ & $3\mathbf1_{3\mid j}-1$ & $p^2/(3D_p)$\\
$(1^21)$ & $1-x$ & $1$ & $p/D_p$\\
$(1^3)$ & $1$ & $0$ & $1/D_p$\\
\bottomrule
\end{tabular}
\end{center}
The last two rows include all their local-algebra refinements, also at
$2$ and $3$.

\begin{lemma}[Uniform cubic-field word averages]\label{families:s3-orth}
For the independent five-state local model in the table,
\eqref{families:word-condition} holds on either $\mathcal F_\pm(Y)$
with $(\kappa,A,C_0)=(1/6,1,10)$.
\end{lemma}
\begin{proof}
Theorem~1.3 and Table~1 of \cite{BTT2023} count cubic fields with
finitely many local specifications.  In its notation the count up to
$Y$ is
\begin{equation}\label{families:btt-count}
 A_\pm Y\prod_{p\in S}C_p
  +B_\pm Y^{5/6}\prod_{p\in S}K_p
  +O_\delta\left(Y^{2/3+\delta}\prod_{p\in S}E_p\right),
\end{equation}
where
\[
 A_\pm=\frac{C_\pm}{12\zeta(3)},\quad C_+=1,\ C_-=3,
 \qquad
 B_\pm=\frac{4K_\pm\zeta(1/3)}{5\Gamma(2/3)^3\zeta(5/3)},
 \quad K_+=1,\ K_-=\sqrt3.
\]
For the five aggregate types, $C_p$ is the displayed probability,
the $K_p$ are nonnegative and sum to one, and $E_p\le p^{2/3}$.
We only use these aggregate types; the larger error for an arbitrary
single local algebra is not being suppressed.

Subtracting the formula at $2Y$ and $Y$ retains the secondary term,
with its factor $2^{5/6}-1$.  The positive-discriminant count can
include cyclic cubic fields.  They contribute $O(\sqrt Y\log(2Y))$:
their conductor is at most $\sqrt{2Y}$ and the number of cubic
characters of a given conductor is at most $2\tau(q)$.  Removing them
therefore gives the required non-Galois family.

If $F$ depends on the types at $S$, summing the $5^{|S|}$ cylinders
and using positivity of both main-term measures yields
\begin{align}\label{families:s3-cylinder}
 |\E_{\mathcal F_\pm(Y)}F-\E F_E|
 \ll_\delta\|F\|_\infty\bigl(&Y^{-1/6}
   +Y^{-1/3+\delta}5^{|S|}(\prod_{p\in S}p)^{2/3}\notag\\
   &+Y^{-1/2}\log(2Y)\bigr).
\end{align}
The secondary term costs $\|F\|_\infty$, not
$5^{|S|}\|F\|_\infty$, since the $K_p$ form probability measures.
For a word of length $r$, $\|F\|_\infty\le2^r$, $|S|\le r$, and
$\prod_{p\in S}p\le n(W)$.  Fixing $\delta=1/12$ in
\eqref{families:s3-cylinder} proves the claim.  In particular, the
secondary term prevents replacing $\kappa=1/6$ here by the exponent
suggested solely by the error in \eqref{families:btt-count}.
\end{proof}

\begin{lemma}[The cubic-field local process]\label{families:s3-local}
The five-state model has limiting normalized process $1/2+g/2$,
bounded analytic moments of every fixed order, and the uniform
small-value input required by the transfer theorem.
\end{lemma}
\begin{proof}
Directly from the table,
\begin{equation}\label{families:s3-local-moments}
 \E A(p)=\frac p{D_p},\qquad
 \E A(p)^2=\E A(p^2)=\frac{p^2+p}{D_p},\qquad
 \Var A(p)=1-\frac1{D_p}-\frac{p^2}{D_p^2}.
\end{equation}
More generally,
$\E A(p^j)=[p^2(\mathbf1_{2\mid j}+\mathbf1_{3\mid j})+p]/D_p$.
The first-prime mean is absolutely summable after multiplication by
$p^{-1/2-a}\log p$.  The prime-square mean is $1+O(p^{-2})$,
and hence produces drift $1/2$.  The first-prime variance is
$1+O(p^{-2})$, giving $ab/(a+b)^2+O(ab)$ for the normalized covariance.
All other mean and covariance terms are absolutely summable.  Bounded
local coefficients give the analytic moment estimates as in
Lemma~\ref{families:modular-local}.

The identity and transposition atoms have probabilities at least
$2/21$ and $2/7$, respectively.  Their full normalized block difference
is, for $u=p^{-1/2-a}$,
\begin{equation}\label{families:s3-gap}
 2a(\log p)\frac{u}{1-u^2}.
\end{equation}
It lies between $2a(\log p)u$ and $4a(\log p)u$.  This verifies the
two-atom hypothesis without a truncation of the local Euler factor.
Lemma~\ref{random:uniform-density} therefore applies.  In its
characteristic-function estimate a valid prime cutoff is
$P=(CT\log^2(2T))^{1/(1/2+a)}$, where $T=2+|\tau|$ and $\tau$
is the frequency of the normalized process.  Retaining this
$a$-dependence ensures uniformity near the end of the interval.
\end{proof}

The word norm of a Selberg polynomial is again $e^{C(\ell+1)}$;
Lemma~\ref{families:s3-orth} thus supplies all polynomial and
characteristic-function comparisons, including a growing set of primes.
The functional equation in \eqref{families:s3-analytic}, its fixed
gamma parameters, and GRH supply the hypotheses of
Lemma~\ref{analytic:selberg} and the central estimates.

\subsection{Oriented cubic characters: a uniform arithmetic lemma}
Let $\mathcal C(Y)$ be all primitive Dirichlet characters of exact
order three and conductor at most $Y$.  Both conjugates are included.
Let $\mathcal C_0(Y)$ be its subfamily with conductor prime to $3$, and
write $N,N_0$ for the two cardinalities.  Put $\omega=e^{2\pi i/3}$.

\begin{proposition}[Oriented cubic orthogonality]\label{families:cubic-orth}
Let $Z_p$ be independent and supported on $\{0,1,\omega,\omega^2\}$,
with
\begin{equation}\label{families:cubic-local-law}
 \begin{gathered}
 \Pbb(Z_p=0)=1-\theta_p,\qquad
 \Pbb(Z_p=\omega^j)=\theta_p/3\quad(0\le j\le2),\\
 \theta_p=\begin{cases}
 9/11,&p=3,\\
 p/(p+2),&p\equiv1\pmod3,\\
 1,&p\equiv2\pmod3.
 \end{cases}
 \end{gathered}
\end{equation}
Uniformly for every positive integer $n$,
\begin{equation}\label{families:cubic-single-orth}
 \frac1{N(Y)}\sum_{\chi\in\mathcal C(Y)}\chi(n)
  =\mathbf1_{n\text{ is a cube}}\prod_{p\mid n}\theta_p
       +O(Y^{-1/4}n).
\end{equation}
The same assertion holds for $Y<q_\chi\le2Y$.  A mixed word in
$\chi(p^j)$ and $\overline{\chi(p^j)}$, of support cost $n(W)$, has
error $O(Y^{-1/4}n(W)^2)$.
\end{proposition}
\begin{proof}
We give the noncube estimate directly, since a splitting-type count
alone does not determine oriented character values.  Let
$\mathcal O=\mathbb Z[\omega]$.  By
\cite[Lemma~2.1 and \S2.1]{BaierYoung2010}, characters in
$\mathcal C_0(Y)$ are parametrized by primary elements $c\equiv1\pmod3$
that are squarefree, have no rational prime divisor, and satisfy
$N(c)\le Y$; the character is $(\cdot/c)_3$.  The norm-one parameter
is to be removed.  The same source gives the finite-order Hecke
character
\[
 \psi_n((c))=(n/c)_3\qquad(c\equiv1\pmod3)
\]
of modulus $9n\mathcal O$, nonprincipal when $n$ is not a cube.
For a rational positive integer, being a cube in
$\mathbb Q(\omega)$ implies being a rational cube: the valuations
above $p\ne3$ are $v_p(n)$ and that above $3$ is $2v_3(n)$.

We retain the original imprimitive support: the value is zero whenever
$(c,n)\ne1$.  With $R=9n$, the function
$f(c)=\mathbf1_{c\equiv1(3)}(n/c)_3$ is periodic modulo
$R\mathcal O$, and its sum on a complete residue cell is zero.  Here
is the unit convention that justifies the cancellation.  The six units
of $\mathcal O$ give the six distinct units modulo $3$.  Thus, for
$U=(\mathcal O/R\mathcal O)^\times$ and
$H=\ker(U\to(\mathcal O/3\mathcal O)^\times)$, every element of $U$
is a unique product of a global unit and an element of $H$.  The ray
character is trivial on global units and nonprincipal on $U$ modulo
them, so its restriction to $H$ is nonprincipal.  The nonunits
contribute zero.  This is a statement at modulus $9n$, and does not
replace its support by that of a primitive inducing character.

Tiling the disc $N(c)\le V$ by cells of $R\mathcal O$ leaves
$O(\sqrt V/R+1)$ boundary cells, each containing $O(R^2)$ lattice
points.  If $V\ge R^2$ this is $O(n\sqrt V)$; if $V<R^2$ use the
trivial $O(V)$ bound.  We have proved, uniformly for $V\ge1$,
\begin{equation}\label{families:cubic-lattice}
 B_n(V):=\sum_{\substack{c\equiv1(3)\\N(c)\le V}}(n/c)_3
       \ll\min(V,n\sqrt V),\qquad n\text{ not a cube}.
\end{equation}

We spell out how the restrictions on $c$ affect this estimate.
Detect the absence of a rational prime divisor by rational
M\"obius inversion, using the unique signed representative
$d\equiv1\pmod3$ of each positive integer $|d|$ prime to $3$.
For squarefree $c=db$ this imposes $(d,b)=1$.  Detect squarefreeness
of $b$ by writing $b=\mathfrak l^2 b_1$ in the ideal notation, using
the unique primary generator of each ideal prime to $3$.  Finally
detect $(b_1,d)=1$ by ideal inclusion and exclusion over
$\mathfrak e\mid(d)$.  The factors extracted from the cubic symbol
have modulus at most one and vanish if they meet $n$.  In particular,
for a rational $d$ prime to $n$, $(n/d)_3=1$: the factors at a split
pair are conjugate and the symbol of a rational numerator at an inert
prime is one.  Taking absolute values and discarding additional
coprimality conditions gives
\begin{align}\label{families:cubic-mobius}
 \left|\sum_{\chi\in\mathcal C_0(Y)}\chi(n)\right|
 \ll 1+\sum_{\substack{d\equiv1(3)\\|d|\le\sqrt Y\\\mu^2(|d|)=1}}
 \sum_{\mathfrak e\mid(d)}\sum_{\mathfrak l}
 \min\left(\frac{Y}{d^2N\mathfrak e(N\mathfrak l)^2},
       \frac{n\sqrt Y}{|d|\sqrt{N\mathfrak e}\,N\mathfrak l}\right).
\end{align}
Only ideals prime to $3$ need occur, but dropping this restriction is
harmless.  Terms whose implied norm bound is below one are zero.

The number of ideals of norm at most $U$ in this fixed quadratic field
is $O(U)$, for example by counting primary generators in a disc.
Set $y=\sqrt Y/(|d|\sqrt{N\mathfrak e})$.  Splitting the sum over
$N\mathfrak l$ at $y/n$, partial summation gives
\[
 \sum_{\mathfrak l}\min\{y^2/(N\mathfrak l)^2,ny/N\mathfrak l\}
        \ll ny\log(2Y).
\]
When $y<n$, the convergent sum of $y^2/(N\mathfrak l)^2$ already
gives $O(y^2)\le O(ny)$.  The remaining divisor sum satisfies
\begin{equation}\label{families:cubic-divisor}
 \sum_{\substack{d\le D\\\mu^2(d)=1}}\frac1d
        \sum_{\mathfrak e\mid(d)}(N\mathfrak e)^{-1/2}
        \ll\log(2D).
\end{equation}
Indeed the inner multiplicative function has local value
$(1+p^{-1/2})^2$ at a split prime and $1+p^{-1}$ at an inert prime.
Writing this function on squarefree integers as $1*h$,
the product $\prod_p(1+h(p)/p)$ converges.  Summing first over the
divisor carrying $h$ proves \eqref{families:cubic-divisor}.
Thus
\begin{equation}\label{families:cubic-noncube}
 S_0(Y;n):=\sum_{\chi\in\mathcal C_0(Y)}\chi(n)
       \ll n\sqrt Y\log^2(2Y)\qquad(n\text{ not a cube}).
\end{equation}

For cubes we use only the unconditional counting assertion of
\cite[Proposition~2.1]{DDLL2024}, specialized to its family of
conductors prime to $3$:
\begin{align}\label{families:cubic-cube-count}
 N_0(Y)&=K_0Y+O_\delta(Y^{5/8+\delta}),\notag\\
 S_0(Y;n)&=K_0Y\prod_{\substack{p\mid n\\p\equiv1(3)}}\frac p{p+2}
             +O_\delta(3^{\omega(n)}Y^{5/8+\delta})
             \quad(n\text{ a cube}),
\end{align}
where
\[
 K_0=\frac23L(1,\chi_{-3})
 \prod_{p\equiv1(3)}(1-3p^{-2}+2p^{-3})
 \prod_{p\equiv2(3)}(1-p^{-2})>0.
\]
The constant is the residue at one of
$\prod_{p\equiv1(3)}(1+2p^{-s})$; imposing $(q,n)=1$ removes
the corresponding Euler factors and gives the displayed local ratios.
No noncube character-sum estimate from that paper is required here.

It remains to include the exact $3$-part of the conductor.  Let
$\xi,\bar\xi$ be the two primitive cubic characters of conductor
$9$.  Away from $3$, a nontrivial primitive cubic local character has
conductor $p\equiv1\pmod3$.  At $3$ every character of order three
factors through modulus $9$, and a nontrivial one has exact conductor
$9$.  Unique factorization into these local characters gives the
exact identities, with $b(Y)=\mathbf1_{Y\ge9}$,
\begin{align}\label{families:cubic-nine}
 S(Y;n)&=S_0(Y;n)+[\xi(n)+\bar\xi(n)]\{S_0(Y/9;n)+b(Y)\},\notag\\
 N(Y)&=N_0(Y)+2N_0(Y/9)+2b(Y).
\end{align}
In particular $N(Y)=KY+O_\delta(Y^{5/8+\delta})$, with
$K=11K_0/9$.  If $n$ is a cube, the bracket is
$2\mathbf1_{3\nmid n}$, so the normalized local factor at $3$ is
$1$ for $3\nmid n$ and $9/11$ for $3\mid n$.
If $n$ is not a cube, \eqref{families:cubic-noncube} and
\eqref{families:cubic-nine} give the same noncube bound for $S(Y;n)$.
Choose $\delta=1/16$, use $3^{\omega(n)}\le n$ for a cube,
and use $Y^{-1/2}\log^2(2Y)\ll Y^{-1/4}$.  Dividing by $N(Y)$
proves \eqref{families:cubic-single-orth} with one absolute constant
for all $n$.

Finally, $\bar z=z^2$ for every
$z\in\{0,1,\omega,\omega^2\}$, including $z=0$.  Thus a mixed
word is $\chi(n_W)$ with $n_W\le n(W)^2$.  This proves the last
assertion without any coprimality restrictions.  Subtracting the
cumulative formulas at $bY$ and $aY$ proves the same estimates on
$aY<q_\chi\le bY$, for every fixed $0<a<b$, with constants allowed
to depend on $a,b$ and with the actual interval cardinality as
denominator.  In particular this gives the stated dyadic versions.
For a cyclic cubic field the discriminant is $q_\chi^2$, so a dyadic
field-discriminant interval corresponds to a conductor interval
with endpoint ratio $\sqrt2$, which is covered by this fixed-ratio
formulation.
\end{proof}

For completeness, this lemma also determines joint phases, rather than
only joint splitting types.  On the four-point support,
\[
 \mathbf1_{z=0}=1-z^3,\qquad
 \mathbf1_{z=\zeta}=\tfrac13(z^3+\bar\zeta z+\bar\zeta^2z^2)
       \quad(\zeta^3=1).
\]
Consequently a phase specification on $S$ has error
$O(2^{|S|}(\prod_{p\in S}p)^3Y^{-1/4})$.  The mixed-word estimate is
more efficient for polynomial comparison.  It is not valid for an
arbitrary selection of one conjugate from each pair, or for a family
restricted to prime conductors, without further proof.

\subsection{Real cyclic cubic augmentation}
Each cyclic cubic field $K$ corresponds to exactly two primitive cubic
characters $\chi,\bar\chi$ of the same conductor $q_K$.  The
conductor-discriminant formula and the abelian factorization give
\begin{equation}\label{families:cyclic-analytic}
 D_K=q_K^2,\qquad Z_K(s):=\frac{\zeta_K(s)}{\zeta(s)}
       =L(s,\chi)L(s,\bar\chi),\qquad
 \Lambda_K(s)=q_K^s\GammaR(s)^2 Z_K(s)=\Lambda_K(1-s).
\end{equation}
Every cubic character is even.  Thus $Z_K$ is real on the real axis,
entire of order one, and $Z_K(x)=|L(x,\chi)|^2$ for real $x$.
The reference conductor is $Q_K=q_K^2$.  Its nontrivial zeros are the
union, with multiplicity, of the zeros of the two character
$L$-functions.  The GRH assumption on the primitive cubic characters
therefore gives precisely the GRH needed for $Z_K$.

\begin{proposition}\label{families:cyclic-inputs}
The uniform family of cyclic cubic fields with $Y<q_K\le2Y$ satisfies
\eqref{families:word-condition} with $(\kappa,A,C_0)=(1/4,2,2)$.
Its random local model has limiting normalized process $g/\sqrt2$,
and satisfies the analytic-moment and uniform small-value inputs.
The number of fields of conductor at most $Y$ is
$(11K_0/18)Y+O(Y^{11/16})$.
\end{proposition}
\begin{proof}
The local coefficients are
$A_K(p^j)=\chi(p)^j+\bar\chi(p)^j$.  A word of length $r$ expands
into $2^r$ mixed character words of the same support cost.  Apply
Proposition~\ref{families:cubic-orth}.  Every field has exactly two
oriented characters and the trace word has the same value on them;
division by two in both numerator and denominator proves the asserted
field average and the cardinality formula.

At a prime, the split, inert, and ramified states have respective
probabilities $\theta_p/3$, $2\theta_p/3$, and $1-\theta_p$.
For $3\nmid j$ their coefficients are $2,-1,0$, and for $3\mid j$
they are $2,2,0$.  In particular
\begin{equation}\label{families:cyclic-moments}
 \E A(p)=\E A(p^2)=0,\qquad \E A(p)^2=2\theta_p=2+O(p^{-1}).
\end{equation}
The mean starts with $j=3$, whose sum is absolutely convergent.
The usual prime number theorem gives normalized covariance
$2ab/(a+b)^2+O(ab)$, and all higher local terms have bounded
unnormalized variance.  This proves drift zero and variance parameter
two.  The moment argument again uses bounded independent prime
blocks.  The full split-minus-inert block difference is
\[
 3a(\log p)\frac{u(1+u)}{1-u^3},\qquad u=p^{-1/2-a},
\]
which is comparable to $a(\log p)u$.  Both atom probabilities are
bounded below, including at $p=3$.  This proves the required
small-value hypothesis.  Finally, the norm of the Selberg polynomial
for the word cost $n(W)^2$ is still $e^{C(\ell+1)}$.  Hence this
larger support exponent does not change the polynomial-length
condition $m\ell=o(\log Y)$.
\end{proof}

\begin{lemma}[Uniform analytic specifications]\label{families:analytic-closure}
Every primitive function used above has an entire completion of order
one.  Its gamma parameters belong to a fixed finite set, and on every
fixed strip $-B\le\Re s\le B$ it satisfies
\begin{equation}\label{families:uniform-growth}
 |L_F(s)|\le C_B[Q_F(2+|\Im s|)]^{C_B}.
\end{equation}
The same assertions, with a contragredient functional equation, hold
for each individual primitive cubic character.  These statements do
not require GRH.
\end{lemma}
\begin{proof}
For the modular and $S_3$ functions, the cited primitive or cuspidal
realizations give the entire completion and its functional equation.
The standard finite-order property of cuspidal standard
$L$-functions is recorded in \cite[\S2.14.5]{NelsonStandard}; we
only use its individual order statement, not a claim of uniformity
in the representation for its displayed strip estimate.
For a primitive nonprincipal Dirichlet character, the theta
transformation and Mellin integral prove entireness and
\eqref{cubic:fe}; see \cite[Chapter~11]{Koukoulopoulos2019}.
Splitting that integral at one and transforming the lower half
expresses the completion as two integrals over $[1,\infty)$.
For fixed $q$, the theta sums there are bounded by
$C_qe^{-c_qy^2}$.  Therefore, on $|s|\le R$, the integrals are at
most
\[
 C_q\int_1^\infty e^{-c_qy^2}y^{R+C}\,dy
       \le\exp(C_qR\log(R+2)).
\]
This proves order at most one directly; division by the gamma factor
preserves finite order.  It also proves finite order for the real
product of two conjugates.

We obtain the required uniformity independently.  At a fixed right
boundary $b>\max(B,2)$ the bounded logarithmic Euler coefficients
give $|L_F(b+it)|\le\zeta(b)^d$.  At a fixed left boundary
$a<\min(-B,-1)$ avoiding the finitely many gamma progressions, the
functional equation and Stirling's formula give
\[
 |L_F(a+it)|\le C Q_F^{1/2-a}(2+|t|)^C.
\]
The contragredient has the same right-boundary Euler bound.  Choose
a fixed polynomial $(s+c)^J$, with its zero to the left of the
strip, that dominates the latter height factor.  The strip
Phragm\'en--Lindel\"of principle applies to
$L_F(s)/(s+c)^J$: finite order is smaller than the exponential of an
exponential permitted by that principle.  The resulting bound
depends only on the boundary constants, and gives
\eqref{families:uniform-growth}.  The individual constants in the
initial finite-order bound do not survive this argument.

Finally Stirling's formula and the Euler product bound the completion
in the right half-plane by $\exp(C_FR\log(R+2))$ on $|s|\le R$.
Use the functional equation in the left half-plane and
\eqref{families:uniform-growth} in the intervening fixed strip.
The finitely many apparent gamma poles there are removable and are
filled by the maximum principle.  The completion thus has order at
most one.  Along the positive real axis $L_F(\sigma)\to1$ and
\[
 \log|\Lambda_F(\sigma)|=(d/2)\sigma\log\sigma+O_F(\sigma),
\]
so the order is exactly one.  For modular twists the gamma shifts
are $(k-1)/2,(k+1)/2$; for $S_3$ they are $(0,0)$ or $(0,1)$;
for the cyclic augmentation they are $(0,0)$.  The finite twist
partition keeps all modular parameters in a fixed finite set.
\end{proof}

\begin{corollary}[The real-family constants]\label{families:real-consequence}
Assume GRH for the primitive $L$-functions in the relevant family.
The real-family quantile theorem \ref{analytic:quantile} applies to
all three families above, and to both conventions for modular twists
in Proposition~\ref{families:modular-full}.  In particular, outside
a subset of density zero, each of the distinct-zero count, the count
with multiplicity on $[1/2,1]$, and the strict-sign-change count on
$(1/2,1)$ is
\[
 (c+o(1))\log\log Q_F,
 \qquad
 c=\begin{cases}
 e^{-1/2}/(\pi\sqrt2),&\text{modular twists and non-Galois cubic fields},\\
 1/(\pi\sqrt2),&\text{real cyclic cubic augmentation}.
 \end{cases}
\]
The same conclusion holds in cumulative conductor or discriminant
families, with their original counting measure.
More precisely, on each dyadic family, put $H=\log\log Y$ and
$H_F=\log\log Q_F$.  For each fixed $0<\eps<1/16$, uniformly for
$H^{-1/2+\eps}\le z\le1$,
\begin{equation}\label{families:real-quantile}
 \Pbb\left\{\max_{C\in\{R^{\rm dist},R^{\rm mult},S\}}
       |C-cH_F|>A_\eps zH_F\right\}
       \le C_\eps\frac{\log H}{Hz^2}.
\end{equation}
The constants may depend on the fixed modular form or the chosen
discriminant sign, but not on $z$.  The denominator is the cardinality
of the original dyadic family.
\end{corollary}
\begin{proof}
The arithmetic word and polynomial estimates, local Gaussian limits,
uniform density inputs, and fixed-degree analytic specifications have
all been verified above.  The common Selberg and central estimates
under GRH therefore apply.  The Rice intensity for a process
$m/2+\sqrt v\,g/2$ is
$e^{-m^2/(2v)}/(\pi\sqrt2)$, giving the displayed constants for
$(m,v)=(-1,1),(1,1),(0,2)$.
For cyclic fields $\log\log D_K=\log\log q_K+\log2$; for modular
twists \eqref{families:modular-conductor-full} gives the same bounded
change.  These changes do not affect the leading term.  Cumulative
families follow by discarding the parameters below $\sqrt Y$ and
summing the uniform dyadic conclusions over the rest.  All three
$L$-functions are nonconstant: at an unramified prime the modular
first or second coefficient is nonzero, the $S_3$ first or second
coefficient is nonzero, and a cyclic trace is $2$ or $-1$.
\end{proof}

\section{Real zeros for individual complex cubic characters}
\label{cubic:section}

The real augmentation $L(s,\chi)L(s,\bar\chi)$ and the individual
complex function $L(s,\chi)$ have different derivative statistics.
For the latter we count actual zeros on the real axis, with their
complex analytic multiplicities.  There is no sign-change statistic.
Throughout this section GRH is assumed for all primitive cubic
Dirichlet $L$-functions in question.  We use the full GRH assumption,
including zeros at all heights.

Let $\mathcal C_X=\{\chi:X/2<q_\chi\le X,\ \chi\text{ primitive of
exact order }3\}$, with both conjugates counted, and put
$L=\log X$, $H=\log\log X$, and $H_\chi=\log\log q_\chi$.
All probabilities below have denominator $|\mathcal C_X|$.
The standard primitive Dirichlet functional equation is
\begin{equation}\label{cubic:fe}
 \Lambda(s,\chi)=q_\chi^{s/2}\GammaR(s)L(s,\chi)
       =\epsilon_\chi\Lambda(1-s,\bar\chi),\qquad
       |\epsilon_\chi|=1.
\end{equation}
The functions are entire of order one and have polynomial growth in
fixed vertical strips.  Cubic characters are even, so there is no
parity shift in \eqref{cubic:fe}.  Put
\[
 \mathcal L_\chi(s)=-L'/L(s,\chi),\qquad
 G_\chi(w)=e^{-w}\mathcal L_\chi(1/2+e^{-w}).
\]
Under GRH, $G_\chi$ is holomorphic on $|\Im w|<\pi/2$.

\begin{theorem}[A sublinear real-zero bound]\label{cubic:main}
For every fixed $0<\eps<1/16$ there is $A_\eps$ such that
\begin{equation}\label{cubic:full-bound}
 \Pbb_{\chi\in\mathcal C_X}
 \left\{R_{L'(\cdot,\chi)}^{\rm mult}([1/2,1])
                  > A_\eps H_\chi^{1/2+\eps}\right\}
 \ll_\eps \frac{\log H}{H^{1/2+\eps}}+H^{-2}\log H.
\end{equation}
In particular the distinct and multiple real-zero counts are
$o(\log\log q_\chi)$ in density.  Moreover, with probability
$1-O(H^{-3})$ there are no real zeros of $L'(s,\chi)$ in the interval
corresponding to
\begin{equation}\label{cubic:bulk-interval}
 50\log H\le -\log(s-1/2)\le H-121\log H.
\end{equation}
The full-interval estimate also holds in the cumulative family
$q_\chi\le X$.  Since conjugates have identical real zeros with
identical multiplicities, the same proportions hold when each
conjugate pair is counted once.
\end{theorem}

\subsection{The two-dimensional random limit}
Use the independent variables in \eqref{families:cubic-local-law} and
define, in $\Re a>0$,
\[
 \mathcal G_E(a)=a\sum_p\sum_{j\ge1}
                  Z_p^j(\log p)p^{-j(1/2+a)}.
\]
The centered prime-linear series converges locally in $L^2$; its
analytic version follows from Cauchy's formula on compact discs.
The mean and all higher-prime-power remainder series have the
convergence asserted in the next lemma.  We distinguish the
covariance from the pseudocovariance of complex random variables.

\begin{lemma}[Complex Gaussian comparison]\label{cubic:gaussian}
For positive real $a,b$,
\begin{align}\label{cubic:covariances}
 \E\mathcal G_E(a)&=O(a),\notag\\
 \E[(\mathcal G_E(a)-\E\mathcal G_E(a))
       \overline{(\mathcal G_E(b)-\E\mathcal G_E(b))}]
       &=\frac{ab}{(a+b)^2}+O(ab),\notag\\
 \E[(\mathcal G_E(a)-\E\mathcal G_E(a))
              (\mathcal G_E(b)-\E\mathcal G_E(b))]&=O(ab).
\end{align}
In the variable $t=-\log a$, the limiting real and imaginary parts
are $g_1/(2\sqrt2)$ and $g_2/(2\sqrt2)$, where $g_1,g_2$ are
independent copies of $g$.  In particular the limiting one-point
covariance matrix is $\tfrac18 I_2$.

For a fixed collection of $d$ real coordinates of these processes and
a $C^3$ test function $\Phi$, let $M_j$ bound all order-$j$ partial
derivatives of $\Phi$, and let $b_*=\max a_i$.  Then the random to
Gaussian comparison error is bounded by
\begin{equation}\label{cubic:smooth-comparison}
 C\bigl(db_*M_1+d^2b_*^2M_2+d^3b_*^3M_3\bigr).
\end{equation}
Normalized analytic suprema and fixed derivatives on fixed sectorial
discs have bounded moments of every fixed order.
\end{lemma}
\begin{proof}
The elementary identities are
$\E Z_p=\E Z_p^2=0$ and $\E|Z_p|^2=\theta_p=1+O(p^{-1})$.
The mean begins at $j=3$ and is $O(a)$.  For the covariance, the
prime-linear terms contribute
\[
 ab\sum_p\theta_p(\log p)^2p^{-1-a-b}
       =\frac{ab}{(a+b)^2}+O(ab).
\]
The error from $\theta_p-1$ is absolutely summable.  All terms with
the sum of the two prime-power exponents at least three are also
absolutely summable.  The prime-linear pseudocovariance is zero
because $\E Z_p^2=0$.  This proves \eqref{cubic:covariances}.
The real and imaginary covariance matrices now give the stated
limit; their cross covariance tends to zero.

For the smooth comparison, regard all the coordinates from a given
prime as a single real vector.  Subtract its mean and replace this
whole vector by a Gaussian with the same covariance.  A third-order
Taylor expansion, with its integral remainder, gives an error at
most $Cd^3M_3$ times the sum of third absolute block moments.  This
sum is $O(b_*^3)$, since
$\sum_p(\log p)^3p^{-3/2}<\infty$ and the higher terms have the
same bound.  Correcting the mean costs $Cdb_*M_1$.  Gaussian
interpolation corrects the $O(b_*^2)$ covariance discrepancy at cost
$Cd^2b_*^2M_2$.  Passing from finite prime sums to their $L^2$ limit
is justified by bounded-derivative truncations; the resulting
estimate is \eqref{cubic:smooth-comparison}.  The argument never
assumes independence of real and imaginary parts at the same prime.

Each real projection of the centered prime sum is a sum of
independent bounded variables whose squared ranges have bounded
sum after normalization.  The exponential-moment inequality gives
the required fixed-order moments.  Apply Cauchy's formula on a
slightly larger disc, then Minkowski's inequality, to obtain analytic
supremum and derivative moments.
\end{proof}

\begin{lemma}[Finite characteristic-function comparison]
\label{cubic:cf}
Let $\mathbf P_\chi$ consist of a fixed number of real and imaginary
coordinates of normalized Selberg polynomials with cutoff
$p^j\le e^{3\ell}$.  Let $\mathbf P_E$ be the corresponding random
vector.  If $\|\tau\|_1\le T$ and $M\ge1$, then
\begin{equation}\label{cubic:cf-bound}
 \left|\E_Xe^{i\langle\tau,\mathbf P_\chi\rangle}
       -\E e^{i\langle\tau,\mathbf P_E\rangle}\right|
 \le2\left(\frac{CT}{\sqrt M}\right)^{2M}
       +CX^{-1/4}\exp\{CM(\ell+\log(2+T))\}.
\end{equation}
The same comparison gives normalized polynomial moments at every
fixed complex location in a fixed sector.  At the auxiliary height
anchor $a_0=4/\ell$, it gives
\begin{equation}\label{cubic:polynomial-norms}
 \|aP_\chi(1/2+a)\|_q\le C_q,\qquad
 \|a_0P_{Z_\chi}(1/2+a_0+it)\|_q\le C_q
\end{equation}
for fixed $q$, uniformly in the ranges used below and in $|t|\le1$.
Here $Z_\chi=L(\cdot,\chi)L(\cdot,\bar\chi)$.
\end{lemma}
\begin{proof}
Expand each real or imaginary coordinate as a linear combination of
$\chi(p^j)$ and its conjugate.  Proposition~\ref{families:cubic-orth}
gives the finite-word estimate with support cost $n(W)^2$; the
coefficient cost is at most a fixed exponential in the word length.
The norm of each polynomial is $e^{C(\ell+1)}$.  For the real
projection $V=\langle\tau,\mathbf P\rangle$, the random
$2M$th moment is at most $(CT\sqrt M)^{2M}$.  Transfer its finite
expansion with the word estimate.  Taylor's formula for the real
exponential $e^{iV}$ through degree $2M-1$ has remainder at most
$|V|^{2M}/(2M)!$.  The bound
$(2M)!\ge(2M/e)^{2M}$ and the polynomial norm give
\eqref{cubic:cf-bound}.  No growth bound for an exponential of a
complex projection is used.  The same expansion for fixed even
moments proves the first part of \eqref{cubic:polynomial-norms}.
For the second, apply the trace-word estimate in
Proposition~\ref{families:cyclic-inputs}.  The factors $p^{-ijt}$ have
modulus one; the sum of squared normalized block ranges is bounded
uniformly in $t$.  The arithmetic error is
$X^{-1/4}e^{C_q\ell}=o(1)$ for the cutoffs below.
\end{proof}

\subsection{Approximation of the actual complex function}
\begin{lemma}[Complex approximation from a real product]
\label{cubic:app}
Put $\ell=C_yL/H^{120}$, where $C_y$ is fixed sufficiently large.
On the fixed sectorial discs covering
$[50\log H,H-121\log H]$ in the $w$ variable, the actual process
$G_\chi(w)$ and every fixed analytic derivative have bounded moments
of every fixed order.  More precisely, for $a=e^{-w}$ on a slightly
larger such disc,
\begin{equation}\label{cubic:normalized-app}
 \|a(\mathcal L_\chi-P_\chi)(1/2+a)\|_q
       \le C_q H^{121}e^{-cC_yH}.
\end{equation}
\end{lemma}
\begin{proof}
The contour proof of Lemma~\ref{analytic:selberg} applies to the
individual primitive function in \eqref{cubic:fe}.  The contour
identity itself uses entireness, order one, the functional equation
with the contragredient, and fixed-strip growth; it does not require
that this individual function be real on the real axis.  In the
notation of that theorem,
\begin{equation}\label{cubic:selberg-identity}
 \mathcal L_\chi(s)=P_\chi(s)
       +\sum_{\rho\text{ of }L(\cdot,\chi)}K_\ell(\rho-s)
       +E_{{\rm tr},\chi}(s),\qquad
 K_\ell(z)=\frac{e^{\ell z}-2e^{2\ell z}+e^{3\ell z}}
                         {\ell^2z^3}.
\end{equation}
The trivial-zero progression is that of an even primitive Dirichlet
character, and $E_{{\rm tr},\chi}(s)\ll\ell^{-2}e^{-\ell\Re s}$
in the region in use.  The horizontal contours and the absolutely
convergent tails can also be chosen using the zeros of $Z_\chi$,
since this multiset contains the zeros of $L(\cdot,\chi)$.
More explicitly, subtract the individual canonical-product logarithmic
derivative at $2+it$ from that at $\sigma+it$.  Its possibly complex
exponential constant cancels, and the difference of the terms for
distant zeros is summable with inverse-square decay.  The unit-height
zero bound inherited from $Z_\chi$ permits horizontal lines separated
from all these zeros by a fixed multiple of
$1/\log(q_\chi(|t|+2))$; on them the difference is
$O(\log^2(q_\chi(|t|+2)))$.  The kernel decays as $|t|^{-3}$.
On the left contours \eqref{cubic:fe} reduces the logarithmic
derivative to the convergent Euler derivative for $\bar\chi$ and
the fixed gamma derivative.  These bounds prove the contour limits
in \eqref{cubic:selberg-identity} without a pairing convention for
the individual zeros.

Write $s=1/2+a+it$ with $a$ real, $a\ge a_0=4/\ell$.  Under GRH,
\begin{align}\label{cubic:kernel-majorant}
 \sum_{\rho\text{ of }L(\cdot,\chi)}|K_\ell(\rho-s)|
 &\le\frac{4e^{-a\ell}}{\ell^2aa_0}
       \sum_{\rho\text{ of }Z_\chi}
                 \frac{a_0}{a_0^2+(t-\Im\rho)^2}.
\end{align}
Indeed $|a+iu|^{-3}\le[a(a^2+u^2)]^{-1}$ and $a\ge a_0$.
The sum on the right is a positive statistic for the real function
$Z_\chi$.  The positivity identity and anchor absorption in
Lemma~\ref{analytic:selberg} bound it by
$C(L+|P_{Z_\chi}(1/2+a_0+it)|)$.  Since
$4/(\ell^2aa_0)=1/(a\ell)\le1/4$, we obtain
\begin{equation}\label{cubic:app-pointwise}
 |\mathcal L_\chi(1/2+a+it)-P_\chi(1/2+a+it)|
 \le Ce^{-a\ell}\{L+|P_{Z_\chi}(1/2+a_0+it)|\}.
\end{equation}
This step uses neither a $\pm\Im\rho$ pairing of the individual
complex zeros nor a reality assertion for $\mathcal L_\chi$.

For complex $a$ in the stated sector, apply
\eqref{cubic:app-pointwise} to its real and imaginary parts and then
use \eqref{cubic:polynomial-norms}.  The precise normalized bound is
\[
 \|a(\mathcal L_\chi-P_\chi)(1/2+a)\|_q
 \le C_qe^{-\Re(a)\ell}\bigl(|a|L+|a|/a_0\bigr).
\]
Put $x=\Re(a)\ell$.  On these discs $|a|\ll\Re a$,
$x\ge cC_yH$, and $L/\ell=H^{120}/C_y$.  The last expression is
at most $C_qH^{120}xe^{-x}$, and hence at most the right side of
\eqref{cubic:normalized-app}.  Keeping the product $xe^{-x}$ is
essential to its uniformity over the whole bulk.
Pointwise polynomial moments and Cauchy's formula on a slightly
larger fixed circle, followed by Minkowski's inequality, give the
supremum and derivative moments.  The quantities with bounded norms
in \eqref{cubic:polynomial-norms} are $aP_\chi$ and $a_0P_{Z_\chi}$;
their unnormalized versions have scales $1/|a|$ and $\ell$.
Nor is the weaker condition $\Re(a)\ell\to\infty$ alone being
asserted to suffice for these actual-process moment estimates.
\end{proof}

\begin{lemma}[Small balls for the arithmetic complex process]
\label{cubic:small-ball}
Uniformly for $t$ in \eqref{cubic:bulk-interval},
\begin{equation}\label{cubic:small-ball-eq}
 \Pbb_X\{|G_\chi(t)|\le H^{-5}\}\ll H^{-10}.
\end{equation}
\end{lemma}
\begin{proof}
Set $r=H^{-5}$ and take the nonnegative test
$f_r(x,y)=e^2\exp(-(x^2+y^2)/r^2)$, which majorizes the indicator
of $|x|,|y|\le r$.  For the convention
$\widehat f(\tau)=\int e^{-i\tau\cdot x}f(x)\,dx$,
\[
 (2\pi)^{-2}\|\widehat f_r\|_1=e^2,
 \qquad
 (2\pi)^{-2}\int_{\|\tau\|_\infty>T_F}|\widehat f_r(\tau)|\,d\tau
       \ll e^{-c(rT_F)^2}.
\]
Use $T_F=H^{50}$, $M=\lceil H^{102}\rceil$, and the cutoff in
Lemma~\ref{cubic:app}.  Then
\[
 T_F/\sqrt M=O(H^{-1}),\qquad
 M\ell/L=O(H^{-18}),\qquad M\log(2+T_F)=o(L).
\]
Fourier inversion and Lemma~\ref{cubic:cf} compare the arithmetic
and random polynomials with error smaller than every fixed inverse
power of $H$.  Lemma~\ref{cubic:app}, multiplied by the Lipschitz
norm $O(r^{-1})$, does the same for the actual process.  The random
tail has bound $C(1+|a|\ell)e^{-c\Re(a)\ell}+Ce^{-c\ell}$ after
normalization, so it has the same property on the specified discs.
This is the tail calculation of
Lemma~\ref{transfer:polynomial-moments}, applied to the real and
imaginary prime blocks: their variance tails are bounded by the same
sum of squared ranges, and their mean tails start at exponent three.

Finally $a\le H^{-50}$, and the derivative bounds of $f_r$ are
$O(r^{-j})$.  Lemma~\ref{cubic:gaussian} therefore gives comparison
error $O(H^{-45})$.  At one point the limiting vector has law
$N_2(0,\tfrac18 I_2)$ and bounded density, so
$\E f_r\ll r^2$.  The modulus ball is contained in the square
majorized by $f_r$.  This proves \eqref{cubic:small-ball-eq}.
\end{proof}

\subsection{A grid argument and domination by the real product}
\begin{lemma}[Bulk exclusion]\label{cubic:bulk-exclusion}
The probability that $G_\chi$ has a real zero in
$I_H=[50\log H,H-121\log H]$ is $O(H^{-3})$.
\end{lemma}
\begin{proof}
Cover $I_H$ by $O(H)$ fixed-radius discs.  The derivative supremum
on each disc has bounded sixteenth moment by
Lemma~\ref{cubic:app}.  Markov's inequality and a union bound give
\[
 \Pbb_X\{\sup_{t\in I_H}|G_\chi'(t)|>H\}\ll H^{-15}.
\]
A deterministic grid of spacing at most $h=H^{-6}$ has $O(H^7)$
points.  If $G_\chi(t_0)=0$ and the derivative supremum is at most
$H$, a grid point within distance $h$ satisfies
$|G_\chi(t_j)|\le Hh=H^{-5}$, by integration along the real segment.
Lemma~\ref{cubic:small-ball} and another union bound give
$O(H^{-15})+O(H^7H^{-10})=O(H^{-3})$.  Under GRH the denominator
$L(1/2+e^{-t},\chi)$ is nonzero for finite real $t$, so these zeros
are exactly the zeros of $L'(1/2+e^{-t},\chi)$ in this bulk.
This probability assertion does not integrate the number or
multiplicity of zeros on its exceptional event.
\end{proof}

\begin{lemma}[Deterministic domination on the real axis]
\label{cubic:domination}
Let $f$ be holomorphic on a neighborhood of a real interval $J$, put
$f^\#(s)=\overline{f(\bar s)}$, and suppose $(ff^\#)'$ is not
identically zero.  Then
\begin{equation}\label{cubic:domination-eq}
 R_{f'}^{\rm mult}(J)\le R_{(ff^\#)'}^{\rm mult}(J).
\end{equation}
\end{lemma}
\begin{proof}
At a real point $x$ with $f(x)\ne0$, a zero of $f'$ of order $k$
is also a zero of $(f^\#)'$ of order $k$.  Both summands of
$(ff^\#)'=f'f^\#+f(f^\#)'$ vanish to order at least $k$;
cancellation can only increase the order.  If $f$ has a zero of
order $m\ge1$ at $x$, then $f^\#$ has the same order, $ff^\#$ has
order $2m$, and its derivative has order $2m-1\ge m-1$, the order
of $f'$.  Summing these pointwise inequalities proves the result,
including zeros at either endpoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cubic:main}]
Take $f=L(\cdot,\chi)$, $f^\#=L(\cdot,\bar\chi)$, and
$Z_\chi=ff^\#$.  Its derivative is not identically zero: at every
prime not dividing $q_\chi$, its first logarithmic coefficient is
$2$ or $-1$.  Proposition~\ref{families:cyclic-inputs} and
Lemma~\ref{cubic:domination} thus apply.  Counting characters or
their two-element conjugate pairs gives exactly the same probability
for events concerning $Z_\chi$.

The front interval in the $t$ variable,
$[\log2,50\log H]$, has length $O(\log H)$.  Apply
Lemma~\ref{analytic:retained-moments} to $Z_\chi$ and cover this
front interval by $O(\log H)$ fixed discs.  On its single retained
event $\mathcal R_X$,
\[
 \E_X\bigl[\mathbf1_{\mathcal R_X}
        R_{Z_\chi'}^{\rm mult}(\text{front})\bigr]\ll\log H,
       \qquad \Pbb_X(\mathcal R_X^c)\ll H^{-7}.
\]
By Markov and domination, the front count for $f'$ exceeds
$H^{1/2+\eps}$ with probability at most
$C(\log H)H^{-1/2-\eps}+CH^{-7}$.  This step uses the uniform
density of the full random model at the initial bounded times,
not a Gaussian limit that requires $t\to\infty$.

The left-hand interval $0\le s-1/2\le H^{121}/L$ is contained in
the interval of Lemma~\ref{analytic:finite-anchors} for the real
augmentation.  To display the parameters relevant to the present
bound, choose
\[
 \nu=H^{1/2+\eps/4},\qquad
 \ell_c=L/H^{1/2+\eps/8},\qquad
 q=\lceil8/\eps\rceil,
 \qquad z=H^{-1/2+\eps}.
\]
Then $zH=H^{1/2+\eps}$ and
$(\nu/(zH))^q\le H^{-6}$.  That lemma bounds the combined central
and bridge multiplicity by $C_\eps H^{1/2+\eps}$ except on an
event of probability
$O_\eps(H^{-2}\log H+H^{-6})$.  Its reference conductor is
$q_\chi^2$, so $\log\log(q_\chi^2)=H_\chi+\log2$; this bounded
change in $H$ only alters fixed constants.  Domination transfers the
same upper bound to $f'$, including a possible central zero.

The intervening bulk has no real zeros except on the event in
Lemma~\ref{cubic:bulk-exclusion}.  Adding the three failure
probabilities and allowing overlap at the boundaries proves
\eqref{cubic:full-bound}, since $H_\chi=H+O(1/\log X)$ on this
dyadic family.

For $q_\chi\le X$, discard $q_\chi\le\sqrt X$, which has
$O(\sqrt X)$ members by \eqref{families:cubic-nine}.  On all
remaining dyadic blocks $\log\log q_\chi=H+O(1)$, the constants
are uniform, and the block cardinalities sum to $O(X)$.
Summing their exceptional counts gives the cumulative assertion.
Finally, conjugation preserves each real zero and its analytic
multiplicity, proving the assertion about pairs.
\end{proof}

\begin{remark}\label{cubic:scope}
Theorem~\ref{cubic:main} is a probability bound for the original
family.  It does not assert absence of real zeros on the whole
interval, a bounded total count, or a mean bound obtained by
integrating an uncontrolled exceptional tail.  In particular its
conclusion should not be written as an asymptotic with zero leading
constant.  The positive intensity $1/(\pi\sqrt2)$ for $Z_\chi'$
in Corollary~\ref{families:real-consequence} concerns a different
function.  The proof of the complex approximation uses full cubic
GRH; no weaker low-height hypothesis is implicit in this section.
\end{remark}

\section{Numerical diagnostics and reproducibility}\label{numerics:section}
\input{figures/numerical_data}
The computations in this section are diagnostics, not inputs to a proof.
All plotted coordinates are extracted from saved result files. The source
archive contains the CSV files and their SHA--256 provenance manifest.
Sampling errors and numerical discretization errors are different quantities;
we report both where relevant. A finite arithmetic census has no sampling
standard error, but still has numerical evaluation and missed-root risks.

\subsection{The Gaussian crossing calculation}
For the Gaussian process with mean and covariance corresponding to
\(\theta=1\), the two-point crossing probability can be integrated directly.
An independent conditional Monte Carlo calculation used one million independent
standard normal draws, with seed \(20261014\). Figure~\ref{numerics:gaussian} compares the two
calculations. The same samples were used at different mesh widths, so the
displayed estimates are correlated across widths. At \(h=0.005\), quadrature
gives \(0.13651707788667264\); the conditional Monte Carlo estimate is
\(0.1364148646262289\), with standard error
\(0.00010298793221565028\). Comparing 64 and 128 quadrature nodes gives a
small numerical discrepancy, not an interval-arithmetic certificate.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{semilogxaxis}[width=.88\textwidth,height=5.8cm,
 xlabel={Mesh width $h$},ylabel={Crossing probability divided by $h$},
 legend style={font=\small,at={(.02,.03)},anchor=south west},
 scaled y ticks=false,yticklabel style={/pgf/number format/fixed,/pgf/number format/precision=4},
 grid=major]
\addplot[BMblue,thick,mark=*,error bars/.cd,y dir=both,y explicit]
 table[x=h,y=mc,y error=twose,col sep=comma]{\BMgaussianmesh};
\addlegendentry{Conditional MC, $n=10^6$, $\pm2$ SE}
\addplot[BMorange,thick,dashed,mark=square*]
 table[x=h,y=quadrature,col sep=comma]{\BMgaussianmesh};
\addlegendentry{Deterministic quadrature}
\addplot[BMgray,densely dotted,thick]
 table[x=h,y=rice,col sep=comma]{\BMgaussianmesh};
\addlegendentry{Rice intensity $\cBM$}
\end{semilogxaxis}
\end{tikzpicture}
\caption{A check of the Gaussian two-point crossing calculation. This is
Gaussian data, not actual arithmetic or an Euler-product simulation. The
finite-mesh bias and Monte Carlo standard error are both visible.}
\label{numerics:gaussian}
\end{figure}

\subsection{Local quadratic distributions and finite root counts}
The quadratic computation evaluated all \(60\,786\) nonprincipal fundamental
discriminants with \(|D|\le10^5\). For the local-distribution comparison we
conditioned on \(\chi_D(2)=1\), giving \(10\,125\) positive and \(10\,136\)
negative discriminants. The random comparison used \(20\,000\) independent
Euler samples, primes up to \(10^6\), and seed \(68120261014\), with the same
condition at 2. No Gaussian tail was added. Figure~\ref{numerics:cdf} uses
\(\delta=1/2\); the omitted random prime tail has estimated standard
deviation \(0.00385\), which is not a certified error bound. For the random
empirical CDF, the pointwise sampling standard error is
\(\sqrt{\widehat F(1-\widehat F)/20000}\le0.00354\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=.88\textwidth,height=5.5cm,xmin=-3,xmax=2,ymin=0,ymax=1,
 xlabel={$x$: value of $2\delta(-L'/L)(1/2+\delta)$},
 ylabel={Empirical cumulative probability},grid=major,
 legend style={font=\small,at={(.03,.97)},anchor=north west}]
\addplot[BMblue,thick] table[x=x,y=positive,col sep=comma]{\BMquadraticcdf};
\addlegendentry{$D>0$, $n=10\,125$}
\addplot[BMorange,thick,dashed] table[x=x,y=negative,col sep=comma]{\BMquadraticcdf};
\addlegendentry{$D<0$, $n=10\,136$}
\addplot[BMgray,thick,densely dotted] table[x=x,y=random,col sep=comma]{\BMquadraticcdf};
\addlegendentry{Finite Euler model, $n=20\,000$}
\end{axis}
\end{tikzpicture}
\caption{Local distributions at $\delta=1/2$, conditioned on
$\chi_D(2)=X(2)=1$. These finite-conductor distributions need not be
Gaussian. Sampling uncertainty applies only to the random curve; its
pointwise standard error is at most $0.00354$. The comparison tests a local
statistic and does not test the real-zero asymptotic.}
\label{numerics:cdf}
\end{figure}

The empirical root counts in Figure~\ref{numerics:counts} agreed on meshes
with 64, 128, and 512 subdivisions and in two winding checks. Selected
values were also recomputed at higher precision. These agreements do not
certify all roots or their multiplicities. There are \(30\,394\) positive
and \(30\,392\) negative discriminants. Their recorded mean counts are
\(0.27406725\) and \(0.31248355\), respectively. The upper bound
\(\log\log(10^5)\) is only \(2.44347036\), so these data cannot distinguish
the asymptotic constant from bounded and preasymptotic effects.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[ybar,bar width=14pt,width=.82\textwidth,height=5.3cm,
 xlabel={Recorded number of real roots on $[1/2,1]$},
 ylabel={Proportion of the finite family},xtick={0,1,2},ymin=0,ymax=.85,
 enlarge x limits=.3,legend style={font=\small,at={(.97,.97)},anchor=north east}]
\addplot[fill=BMblue!65,draw=BMblue] table[x=roots,y=positive,col sep=comma]{\BMquadraticcounts};
\addlegendentry{$D>0$, $n=30\,394$}
\addplot[fill=BMorange!35,draw=BMorange,postaction={pattern=north east lines}]
 table[x=roots,y=negative,col sep=comma]{\BMquadraticcounts};
\addlegendentry{$D<0$, $n=30\,392$}
\end{axis}
\end{tikzpicture}
\caption{Empirical counts for $|D|\le10^5$. Counts at two roots are
3 and 43 in the positive and negative families and are barely visible at
this scale. Sampling SE is inapplicable to the census; missed-root and
finite-precision errors have not been interval-certified. The available
$\log\log$ range is too small to verify $\cBM$.}
\label{numerics:counts}
\end{figure}

\subsection{An actual modular twist}
For the normalized weight-12 form \(\Delta\), an independent Mellin-integral
calculation produced values of the primitive twists at small signed
fundamental discriminants. Figure~\ref{numerics:twist} shows \(D=17\), with
conductor \(17^2=289\). The saved refined computation used 70-digit
arithmetic, 20-point Gauss--Legendre panels of maximum width 0.2, and 128 real
subintervals. Comparison to 45 digits, 12-point panels of maximum width 0.3, and
64 subintervals gave differences below \(2.42\cdot10^{-27}\) for \(L\)
and \(6.53\cdot10^{-27}\) for \(L'\) on common points. Separate high-precision
Mellin evaluations checked selected points and bracket endpoints.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=.88\textwidth,height=5.5cm,xmin=.5,xmax=1,
 xlabel={Real argument $\sigma$},ylabel={Value of the normalized twist},
 grid=major,legend style={font=\small,at={(.03,.97)},anchor=north west}]
\addplot[BMblue,thick] table[x=s,y=L,col sep=comma]{\BMdeltatwist};
\addlegendentry{$L(\sigma,\Delta\otimes\chi_{17})$}
\addplot[BMorange,thick,dashed] table[x=s,y=Lprime,col sep=comma]{\BMdeltatwist};
\addlegendentry{$L'(\sigma,\Delta\otimes\chi_{17})$}
\end{axis}
\end{tikzpicture}
\caption{An actual modular twist, sampled at 129 real arguments. The
derivative changes sign between $1/2$ and $1/2+1/128$. This is a numerical
bracket, not an interval certificate or a count of all roots. The calculation
is deterministic, so sampling SE is inapplicable; precision and quadrature
comparisons are given in the text.}
\label{numerics:twist}
\end{figure}

\subsection{The cost of eight fixed anchors}
Positive definiteness of the two fixed Gram matrices used in the proof is
analytic, but their conditioning explains the size of possible constants.
For the central nodes \(v_j=-\log(1+j/9)\) and bridge nodes
\(v_j=-1/8+j/36\), \(1\le j\le8\), the matrix is
\(\bigl(r(v_i-v_j)\bigr)\). The smallest eigenvalues are approximately
\(5.2463\cdot10^{-16}\) and \(5.8477\cdot10^{-22}\), respectively.
Figure~\ref{numerics:gram} uses the saved 260-digit calculation. Comparison
with 180 digits gave relative changes below \(10^{-159}\) in the smallest
eigenvalues. The central matrix also has an exact rational
\(LDL^{\mathsf T}\) decomposition with positive pivots. Ordinary binary64
arithmetic can incorrectly return a negative smallest bridge eigenvalue.
The bridge eigenvalue calculation itself is not an interval certificate.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{semilogyaxis}[width=.85\textwidth,height=5.5cm,xlabel={Eigenvalue index, increasing},
 ylabel={Eigenvalue of the correlation matrix},xtick={1,...,8},grid=major,
 legend style={font=\small,at={(.03,.97)},anchor=north west}]
\addplot[BMblue,thick,mark=*] table[x=index,y=central,col sep=comma]{\BMeightanchorgram};
\addlegendentry{Central logarithmic nodes}
\addplot[BMorange,thick,dashed,mark=square*] table[x=index,y=bridge,col sep=comma]{\BMeightanchorgram};
\addlegendentry{Bridge linear nodes}
\end{semilogyaxis}
\end{tikzpicture}
\caption{Eigenvalues of the two fixed $8\times8$ Gram matrices. This
deterministic calculation has no sampling SE. It illustrates large constants
in finite-dimensional small-ball estimates and cannot give an effective
conductor threshold for the arithmetic theorems.}
\label{numerics:gram}
\end{figure}

As a separate exact algebra check, enumeration of primitive cubic characters
up to conductor 5000 gave 1590 oriented characters and 795 fields. The
conductor-9 decomposition and mixed local words were checked with exact
arithmetic. Such finite checks detect normalization or conjugation errors;
they do not prove the asymptotic orthogonality estimate and do not evaluate
actual cubic $L$-function zeros.

\appendix
\section{Assembly of the abstract order-of-magnitude theorem}\label{analytic:abstract-order-proof}
We prove the ideal-family theorem stated with the exact axioms in the transfer section. This argument is included separately because it yields an exponentially small exceptional proportion for order-of-magnitude bounds, whereas the exact arithmetic intensities require the more precise central arguments above. We retain the notation and constants of those axioms. In particular, the moment for a mollified function is an input, and is not inferred from a functional equation.

Let $K$ be the fixed number field. Different prime ideals are kept as different coordinates even when their norms coincide. For ideal polynomials the arithmetic norm is
\[
 \|P\|_{\mathrm{ar},\lambda}=\sum_{\mathfrak a}|c_{\mathfrak a}|(N\mathfrak a)^\lambda.
\]
It is submultiplicative by ideal convolution. The elementary bound
$\#\{\mathfrak a:N\mathfrak a=n\}\le d_{[K:\Q]}(n)$ gives
$\sum_{N\mathfrak a\le Y}1\le Y(1+\log Y)^{[K:\Q]-1}$.
Thus a Selberg polynomial of logarithmic length $\ell$ has arithmetic norm at most $C_Ke^{C_{K,\lambda}\ell}$. All arithmetic transfers below have error bounded by $X^{-\kappa_o}$ times this norm.

\subsection{The zero detector and the off-line anchor}
Write $L_X=\log X$, $H=\log L_X$. The mollified axiom says that, for $0\le v\le3/2$ and real $t$,
\[
 \E|L_D(1/2+v+it)M_D(1/2+v+it)-1|^2
 \ll L_X^{C_m}(1+|t|)^{C_t}e^{-\kappa_mvL_X}.
\]
The mollifier is holomorphic in the region in question. If $\rho=1/2+b+i\gamma$ is a zero, this holomorphic expression equals $-1$ at $\rho$. In a band $a\le b\le2a$, with height at most $T_a=T_*+\ell^{-1}e^{6a\ell}$, submean on a disc of radius $a/4$ bounds the existence indicator by
\[
 \frac{16}{\pi a^2}
 \int_{3a/4}^{9a/4}\int_{-T_a-a/4}^{T_a+a/4}
 |L_DM_D-1|^2\,dt\,dv.
\]
The rectangle is deterministic and lies in the stated shift range. Taking its expectation gives
\[
 \ll L_X^{C_m}a^{-1}(1+T_a)^{C_t+1}e^{-3\kappa_maL_X/4}.
\]
For $a\ge L_X^{-1}$, $T_*\le1$, $8\le\ell\le c_\ell L_X$, choose $c_\ell\le\kappa_m/[16(C_t+1)]$. Summing dyadic bands proves
\begin{equation}\label{abstract:detector}
 \Pbb\{\exists\rho=1/2+b+i\gamma:b>a_*,\
 |\gamma|\le T_*+\ell^{-1}e^{3\ell b}\}
 \ll L_X^{C_m+2}e^{-c_za_*L_X}.
\end{equation}
Here $L_X^{-1}\le a_*\le1/2$. The possible number of zeros and their multiplicities are irrelevant to this existence bound.

We record the absorption calculation in the presence of off-line zeros. Suppose $4/\ell\le a\le1$, $|t|\le1$, and there is no zero with $b>a/2$ and $|\gamma-t|\le\ell^{-1}e^{3\ell b}$. Pair the two zeros $1/2\pm b+i\gamma$; both real coefficients and the functional equation are used here. The ratio of their real Hadamard contribution to their positive comparison contribution $\sum a/|1/2+a+it-\rho|^2$ is
\[
 \frac{a^2+(t-\gamma)^2-b^2}{a^2+(t-\gamma)^2+b^2}\ge\frac35.
\]
For $b\le a/2$ this is immediate; otherwise $\ell b>2$ and the exclusion gives $|\gamma-t|>2b$. Put $A=\ell a$, $B=\ell b$, $C=\ell(t-\gamma)$. Dividing the absolute Selberg kernel by the positive comparison term gives
\[
 \frac{e^{B-A}+2e^{2(B-A)}+e^{3(B-A)}}{A\sqrt{(A-B)^2+C^2}}.
\]
If $B\le A/2$, this is at most $2A^{-2}(e^{-A/2}+2e^{-A}+e^{-3A/2})<1/32$ for $A\ge4$. If $B>A/2$, use $|C|>e^{3B}$ to bound it by
$A^{-1}(e^{-2A}+2e^{-5A/2}+e^{-3A})<1/32$. The zero sum is therefore absorbed against its Hadamard real part. At $s=1/2+a_1+it$, $a\le a_1\le3/2$, put $A_i=\ell a_i$, $a_0=a$, and $D_i^2=(A_i-B)^2+C^2$. The ratio of the kernel at $a_1$ to the positive comparison at $a_0$ is at most
\[
 \frac{D_0^2}{A_0D_1^3}
 \{e^{B-A_1}+2e^{2(B-A_1)}+e^{3(B-A_1)}\}.
\]
If $B\le A_0/2$, then $D_1\ge D_0$ and $D_1\ge A_1/2$.
If $B>A_0/2$, then $D_0^2\le2C^2$ and $D_1\ge|C|>e^{3B}$.
These two inequalities give
\begin{equation}\label{abstract:off-line-app}
 |\calL_D(s)-P_{\ell,D}(s)|
 \ll_K e^{-\ell a_1/2}\{\log Q_D+|P_{\ell,D}(1/2+a+it)|\}.
\end{equation}
When $a=4/\ell$ the exponent $1/2$ can be replaced by $1$. For that improvement use $B\le2$ in the first case. It is not valid for a general moving anchor. The zero-excluded ray is nonvanishing by the exclusion itself.

\subsection{A lower bound without a discrepancy axiom}
In $H/20\le t_j\le H/10$ and dimension $d\ll H$, choose a rectangle smoothing width $\eta_0=e^{-H/200}$, logarithmic length $\ell=C_LHe^{H/10}$, frequency cutoff $T=H/\eta_0$, and Taylor half-degree $M=\lceil H^6e^{H/100}\rceil$. At $\sigma_y=1/2+4/\ell$, orthogonality and the second model moment give $\E|P_y(\sigma_y)|^2\ll\ell^2$. Hence $|P_y(\sigma_y)|\le\ell e^{K_aH}$ outside probability $O(e^{-2K_aH})$. First fix a required error exponent $E$, choose $K_a>E/2+1$, and then choose $C_L$ sufficiently large. Equations \eqref{abstract:detector} and \eqref{abstract:off-line-app} give, outside probability $O(e^{-EH})$,
\[
 \max_j|G_D(t_j)-\delta_jP_y(1/2+\delta_j)|
 \le C\max_j\delta_j e^{-\delta_j\ell}
       (\ell e^{K_aH}+B L_X)\le e^{-E'H},
\]
where $E'$ is any prescribed fixed exponent after increasing $C_L$.
The random truncation has the same prescribed $L^2$ accuracy.
The finite-word Taylor error is bounded by
\[
 X^{-\kappa_o}\exp\{C_{K,\lambda}M(\ell+\log H+H/200+1)\}=O(X^{-\kappa_o/2}),
\]
because $M\ell=O(H^7e^{11H/100})=o(L_X)$. We give the rectangle recovery to keep its dimension cost explicit. Truncate all coordinates to $[-H,H]$. The polynomial moment with order $k=\lfloor c_0H^2\rfloor$, where $c_0$ is sufficiently small, has $k\ell=o(L_X)$ and makes the discarded probability $O(de^{-cH^2})+O(e^{-EH})$; the model and Gaussian bounds give the same conclusion.
For each truncated interval $I$ convolve its indicator with the centered normal density of variance $\eta_0^2$, writing $h_I=\ind_I*\phi_{\eta_0}$. Then
\[
 |\widehat h_I(\tau)|\le\min(|I|,2/|\tau|)e^{-\eta_0^2\tau^2/2},\qquad
 (2\pi)^{-1}\|\widehat h_I\|_1\le CH.
\]
The product test has normalized Fourier norm at most $(CH)^d$ and tail mass at most $e^{-H^2/8}$ outside $|\tau_j|\le H/\eta_0$. Its specified derivatives satisfy $M_j\le C_j\eta_0^{-j}$. Smooth Gaussian comparison has $b\le e^{-H/20}$, so its error is exponentially small even after the factors $d^j$ and $\eta_0^{-j}$. To recover the rectangle, enlarge and shrink each interval by $r=H\eta_0$. Gaussian convolution has pointwise sandwich error $O(de^{-H^2/2})$, and bounded Gaussian marginal densities give boundary cost $O(dr)$. The approximation error above is paid by the product test's Lipschitz norm. Combining these estimates proves discrepancy $O_K(e^{-H/400})$. The truncation treats unbounded sides with the same constants, so no unbounded-interval Fourier norm is used.

Take $J=\lfloor\kappa H\rfloor$ disjoint ordered sign pairs with time separation $\log4$, lying in this window. The Gaussian covariance has bounded row sum; the smooth oriented-sign count is Lipschitz with squared Lipschitz norm $O(J)$ and has mean at least $cJ$, uniformly for $\theta$ in the fixed model class. Gaussian concentration gives at least $c'J$ oriented crossings except on probability $e^{-c''J}$. Encode the admissible sign configurations by at most $9^J$ rectangles. Choosing a sufficiently small fixed $\kappa$ with $\kappa\log9<1/800$ pays the discrepancy sum. Each selected interval lies in the zero-free region for $L_D$, so either-direction crossing there gives a distinct zero of $L_D'$. This proves $R_D^{\dist}\ge cH$ outside probability $O(e^{-cH})$.

\subsection{Bulk growth with one fixed choice of constants}
Fix $\delta=AH/L_X$, $T_X=\log(1/\delta)$ and $t_j=\log2+j/2$, $0\le j\le\lceil2(T_X-\log2)\rceil$. About $t_j$ use discs $V_j,U_j,W_j$ of radii $1/8,3/4,4/5$. Put $\delta_j=e^{-t_j}$, $c_R=e^{-4/5}\cos(4/5)$ and $d_R=e^{4/5}\sin(4/5)$. On $W_j$ the image distance has real part at least $c_R\delta_j$ and imaginary part at most $d_R\delta_j<1$.

Choose a sufficiently large fixed $B_+$ and put
\[
 b_j=B_+(1+\log^+(\delta_j/\delta)),\qquad \ell_j=b_j/\delta_j.
\]
Then $\ell_{\max}\le e^{1/2}B_+/\delta$ and $\sum_j(1+b_j)=O(H^2)$. Remove the detector events with parameters $(2/\ell_j,\ell_j,d_R\delta_j)$. Their total probability is
$O(H\exp((C_m+2-cA/B_+)H))$, hence at most $e^{-2H}$ if $A$ is chosen large enough after $B_+$. The fixed-anchor case of \eqref{abstract:off-line-app} gives nonvanishing on neighborhoods of all the discs.

For the normalized prime polynomials on their boundaries, prime-ideal PNT gives a coefficient Gram bound
\[
 \sum_{\mathfrak p}|a_{j,\mathfrak p}a_{k,\mathfrak p}|
 \ll_K\frac{\delta_j\delta_k}{(\delta_j+\delta_k)^2}
 \ll_K e^{-|t_j-t_k|}.
\]
Its row sum is bounded. For any real or imaginary sign choice, pairing of independent symmetric prime variables bounds the $2m$th moment of a sum over $d\le3H$ centers by $(Cmd)^m$. Arithmetic transfer adds
$X^{-\kappa_o}\exp(Cm(\log(d+2)+C_{K,\lambda}\ell_{\max}))$. Cauchy's formula from $W_j$ to $U_j$ costs $16$; representing a sum of absolute values by real and imaginary sign choices costs at most $4^d$. Thus
\[
 \E\left(\sum_j\max_{U_j}|\mathcal P^{\mathrm{prime}}_{j,D}|\right)^{2m}
 \le16^{2m}4^d\{(Cmd)^m+X^{-\kappa_o}e^{Cm(\log(d+2)+C_{K,\lambda}\ell_{\max})}\}.
\]
Choose $m=\lfloor\kappa_+H\rfloor$ with a sufficiently small fixed $\kappa_+$. Then $m\ell_{\max}\ll\kappa_+(B_+/A)L_X$, so the arithmetic error is a power saving. Markov at $K_PH$ is exponentially small once the fixed $K_P$ is large. Higher prime powers have bounded normalized absolute sum at each center and hence total $O(H)$.

Cover each auxiliary anchor segment by $O(1+b_j)$ discs of radius $1/(2\ell_j)$. On their larger circles the real offset is at least $3/\ell_j$ and the squared coefficient sum of $P/\ell_j$ is bounded. The same moment calculation and a union over $O(H^2)$ discs give $\sup|P_{\ell_j,D}|\le H\ell_j$ except on an exponentially small event. Consequently
\[
 \max_{U_j}|G_D-\mathcal P_{j,D}|
 \ll H e^{-c_RB_+(1+\log^+r_j)}
 \{B_+(1+\log^+r_j)+CAr_j\},\qquad r_j=\delta_j/\delta.
\]
Because the $r_j$ are geometrically spaced and $c_RB_+>2$, the sum is $O_A(H)$. We have proved, on an event $\mathcal A_X$ with complement $O(e^{-cH})$,
\begin{equation}\label{abstract:growth}
 \sum_j M_{j,D}\le K_+(A)H,\qquad M_{j,D}=\max_{U_j}|G_D|.
\end{equation}

\subsection{Retained small values and the tip coefficient vector}
Put $u=\lfloor\sqrt H\rfloor$, $\delta_{\mathrm{cut}}=H^8e^{2u}/L_X$, and retain centers with $\delta_j\ge\delta_{\mathrm{cut}}$. For any separated set of retained centers and depths $1\le n_j\le u$, use the positive test
\[
 \prod_j\exp(1-e^{2n_j}x_j^2/4).
\]
Writing a factor as $g_n(x)$, one has $g_n(x)\le C_{a_0}e^{-a_0n}|x|^{-a_0}$, and the product is at least one if all $|x_j|\le2e^{-n_j}$. Its total gradient norm is at most $Ce^d\sum_j e^{n_j}$. The joint negative moment from the random section bounds its model expectation by $C_s^d e^{-a_0\sum n_j}$. Its normalized Fourier norm is $e^d$, and the tail outside $|\tau_j|\le C_E\sqrt H e^{n_j}$ is at most $Cde^d e^{-cC_E^2H}$. Choose $\ell=C_yL_X/(H^7e^{2u})$, $M=\lceil H^4e^{2u}\rceil$. The frequency sum is $O(H^{3/2}e^u)=o(\sqrt M)$, $M\ell=O(L_X/H^3)$, and $M(u+\log H)=o(L_X)$. The required approximation accuracy is fixed before $C_y$, so its product with the displayed gradient norm is exponentially small. Detector, anchor, polynomial transfer, and random truncation therefore prove, for every fixed $E>0$,
\begin{equation}\label{abstract:retained-small}
 \Pbb\{\mathcal A_X,\ |G_D(t_j)|\le e^{-n_j}\ (j\in I)\}
 \le C_s^{|I|}e^{-a_0\sum_{j\in I}n_j}+O_E(e^{-EH}).
\end{equation}

At an unretained center $t$, put $\Delta=e^{-t}$, $S=\Delta L_X$, and $r=\lfloor\varepsilon\sqrt H\rfloor$ with a sufficiently small fixed $\varepsilon$. Thus $S>e^{-1/2}AH$ and $\Delta\le e^{-H/2}$ for large $X$. Set
\[
 a(z)=\Delta\frac{1+z}{1-z},\quad
 \mathcal H_D(z)=\frac{\Delta}{(1-z)^2}\calL_D(1/2+a(z)),\quad
 Z_k=\frac2{\sqrt{\theta(k+1)}}[z^k]\mathcal H_D(z),\quad k<r.
\]
For $|z|\le1/64$, the corresponding $w=t-\log((1+z)/(1-z))$ satisfies $|w-t|<1/16$. Hence $\max_{V_t}|G_D|\le e^{-u}$ forces
$\|Z\|\le C\sqrt r\,64^re^{-u}\le1/4$, if $\varepsilon\log64<1/4$.

The analytic covariance calculation in the random section gives, on $|z|,|w|\le1/2$,
\[
 \E\mathcal H_E(z)=\frac{\theta}{2(1-z^2)}+O(\Delta),\qquad
 \Cov(\mathcal H_E(z),\mathcal H_E(w))=
 \frac{\theta}{4(1-zw)^2}+O(\Delta^2).
\]
This covariance is bilinear. Coefficient extraction shows
$\E Z_k=\sqrt\theta\ind_{2\mid k}/\sqrt{k+1}+O(\Delta2^k)$ and
$\Cov(Z_k,Z_l)=\ind_{k=l}+O(\Delta^22^{k+l})$. The mean is not zero; its squared norm is $O(1+\log(r+1))$.

Set $v=r+\log(2+S)$, $\ell=C_yv/\Delta$ and define $Y_{D,k}$ by replacing $\calL_D$ with $P_{\ell,D}$. Here $\ell/L_X=C_yv/S=o(1)$. The detector with $(\Delta/100,\ell,3\Delta)$ fails with probability $O(e^{-2H})$. Outside it, the function is nonvanishing on a neighborhood of the closed Cayley disc, permitting coefficient extraction by Cauchy's formula. For each $|t'|\le3\Delta$, choose the moving anchor
\[
 a_D(t')=2\max\bigl(\{2/\ell\}\cup
 \{\beta-1/2:\beta>1/2,\ |\gamma-t'|\le\ell^{-1}e^{3\ell(\beta-1/2)}\}\bigr).
\]
It lies between $4/\ell$ and $\Delta/50$. The relevant rectangle is covered by $O(v^2)$ discs of radius $1/(2\ell)$. Cauchy and the second polynomial moment bound $\E(\Delta\sup|P|)^2\ll v^4+o(1)$. Thus $\Delta\sup|P|\le e^{bv}$ except on $O(e^{-bv})$, for a large fixed $b$. On $|z|\le1/2$, $\Re a(z)\ge\Delta/3$, so the \emph{general} anchor estimate \eqref{abstract:off-line-app} gives
\[
 \sup|\mathcal H_D-\mathcal H_{\ell,D}|
 \ll e^{-C_yv/6}(e^{bv}+CS)\le e^{-30v}
\]
after $C_y$ is fixed sufficiently large. Therefore $\|Y-Z\|\le1/4$ outside $O(e^{-cr}+e^{-H})$; the model has an arbitrarily small exponential $L^2$ error by the random analytic tail.

The finite \emph{model} vector is $Y_E=\mu+\sum_{\mathfrak p}[a_{\mathfrak p}X(\mathfrak p)+b_{\mathfrak p}(X(\mathfrak p)^2-\theta_{\mathfrak p})]$. Its covariance is between $I/2$ and $2I$ for large $X$. Indeed for each unit vector $e$ the difference of standard deviations is at most $(\E\|Y_E-Z_E\|^2)^{1/2}$. The covariance of $Z_E$ was already computed. The arithmetic vector $Y_D$ is not a sum of independent blocks; it is compared only through its finite polynomial moments. Coefficient Cauchy bounds give
\[
 \sum_{\mathfrak p}\|b_{\mathfrak p}\|^2\ll_K\Delta^2r4^r=o(1),\qquad
 \beta_{\mathfrak p}:=\|a_{\mathfrak p}\|+\|b_{\mathfrak p}\|
 \ll_K\Delta\sqrt r\,2^r(\log N\mathfrak p)(N\mathfrak p)^{-1/2-\Delta/3},
\]
and so $\sum\beta_{\mathfrak p}^3\le\Delta^3e^{C_Kr}$, $\max\beta_{\mathfrak p}\le1$. Beyond a fixed norm cutoff $\theta_{\mathfrak p}\ge\theta_*/2$, the odd coefficient Gram sum is bounded by $2/\theta_*$ times the covariance; the finitely many smaller prime ideals contribute $o(1)$. This verifies the unweighted directional-range hypotheses of the finite-block polynomial test, including primes with $\theta_{\mathfrak p}=0$.

For $m=\lfloor\varepsilon_0r\rfloor$ and $A_Y=\operatorname{tr}\Sigma+\|\mu\|^2$, the test
\[
 \mathcal Q(y)=\left(\frac{A_Y-\|y\|^2}{A_Y-1}\right)^{2m}
\]
is nonnegative and at least one on the unit ball, and its model expectation is $O(e^{-cr}+\Delta^3e^{Cr})$. Its use is restricted to sufficiently large $r$, so $A_Y-1\asymp r$ and $m\ge1$. The arithmetic norm satisfies
\[
 \log\|\mathcal Q(Y)\|_{\mathrm{ar},\lambda}
 \le4C_{K,\lambda}m\ell+O_K(mr+m\log(r+1)),\quad
 \frac{m\ell}{L_X}\ll C_y\left(\frac{\varepsilon^2}{A}
 +\frac{\varepsilon\log(2+AH)}{A\sqrt H}\right).
\]
Choose $A$ once, sufficiently large after the preceding constants. Orthogonality then pays this degree-$4m$ polynomial and proves
\begin{equation}\label{abstract:tip-small}
 \sup_{j\ \mathrm{in\ tip}}\Pbb\{\mathcal A_X,\max_{V_j}|G_D|\le e^{-u}\}
 \ll e^{-c\sqrt H}.
\end{equation}

\subsection{Depth allocation and the bulk upper bound}
Let $v_j=\log^+(1/m_j)$, $m_j=\max_{V_j}|G_D|$. Equations \eqref{abstract:retained-small} and \eqref{abstract:tip-small}, summed over $O(H)$ centers, exclude $\max v_j>u$ at cost $O(e^{-c\sqrt H})$. This exclusion is made only once. Choose a fixed integer $q_0$ with $q_0/2$ at least the negative-moment separation, $q_0>16$, and $3\log C_s/q_0<a_0/4$. In one residue class modulo $q_0$, the number of tip centers is at most $4u/q_0+O(\log H)$. Hence a capped depth allocation of total $N=\lceil H\rceil$ puts less than $H/2$ depth in the tip. Its retained depth is at least $H/2$, and \eqref{abstract:retained-small} bounds its probability by $e^{-\gamma H}$ for fixed $\gamma>0$.

Refine to classes modulo $q=q_1q_0$. Each class has $d_*=(2/q)H+O(\log H)$ centers. The number of weak compositions of $N$ into $d_*$ slots is at most
\[
 \binom{N+d_*-1}{d_*-1}
 \le\exp((h(2/q)+o(1))H),\qquad
 h(x)=(1+x)\log(1+x)-x\log x.
\]
Take $q_1$ large enough that $h(2/q)<\gamma/2$. If a class has total real depth greater than $N+d_*$, flooring the capped depths and then decreasing some of them gives an allocation of total $N$. Union over the compositions and the fixed number of classes therefore proves $\sum_jv_j\le C_vH$ outside $O(e^{-c\sqrt H})$.

At a point of maximum modulus in $V_j$, use Jensen radii $1/2$ and $5/8$. The outer disc lies in $U_j$ and the real interval $[t_j-1/4,t_j+1/4]$ lies strictly in the inner disc. The local count is at most
$(\log(M_j/m_j))/\log(5/4)\le(M_j+v_j)/\log(5/4)$. The process is nontrivial and holomorphic there, so $m_j>0$. Summing and using \eqref{abstract:growth} proves the upper bound $O(H)$ for the derivative roots from $1/2+\delta$ to $1$.

\subsection{The central interval and root number}
Set $s_\pm=1/2\pm\delta$. Use two fixed-anchor cutoffs $\ell_0=4/\delta$ and $\ell_1=B_0/\delta$, where $B_0$ is a sufficiently large fixed constant chosen before $A$. Define
\[
 W_{\ell,D}(s)=\sum_{\mathfrak p,k\ge1}
 \frac{w_{e^\ell}((N\mathfrak p)^k)a_D(\mathfrak p)^k}
      {k(N\mathfrak p)^{ks}}.
\]
Thus $W_{\ell,D}'=-P_{\ell,D}$ and $W_{\ell,D}(s)\to0$ as real $s\to\infty$. Euler normalization gives $L_D(s)\to1$ there. The detector gives a nonvanishing real ray. Integrate the fixed-anchor approximation from $\sigma_i$ to $2$, and then use absolute Euler convergence from $2$ to infinity. This determines the integration constant and gives
\[
 \log|L_D(\sigma_i)|=W_{\ell_i,D}(\sigma_i)
 +O((|P_{\ell_i,D}(\sigma_i)|+\log Q_D)/\ell_i),\quad
 \sigma_i=1/2+4/\ell_i.
\]
The integrated ideal-series tail beyond $2$ is at most
$\sum_{N\mathfrak a>e^{\ell_i}}(N\mathfrak a)^{-2}
\ll_K e^{-\ell_i}(1+\ell_i)^{[K:\Q]-1}\ll_K e^{-\ell_i/2}$.
It is absorbed in the stated error.

At real $s_+$ every even prime power in $W$ is nonnegative; odd powers at least three have a bounded absolute sum. The prime part $U$ and logarithmic derivative polynomial have moments
\[
 \E|U|^{2m}\le(CmH)^m+X^{-\kappa_o/2},\qquad
 \E|P(1/2+v)|^{2m}\le(Cm/v^2)^m+X^{-\kappa_o/2}
\]
when $m\ell_i$ is a sufficiently small fixed multiple of $L_X$. Choose $m=\lfloor\kappa_*H\rfloor$ after fixing $A,B_0$. Markov bounds $|U|$ by $K_0H$ and $\delta|P|$ by $H$ outside $O(e^{-cH})$, so $\log|L_D(s_+)|\ge-C_LH$. For the logarithmic derivative, the exact anchor inequality needed is
\[
 |\calL_D(s_+)|\le |P_{\ell_1,D}(s_+)|+
 Ce^{-B_0}\{|P_{\ell_1,D}(\sigma_1)|+B L_X\}.
\]
If $Q_D\ge X^b$, choose $B_0$ such that the last term involving $B L_X$ is at most $bL_X/16$. Then choose the one fixed $A$ sufficiently large to bound each polynomial term by $bL_X/16$ outside exponentially small events, yielding
\[
 |L_D'/L_D(s_+)|<\tfrac b4L_X.
\]
The functional equation gives the exact identities
\[
 \frac{L_D'}{L_D}(s_-)
 =-\log Q_D-\frac{\gamma_D'}{\gamma_D}(s_-)
 -\frac{\gamma_D'}{\gamma_D}(s_+)-\frac{L_D'}{L_D}(s_+),
\]
\[
 \log|L_D(s_-)|=\log|L_D(s_+)|+\delta\log Q_D+O_K(\delta).
\]
The compact gamma bounds are part of the analytic axiom. The root sign disappears from both expressions. Thus $L_D'(s_-)\ne0$ and $\log|L_D'(s_-)|\ge-C_*H$. This does not require $L_D(1/2)\ne0$.

The central derivative second-moment axiom and Cauchy on the circle $|z-s_-|=7\delta$ imply
\[
 \E\max_{|s-s_-|\le6\delta}|L_D'(s)|^2\le7C_Ae^{C_d(A)H}.
\]
Choose $2K_c>C_d(A)+1$ and apply Markov. Jensen with inner radius $3\delta$ and outer radius $6\delta$ then bounds the central derivative count by $(K_c+C_*)H/\log2$, outside $O(e^{-cH})+O(X^{-\eta_c})$. The latter term is the small-conductor exception. Central multiple zeros are included.

Combining the lower bound, bulk upper bound and central upper bound gives the abstract theorem with exceptional probability $O(e^{-c\sqrt H})$. Fix the field, all axiom and model constants, disc geometry and negative-moment constants first; then $B_+,B_0,\varepsilon,\varepsilon_0,C_y$; then one $A$ meeting all finitely many lower bounds; then the moment proportions and allocation constants; finally increase $X_0$ to meet the dimension and asymptotic thresholds. There is no later change of $A$. On $X^b\le Q_D\le X^B$, replacing $H$ by $\log\log Q_D$ changes it by a bounded additive quantity. This completes the proof, for the original probability measure, without converting a weighted average into an unweighted one.

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}